\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[nopatch=footnote]{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}

\definecolor{linkblue}{HTML}{174A7E}
\hypersetup{
  colorlinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdftitle={Robin-type criteria for generalized Riemann hypotheses with Lean proofs},
  pdfauthor={Jonas Whidden}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\RH}{\mathrm{RH}}

\newcommand{\R}{\mathbb{R}}

\newcommand{\euler}{\gamma}
\newcommand{\sig}{\sigma}
\newcommand{\A}{\mathcal{A}}
\newcommand{\M}{\mathfrak r}
\newcommand{\E}{\mathcal{E}}
\newcommand{\Pcost}{\mathcal{C}}
\newcommand{\Pprod}{\mathfrak{P}}
\newcommand{\eps}{\varepsilon}
\newcommand{\leanname}[1]{\texttt{#1}}
\newcommand{\repositoryurl}{https://github.com/kimihiro64/Robin1984}
\newcommand{\proofrevision}{b359826e62c50b6cef55db4b2fcab793232498cc}
\newcommand{\codefile}[1]{%
  \href{\repositoryurl/blob/\proofrevision/#1}{\nolinkurl{#1}}}
\newcommand{\codedir}[1]{%
  \href{\repositoryurl/tree/\proofrevision/#1}{\nolinkurl{#1}}}
\newcommand{\codelink}[2]{%
  \href{\repositoryurl/blob/\proofrevision/#1}{\texttt{#2}}}
\newcommand{\dirlink}[2]{%
  \href{\repositoryurl/tree/\proofrevision/#1}{\texttt{#2}}}
\newcommand{\commitlink}[2]{%
  \href{\repositoryurl/commit/#1}{\texttt{#2}}}
\newcommand{\runlink}[2]{%
  \href{\repositoryurl/actions/runs/#1}{#2}}
\newcommand{\pntrepositoryurl}{%
  https://github.com/kimihiro64/PrimeNumberTheoremAnd}
\newcommand{\pntrevision}{f8f58c749d6cde8a641348fcd5e4702993651cd6}

\title[Robin-type criteria with Lean proofs]
      {Robin-type criteria for Dirichlet, Dedekind,\\
       and automorphic Riemann hypotheses\\
       with formal proofs in Lean}
\author{Jonas Whidden}
\thanks{This paper is available under \texttt{Apache-2.0} or
\texttt{CC-BY-4.0}.}
\date{November 2026, revised manuscript}

\begin{document}
\setlength{\emergencystretch}{2em}
\raggedbottom
\begin{abstract}
We prove Robin-type arithmetic equivalences for generalized
Riemann hypotheses and verify their proofs in Lean at the
specified analytic interfaces. For every number field \(K\),
Dedekind RH is equivalent to an eventual bound on the normalized
ideal divisor sum. The main term is
\(e^\gamma\kappa_K\log\log N\mathfrak a\), with correction
\(e^\gamma\kappa_K(12+3\log|D_K|)/\sqrt{\log N\mathfrak a}\).
Here \(\kappa_K\) is the residue of \(\zeta_K\) at \(1\).
Lean checks this equivalence and the cyclotomic factorization
that yields a criterion for all Dirichlet \(L\)-functions.
For a fixed field we determine the sharp eventual ideal
coefficient as a completed logarithmic derivative minus
\(2\sqrt2-2\).

For standard \(L\)-functions of unitary cuspidal representations
of \(\mathrm{GL}_n\), a one-sided square-root bound on a triangular
prime-power sum characterizes critical-line location. Its converse
uses Landau's theorem and the sign of a possible real pole.
The formal proof isolates the analytic data used by this argument.
Lean constructs those data for the actual rank-one Hecke family over
every number field, including Dedekind norm twists. For higher
ranks the Lean equivalence takes the Euler, continuation, growth,
and functional-equation conditions as hypotheses. The paper supplies
them for actual standard functions using cited analytic theorems.
We express the sharp eventual triangular coefficient by a
critical-line zero sum. Both sharp constants are proved in the
manuscript and lie outside the Lean verification.
The same coefficients give conditional tests for
simplicity and prescribed multiplicity. The published verification
compares and replays six location and four multiplicity
equivalences. We give their exact statement types, pinned
dependencies and recorded checker outputs, and describe an
external replay that combines three of the arithmetic results with
the Alp\"oge--Claude zero-location proofs.
\end{abstract}
\maketitle

\begin{center}
\small
Copyright \textcopyright\ 2026 Jonas Whidden. This paper is available under
the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0} or
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}, at your option.
\end{center}

\section{Introduction}

This paper gives new arithmetic criteria for critical-line location
and zero orders, together with a Lean proof development for the
criteria. The formalization covers the full fieldwise ideal-divisor
equivalence, its Dirichlet and Dedekind consequences, and the
Mellin implication that connects the triangular prime-power bound
to zero location. This makes it possible to see precisely which
analytic inputs are needed in order to apply the same argument to
another family of \(L\)-functions.

Robin's criterion detects the Riemann hypothesis through the sizes of
divisor sums~\cite{Robin1984}. We extend the divisor-sum problem to
integral ideals of a number field \(K\), using the absolute ideal norm
and the residue of \(\zeta_K\) at \(1\). A logarithmic inequality for
each local divisor factor allows us to charge the cost of a prime
power against a single norm budget. This cancels the boundary term in
the number-field Mertens formula. In the converse direction, an ideal
formed from all prime powers up to a given norm recovers the same
weighted prime-ideal error. The resulting fieldwise equivalence gives
the Dirichlet GRH criterion on cyclotomic fields and the Dedekind ERH
criterion on all number fields.

For the standard \(L\)-functions of unitary cuspidal automorphic
representations, conjugation makes the paired logarithmic coefficients
real, and their signs can vary. We use these coefficients in a
triangular Riesz sum over prime powers. The same one-sided Mellin
argument applies to its remainder and to the divisor-sum error.
The key real poles have a positive residue before subtraction from a
nonnegative comparison function. This sign also rules out a real
exceptional zero in the relevant half-plane.
Section~\ref{sec:comparison-criteria} compares the fixed-weight
equivalence with earlier smoothed prime-counting bounds and
zero-location criteria.

\subsection{Notation and proof roadmap}\label{app:notation}

All ideal sums use nonzero integral ideals of \(\mathcal O_K\). A
prime-power sum is indexed by \((\mathfrak p,j)\), with \(\mathfrak p\)
a nonzero prime ideal and \(j\geq1\). Write \(q=N\mathfrak p\)
when working at one prime. All logarithms are natural.

\begingroup\small
\renewcommand{\arraystretch}{1.13}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.24\textwidth}
  >{\raggedright\arraybackslash}p{.68\textwidth}@{}}
\toprule
Notation & Meaning\\
\midrule
\endhead
\(N\mathfrak a,\,\sigma_K(\mathfrak a)\) &
Absolute norm and sum of the norms of the integral divisors of
\(\mathfrak a\).\\
\(D_K,\,\kappa_K,\,\Xi_K\) &
Field discriminant, residue of \(\zeta_K\) at \(1\), and
pole-cleared Dedekind completion.\\
\(\psi_K(x),\,E_K(x)\) &
\(\psi_K(x)=\sum_{q^j\leq x}\log q\) over prime-power indices
and \(E_K(x)=\psi_K(x)-x\).\\
\(H_0(x),\,H(x)\) &
Negative tails of \(E_K(t)/t^2\) and of
\(E_K(t)(1+\log t)/(t^2\log^2t)\), respectively, from \(x\) to infinity.
The field is fixed in these formulas.\\
\(\mathcal U_n(K),\,\mathcal U_n^*(K)\) &
Unitary cuspidal \(\mathrm{GL}_n\) family and the family used for
pairing. Only the pure norm characters in rank one are removed.\\
\(\mathcal T_K\) &
Tests \(Z\), consisting of \(\zeta_K\) and the products
\(L(\cdot,\pi)L(\cdot,\widetilde\pi)\) for \(\pi\in\mathcal U_n^*(K)\).\\
\(m_Z,\,b_{\mathfrak p,j}(Z)\) &
Pole order of \(Z\) at \(1\) and coefficient of \(q^{-js}\) in the
prime-power expansion of \(-Z'/Z\).\\
\(R_Z(x)\) &
\(m_Zx/2\) minus the sum of \(b_{\mathfrak p,j}(Z)(1-q^j/x)\)
over \(q^j\leq x\).\\
\(F_Z,\,\Lambda_\pi\) &
Ordinary factor \((s-1)^{m_Z} Z(s)\) and pole-cleared standard
completion of the individual representation.\\
\(\mathcal M,\,m_\gamma\) &
Mellin transform and the order at \(1/2+i\gamma\), respectively.
In an ordinate subscript \(\gamma\) denotes a frequency.\\
\(\sigma(n),\,h,\,\M(n),\,H_n\) &
Integer divisor sum, classical log height \(h=\log n\),
logarithmic Robin margin, and \(n\)-th harmonic number.\\
\bottomrule
\end{longtable}
\endgroup

Section~\ref{sec:positive-mellin} gives the positive-transform
argument. Section~\ref{sec:grand-research} applies it to the standard
prime-power data and states the analytic inputs separately.
Section~\ref{sec:grh} specializes the prime-power error to
Dedekind zeta and transfers it to ideal divisor sums.
Section~\ref{sec:dirichlet-erh} then uses cyclotomic factorization
for Dirichlet GRH and the fieldwise quantifier for Dedekind ERH.
Section~\ref{app:classical-criteria} relates the rational case to
the exact classical criteria, and Section~\ref{sec:multiplicity}
uses the individual coefficients to test zero orders.
Sections~\ref{sec:triangular-sharp} and~\ref{sec:ideal-sharp}
prove sharp asymptotic coefficients for the triangular and ideal
Robin bounds. Section~\ref{sec:formalization-summary} records the verification
evidence and exact reproduction inputs.

\subsection{The formal proof contribution}\label{sec:lean-contribution}

The main formal results establish equivalences whose left sides
quantify over the relevant zeros and whose right sides state the
arithmetic inequalities. In the Dirichlet case the public theorem
starts with every complex Dirichlet character of every positive
modulus. The proof passes from those \(L\)-functions to the cyclotomic
fields using an internal factorization theorem. The all-field result
applies the Dedekind proof to each field, with its own cutoff. The
classical Robin, colossally abundant Robin, and Lagarias equivalences
give three further public location theorems.

For the standard automorphic family the Lean interface separates the
data of the Euler products and completions from the theorem about
their zeros. The proof uses the local finiteness and summability of
the prime-power data to obtain a Mellin transform. The growth bounds and functional equation control the zero
expansion and reflection. The sign of the residue controls the
real-pole case in the converse. The library instantiates this argument over every number
field for unitary Hecke characters. The construction obtains the
local coefficients from ideles, constructs the completed functions
by Tate integrals and adelic Poisson summation, and treats the
Dedekind norm twists by translation. For the actual higher-rank
standard family, Section~\ref{sec:grand-research} supplies the
mathematical argument using cited analytic results. The corresponding
Lean equivalences take those analytic conditions as hypotheses.

The four multiplicity theorems assume the appropriate location
condition and then characterize simplicity or prescribed zero
orders by prime-power inequalities. The proof treats individual
functions for their orders and uses contragredient pairs for the
real-valued location remainder. The latter pairing can add orders
at a common zero, which is why the two coefficient constructions
are kept separate in the formal proof.

The \codefile{Challenge.lean} file states the ten headline equivalences
over definitions built from Mathlib with proof placeholders.
The \codefile{Solution.lean} gives the proofs. The
\runlink{45793028032}{published verification run} compares the
statement types and their fixed definitions, checks dependencies
for allowed axioms, and replays the proofs using Lean's kernel
and the independent NanoDa checker. Section~\ref{sec:formalization-summary}
maps the ten results to the exposition, and
Appendix~\ref{app:exact-lean} prints the exact types. The sections
that follow link the principal mathematical steps to the proofs
that use them. In a separate verification, Andrew Sutherland
composed the exact RH and Dirichlet GRH proofs with an earlier
revision of this development to derive three unconditional
arithmetic bounds. His public record and its scope are described
in Section~\ref{sec:external-review}.

The argument uses number-field Mertens theorems
\cite{GarciaLeeNumberFieldMertens} and Landau's theorem for
nonnegative transforms~\cite{Landau1905}.

\subsection{The triangular sum in the zeta case}\label{sec:proof-overview}

Start with \(K=\mathbb Q\) and \(Z=\zeta\). A prime power \(p^j\)
enters the Chebyshev count \(\psi(t)\) as a step of height \(\log p\)
at \(t=p^j\). Its contribution to the average of \(\psi\) up to \(x\)
is \(\log p\,(x-p^j)/x\) when \(p^j\le x\). For instance, at \(x=6\)
the prime powers are \(2,3,4,5\), so the average and the remaining
error are
\[
 \frac1{6}\int_0^6\psi(t)\,dt
 =\frac23\log 2+\frac12\log 3+\frac13\log 2+\frac16\log 5,
 \qquad
 R_\zeta(6)=3-\frac1{6}\int_0^6\psi(t)\,dt .
\]
The two copies of \(\log 2\) come from different powers and have
different weights. The weight of an entering power starts at zero,
so the smoothed sum is continuous even though \(\psi\) jumps.
If \(\psi(t)\) were exactly \(t\), the average would be \(x/2\).
Thus \(R_\zeta(x)\) measures the shortfall of cumulative prime-power
weight relative to that model. Bounding that shortfall from above
is the one-sided requirement.

The completed zeta function supplies the reflection used in the proof.
The factor \(\pi^{-s/2}\Gamma(s/2)\) adds the archimedean local factor.
The product with \(\zeta(s)\) has simple poles at \(0\) and \(1\).
Multiplying by \(s(s-1)\) removes those poles and gives the entire
function \(\Xi_{\mathbb Q}(s)\) in Section~\ref{sec:grh}.
Its zeros are the nontrivial zeta zeros, and
\(\Xi_{\mathbb Q}(1-s)=\Xi_{\mathbb Q}(s)\).
Once the Mellin argument excludes zeros to the right of \(1/2\),
this identity excludes zeros to the left.

The common starting point for a general test is the logarithmic derivative of an Euler
product. Its coefficients count prime powers with their local weights.
Giving the term of norm \(v\) the weight \(1-v/x\), for \(v\le x\),
has a precise analytic effect. Its Mellin transform contributes the
factor \(v^{-s}/(s(s+1))\). For the zeta functions the pole at \(1\)
also contributes the main term \(x/2\). Subtracting the triangular sum
from this term produces \(R_Z(x)\) in
\eqref{eq:grand-rh-prime-power}. Formula
\eqref{eq:grand-mellin-transform} relates its transform directly to
\(Z'/Z\). The denominator \(s(s+1)\) makes the contributions of
the nontrivial zeros absolutely summable after inversion.

If the zeros lie on the critical line, the term from a zero \(\rho\)
is proportional to \(x^\rho/(\rho(\rho+1))\). Its dependence on \(x\)
has magnitude \(\sqrt{x}\). Summing with multiplicity gives the
square-root estimate. Conversely, an eventual bound
\(R_Z(x)\le C\sqrt{x}\) makes \(C\sqrt{x}-R_Z(x)\) nonnegative
beyond a cutoff. A zero to the right of the line would create a pole of
its transform. Landau's theorem would then force a singularity on the
real axis at the abscissa of convergence. Every possible real pole
there has negative residue for this nonnegative comparison function,
because \(Z'/Z\) has positive residue at a real zero and \(R_Z\)
is subtracted. The transform would approach \(-\infty\) along the real
axis, contradicting nonnegativity. The completed functional equation
excludes zeros to the left by reflection.

\paragraph{Transfer to ideal divisor sums.}

For \(Z=\zeta_K\), each local parameter of the trivial Hecke
character is \(1\). The coefficient at \(\mathfrak p^j\) is therefore
\(\log N\mathfrak p\), and the pole order is one. In this specialization,
put \(E_K(u)=\psi_K(u)-u\), where \(\psi_K(u)\) sums \(\log N\mathfrak p\)
over all prime ideals \(\mathfrak p\) and powers \(j\geq1\) with
\((N\mathfrak p)^j\leq u\). For \(x\geq1\) the exact identity is
\[
 R_{\zeta_K}(x)
   =\frac{x}{2}-\frac1x\int_1^x\psi_K(u)\,du
   =\frac{1}{2x}-\frac1x\int_1^x E_K(u)\,du .
\]
Thus the triangular test bounds the primitive of the very same
prime-ideal error that appears in the ideal Mertens formula.

The divisor-sum criterion expresses that zero condition through a
different arithmetic quantity. Write the normalized ideal divisor sum
as a product of one geometric sum for each prime ideal dividing the
ideal. Taking logarithms, the local inequalities bound this product
using the single budget \(\log N\mathfrak a\). In the Mertens formula
\eqref{eq:ideal-mertens}, the budget absorbs the boundary term
\(E_K(x)/(x\log x)\). The remaining integral of \(E_K\), together
with the norm-budget comparison, yields the correction in
\eqref{eq:ideal-robin}. For the converse, take the integral ideal with
one extra factor \(\mathfrak p\) for each prime power
\((N\mathfrak p)^j\leq x\). Its logarithmic norm is \(\psi_K(x)\).
The ideal bound on this particular family gives a one-sided bound on
the weighted prime-ideal error, so the same Mellin and residue argument
recovers Dedekind RH. The triangular bound and the ideal bound are
therefore equivalent for each fixed field.

Taking every number field gives Dedekind ERH. Restricting the fields
to \(\mathbb Q(\zeta_m)\) gives Dirichlet GRH because the zeta function
of each cyclotomic field factors into the primitive Dirichlet
\(L\)-functions belonging to its characters. Over \(\mathbb Q\),
the integral ideal \((n)\) has norm \(n\) and its ideal divisor sum
is \(\sigma(n)\). Here the residue and the absolute discriminant
are both \(1\), so the field criterion reads
\[
 \frac{\sigma(n)}{n}\leq e^\gamma
   \left(\log\log n+\frac{12}{\sqrt{\log n}}\right)
 \qquad\text{for all sufficiently large }n .
\]
This rational specialization is equivalent to RH. Robin's theorem
\cite{Robin1984} identifies the same condition with the strict
uncorrected inequality for every \(n>5040\).
Section~\ref{app:classical-criteria} states the exact classical criteria and points to their proofs.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\textwidth}
  >{\raggedright\arraybackslash}p{.59\textwidth}@{}}
\toprule
Proof transition & Mathematical step and its Lean counterpart\\
\midrule
Prime powers \(\longleftrightarrow\) zero location &
Transform the triangular weights and apply the zero-pole test
(Sections~\ref{sec:positive-mellin} and~\ref{sec:grand-research}).
Lean proves the kernel and the converse from supplied analytic data.\\
Dedekind zeros \(\longleftrightarrow\) ideal divisor sums &
Use the Mertens boundary term, a norm budget and least common
multiples of ideals (Section~\ref{sec:grh}). Lean proves the fixed-field
equivalence.\\
Cyclotomic and all-field tests &
Use cyclotomic factorization or quantify the fixed-field equivalence
over all number fields (Section~\ref{sec:dirichlet-erh}). Both transfers
are formalized.\\
Location assumed \(\longrightarrow\) order criterion &
Change from pairs to individual factors and recover the zero orders
by Fourier averaging (Section~\ref{sec:multiplicity}). Lean verifies
the four order equivalences listed in Section~\ref{sec:formalization-summary}.\\
\bottomrule
\end{tabular}
\end{center}

\section{A one-sided Mellin criterion}\label{sec:positive-mellin}

For a real, locally integrable function \(U\) on \([1,\infty)\), write
\[
 \mathcal{M}U(s)=\int_1^\infty U(x)x^{-s-1}\,dx
\]
where the integral converges absolutely.

\begin{lemma}[Landau's theorem and the sign of a residue]
\label{lem:one-sided-mellin}
Suppose \(\mathcal{M}U\) converges absolutely in some right half-plane
and extends meromorphically to \(\Re s>\alpha\), with every real pole
there simple and of positive residue. If \(U(x)\le Cx^\alpha\) for
all sufficiently large \(x\), then \(\mathcal{M}U\) has no pole in
\(\Re s>\alpha\).
\end{lemma}

\begin{proof}
Choose \(X>1\) beyond the cutoff and consider
\[
 G(x)=\mathbf{1}_{[X,\infty)}(x)(Cx^\alpha-U(x))\geq0.
\]
Its transform continues meromorphically to \(\Re s>\alpha\) as
\[
 \mathcal{M}G(s)=\frac{C X^{\alpha-s}}{s-\alpha}
       -\mathcal{M}U(s)+\int_1^X U(x)x^{-s-1}\,dx.
\]
The integral over the compact interval is entire. If a pole of
\(\mathcal{M}U\) lay to the right of \(\alpha\), the abscissa of
convergence \(\sigma_c\) of the transform of \(G\) would be at least
the real part of that pole. Indeed, the convergent transform is
holomorphic to the right of \(\sigma_c\), and agrees there with the
meromorphic continuation by uniqueness. Now \(\sigma_c>\alpha\).
Landau's theorem~\cite{Landau1905}, applied to the Laplace transform
after \(x=e^u\), forces a singularity at the real point \(\sigma_c\).
The continuation can only have a simple pole there and its residue is
negative. As \(s\downarrow\sigma_c\) on the real axis the transform
would tend to \(-\infty\), contradicting its nonnegative integral.
\end{proof}

For the inversions below, it suffices to compare absolutely convergent
transforms on \(\Re s=2\). Under \(x=e^u\) those transforms are
Fourier transforms of \(L^1\) functions on \(u\geq0\). Uniqueness
gives equality almost everywhere, which gives pointwise equality
whenever the two expressions are continuous.

\section{The triangular criterion for the standard automorphic family}\label{sec:grand-research}

Grand RH is the assertion that every nontrivial zero of every
automorphic \(L\)-function lies on \(\Re s=1/2\). The equivalence
proved in this section concerns the standard cuspidal family.
We use the unitary normalization of the standard \(L\)-function
\(L(s,\pi)\) of a cuspidal automorphic representation of
\(\mathrm{GL}_n(\mathbb A_K)\), with \(n\geq1\) and \(K\) any number
field. Its nontrivial zeros are the zeros of the pole-cleared
completed standard function. The completed functional equation is
centered at \(1/2\). Write \(\widetilde{\pi}\) for the contragredient.
A pure imaginary norm character \(|\cdot|_{\mathbb A_K}^{it}\) of
\(\mathrm{GL}_1\) has \(L(s,\pi)=\zeta_K(s+it)\); its zero condition is
the same as that of \(\zeta_K\) by vertical translation.

For a fixed number field \(K\), let \(\mathcal U_n(K)\) be the
set of unitary cuspidal representations of
\(\mathrm{GL}_n(\mathbb A_K)\), up to isomorphism. Put
\(\mathcal U_n^*(K)=\mathcal U_n(K)\) for \(n\geq2\) and
\[
 \mathcal U_1^*(K)=\mathcal U_1(K)\setminus
 \{|\cdot|_{\mathbb A_K}^{it}:t\in\mathbb R\}.
\]
Define the test family over \(K\) by
\[
 \mathcal T_K=\{\zeta_K\}\;\cup\;
 \{L(\,\cdot\,,\pi)L(\,\cdot\,,\widetilde\pi):
                  n\geq1,\ \pi\in\mathcal U_n^*(K)\}.
\]
The family \(\mathcal T_K\) consists of the Euler products
to which we apply a real inequality. The contragredient
conjugates the local parameters, so the product adds the
conjugate logarithmic coefficients and gives a real sum.
A zero of either entire completed factor is a zero of the
pair. Thus the pairing makes the arithmetic test real while
retaining the zeros that the test is meant to detect.
The superscript \(*\) changes only the tests. The global pole
classification explains the exclusion. In rank one, a character
trivial on the norm-one idele classes descends along the idelic
norm to a continuous unitary character of \(\mathbb R_{>0}\).
These characters are \(r\mapsto r^{it}\), \(t\in\mathbb R\).
For them \(L(s,\chi_t)=\zeta_K(s+it)\), and clearing the
translated poles gives the completion \(\Xi_K(s+it)\).
Vertical translation preserves real parts, so the single test
\(\zeta_K\) covers their entire zero-location assertion.
Tate's theory gives an entire completion for a character
nontrivial on norm-one classes~\cite{Tate1967}. This includes
characters ramified at a finite prime as well as characters
unramified at all finite primes that are nontrivial on norm-one
classes. All these pole-free characters enter through the pair
with their inverse. For \(n\ge2\), the unitary cuspidal
standard completion is entire by Godement--Jacquet, so every
representation enters through its contragredient pair.

For each nonzero prime ideal \(\mathfrak p\) put \(q=N\mathfrak p\).
Use the actual standard local factor
\[
 L_{\mathfrak p}(s,\pi)=P_{\pi,\mathfrak p}(q^{-s})^{-1},
 \qquad P_{\pi,\mathfrak p}(X)=\prod_{k=1}^{d_{\pi,\mathfrak p}}
                           (1-\alpha_{\pi,\mathfrak p,k}X).
\]
The polynomial has constant coefficient \(1\) and degree
\(d_{\pi,\mathfrak p}\leq n\). Its parameters are the Satake
parameters when \(\pi_{\mathfrak p}\) is unramified. At a ramified
prime the polynomial is the standard local polynomial of
\(\pi_{\mathfrak p}\). In the Weil--Deligne description it is the
determinant of \(1-X\operatorname{Fr}_{\mathfrak p}\) on the
inertia invariants in the kernel of monodromy, with Frobenius
normalized to give the local Euler factor
\cite[\S\,1]{BrumleyEffectiveMultiplicity}.
Padding the list to length \(n\) by zeros preserves the polynomial.
A ramified Hecke character has \(P_{\pi,\mathfrak p}=1\), but
ramified representations in higher rank can contribute nonzero
parameters.

Define \(a_{\pi,\mathfrak p,j}=\sum_{k=1}^{d_{\pi,\mathfrak p}}
\alpha_{\pi,\mathfrak p,k}^j\) for every \(j\geq1\), at ramified
and unramified primes alike. The series for
\(-\log P_{\pi,\mathfrak p}(X)\) at \(X=0\) has coefficient
\(a_{\pi,\mathfrak p,j}/j\). With \(X=q^{-s}\), negative
logarithmic differentiation of \(L_{\mathfrak p}\) gives the
coefficient \((\log q)a_{\pi,\mathfrak p,j}\).
Unitarity identifies the local contragredient with the complex
conjugate representation. The two standard polynomials therefore
have conjugate coefficients. For \(Z\in\mathcal T_K\), its pole order at \(1\) and the
logarithmic coefficients of its local factors are
\[
 (m_Z,b_{\mathfrak p,j}(Z))=
 \begin{cases}
 (1,\log q),& Z=\zeta_K,\\
 (0,2(\log q)\Re a_{\pi,\mathfrak p,j}),&
     Z=L(\,\cdot\,,\pi)L(\,\cdot\,,\widetilde\pi).
 \end{cases}
\]
In the second line \(2\Re a_{\pi,\mathfrak p,j}=
a_{\pi,\mathfrak p,j}+a_{\widetilde\pi,\mathfrak p,j}\).
The proof below justifies the absolutely convergent identity
\begin{equation}\label{eq:standard-log-derivative}
 -\frac{Z'}{Z}(s)
   =\sum_{\mathfrak p}\sum_{j\geq1}
      b_{\mathfrak p,j}(Z)(N\mathfrak p)^{-js},
 \qquad \Re s>1 .
\end{equation}
The index is a pair \((\mathfrak p,j)\), so two pairs with equal
norm both contribute.

\paragraph{What happens at a ramified Hecke prime.}
In degree one let \(\chi_{\mathfrak p}\) be the local Hecke
character. If it is trivial on the local units, its value
\(\alpha=\chi_{\mathfrak p}(\varpi)\) on a uniformizer is
independent of the uniformizer and the Euler factor is
\((1-\alpha q^{-s})^{-1}\). For a unitary character, writing
\(\alpha=e^{i\theta}\) gives \(2(\log q)\cos(j\theta)\)
for the paired coefficient. Local reciprocity identifies the
local units with the image of inertia in the abelianized
local Weil group. If the character is nontrivial on the units,
its one-dimensional parameter has no nonzero inertia-fixed
vector. The determinant defining the local polynomial is then
on a zero-dimensional space.
Thus \(P_{\chi,\mathfrak p}=1\), so the logarithmic derivative
of this local factor is zero at every prime power. The inverse
character is ramified there as well, giving
\(b_{\mathfrak p,j}=0\) for the pair at all \(j\ge1\).
The character remains part of the test family, and its
ramification still enters the conductor in the completion.
This is Tate's local factor~\cite{Tate1967}, implemented by the
zero branch of
\codelink{Robin1984/GRH/HeckeEulerProduct.lean\#L228-L242}{heckeLocalParameter}.
The paired coefficient always counts both factors, including
when a representation is self-dual.

\paragraph{A signed test over \(\mathbb Q\).}
The nontrivial character \(\chi_4\) modulo \(4\) is the quadratic
Hecke character with \(\chi_4(3)=-1\), \(\chi_4(5)=1\), and
ramification at \(2\). It equals its inverse, so its test is
\(Z=L(\cdot,\chi_4)^2\). The logarithmic derivative of the
square doubles the individual coefficients. At \(x=6\)
only the primes \(3\) and \(5\) contribute. The powers of \(2\)
have zero coefficient, and \(m_Z=0\) because the factor is
pole-free. Thus the signed remainder at this point is
\[
 R_Z(6)=-\left(-2\log 3\left(1-\frac{3}{6}\right)
                   +2\log 5\left(1-\frac{5}{6}\right)\right)
        =\log 3-\frac13\log 5 .
\]
This example uses both signs in the same test. The conductor
\(4\) and the odd archimedean character enter the individual
completion through \(4^{s/2}\pi^{-(s+1)/2}\Gamma((s+1)/2)\).
The completion is entire and gives the reflection of the zeros.
Squaring preserves their locations and doubles their orders,
which is why the location test can use the pair while the
multiplicity test uses individual factors.

\begin{theorem}[Triangular criterion for standard automorphic \(L\)-functions]\label{thm:grand-triangular}
Write \(\Lambda_\pi\) for the pole-cleared completed standard
function. With \(K\) ranging over number fields, the following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every \(K\), every \(n\geq1\), every
\(\pi\in\mathcal U_n(K)\), and every \(s\in\mathbb C\),
\(\Lambda_\pi(s)=0\) implies \(\Re s=1/2\).
\item For every \(K\) and every \(Z\in\mathcal T_K\), there exist
\(X_{K,Z}\in[1,\infty)\) and \(C_{K,Z}\in\mathbb R\) such that
for every real \(x\geq X_{K,Z}\),
\begin{equation}\label{eq:grand-rh-prime-power}
 R_Z(x):=\frac{m_Zx}{2}
  -\sum_{\substack{\mathfrak p,\ j\geq1\\(N\mathfrak p)^j\leq x}}
    b_{\mathfrak p,j}(Z)\left(1-\frac{(N\mathfrak p)^j}{x}\right)
   \leq C_{K,Z}\sqrt{x}.
\end{equation}
\end{enumerate}
\end{theorem}

A term at equality \((N\mathfrak p)^j=x\) vanishes. The strict
cutoff in the Lean sum consequently gives the same value. The
formal predicate \codelink{Challenge.lean\#L134}{\textup{for a single test}}
quantifies over a real cutoff at least \(1\), a real constant,
and all \(x\) above the cutoff. Both witnesses are inside the
quantifier over the family index, allowing dependence on \(K\)
and on the tested representation or on the Dedekind test.

\subsection{Analytic input for the standard family}

We use the standard continuation and functional equation of
Godement--Jacquet~\cite[Theorem 13.8]{GodementJacquet1972}
and Tate in degree one~\cite{Tate1967}, with the standard
unitary normalization and growth stated in
\cite[\S\,2.1]{ThornerZhaoRankinSelberg}.
Jacquet--Shalika~\cite[Part I, Theorem 5.3]{JacquetShalika1981}
gives absolute convergence on \(\Re s>1\) for the partial
Rankin--Selberg product omitting ramified and infinite places. On the set \(I\) of unramified prime-power
indices \((\mathfrak p,j)\), abbreviate \(a_{\pi,\mathfrak p,j}\)
as \(a_{\mathfrak p,j}\).
The corresponding self Rankin--Selberg coefficients are
\(|a_{\mathfrak p,j}|^2\), so at every real \(\sigma>1\),
\[
 \sum_I\frac{|a_{\mathfrak p,j}|}{j q^{j\sigma}}
 \leq
 \left(\sum_I\frac{|a_{\mathfrak p,j}|^2}{j q^{j\sigma}}\right)^{1/2}
 \left(\sum_I\frac{1}{j q^{j\sigma}}\right)^{1/2}<\infty,
 \qquad q=N\mathfrak p.
\]
For the first factor the local logarithm at real \(\sigma\)
has nonnegative coefficients \(|a_{\mathfrak p,j}|^2/j\).
The local parameter bound \cite[(2.2)]{ThornerZhaoRankinSelberg}
is strictly below \(q^{1/2}\), so the local Taylor
series converges even for products of two parameters.
The sum of these nonnegative local logarithms is the
logarithm of the convergent partial Euler product.
The second factor is bounded by \((\log\zeta_K(\sigma))^{1/2}\).
To pass to the differentiated series on
\(\Re s\geq\sigma>\sigma_0>1\), multiply the absolute
log-series majorant at \(\sigma_0\) by
\(v e^{-(\sigma-\sigma_0)v}\) with \(v=\log(q^j)\).
This multiplier is bounded by \(1/(e(\sigma-\sigma_0))\).
At a ramified prime put \(r_{\mathfrak p}=q^{-\sigma}
\max_k|\alpha_{\pi,\mathfrak p,k}|\), with maximum zero for an
empty list. The parameter estimate in
\cite[(2.2)]{ThornerZhaoRankinSelberg} gives \(r_{\mathfrak p}<1\).
The local absolute logarithm is bounded by
\(n\sum_{j\geq1}r_{\mathfrak p}^j/j\), and its derivative series
by \(n(\log q)r_{\mathfrak p}/(1-r_{\mathfrak p})\).
There are only finitely many ramified primes. Thus the logarithm
and logarithmic derivative converge absolutely, locally uniformly
on \(\Re s>1\), and exponentiation gives nonvanishing there.

In the same notation, the archimedean factors are products of
\(\Gamma_{\mathbb R}(s+\mu)\) and \(\Gamma_{\mathbb C}(s+\mu)\),
with \(\Re\mu>-1/2\) by~\cite[(2.2)]{ThornerZhaoRankinSelberg}.
The conductor factor is \(Q^{s/2}\) with \(Q>0\).
The pole-cleared completion has order at most one and satisfies
the functional equation with a nonzero root number,
as recorded in~\cite[\S\,2.1]{ThornerZhaoRankinSelberg}.
For a pair, multiply the completions of the two individual factors.
For the separate test \(Z=\zeta_K\), use \(\Xi_K\). This gives a
pole-cleared completed function
\[
 s^m Q_Z^{s/2}G_Z(s)F_Z(s),\qquad F_Z(s)=(s-1)^m Z(s),
\]
where \(G_Z\) is a product of the indicated Gamma factors.
The cleared ordinary function \(F_Z\) is entire of order at most
one. Indeed, the completed function and the reciprocal Gamma and
conductor factors have order at most one. Division by \(s^m\)
has this same growth bound outside the unit disk, and the
singularity at \(0\) is removable for \(F_Z\).
On \(\Re s>1/2\), every completion factor in this display is
finite and nonzero. The functional equation sends a completed
zero at \(s\) to a completed zero of the dual at \(1-s\). Thus
the standard-family critical-line condition is equivalent to
nonvanishing of each \(F_Z\) on \(\Re s>1/2\). In the paired case,
a zero of either factor
gives a zero of their product, since both factors are entire.

\subsection{Analytic hypotheses of the Lean theorem}
\label{sec:lean-analytic-interface}

The quantified number-field and representation assertion of
Theorem~\ref{thm:grand-triangular} uses the actual standard
functions. The independently replayed Lean declaration
\codelink{Challenge.lean\#L259-L264}{for a supplied family}
has a different input interface. Fix any index type, with
countably many prime-power slots for each index \(i\). An index
can carry the field and a representation. Supply completed
functions \(\Lambda_i\), dual indices \(i^\vee\), and data
\(N_{i,k}\), \(b_{i,k}\), \(m_i\), and \(F_i\), where the last
function plays the role of the pole-removed ordinary factor
\((s-1)^{m_i}Z_i(s)\). The \codelink{Challenge.lean\#L162-L183}{paired analytic record}
requires the following conditions for every index \(i\).

\begin{enumerate}[label=\textup{(A\arabic*)},itemsep=.25em]
\item \emph{Local finiteness.} Each prime-power norm \(N_{i,k}\)
is an integer at least \(2\), and only finitely many slots have
\(N_{i,k}<T\) for each real \(T\).
\item \emph{Absolute summability.}
\(\sum_k |b_{i,k}|N_{i,k}^{-\sigma}<\infty\) for every
real \(\sigma>1\).
\item \emph{Euler identification.} For \(\Re s>1\),
\[
 F_i(s)=(s-1)^{m_i}
    \exp\left(\sum_k \frac{b_{i,k}}{\log N_{i,k}}N_{i,k}^{-s}\right),
 \qquad m_i\in\mathbb Z_{\ge0}.
\]
The denominator at a prime power is \(j\log q\).
\item \emph{Continuation and growth.} Both \(F_i\) and
\(\Lambda_i\) are entire. The completed function satisfies
\[
 \forall\epsilon>0\ \exists C>0\ \forall z\in\mathbb C,\qquad
 |\Lambda_i(z)|\leq \exp\!\bigl(C(1+|z|)^{1+\epsilon}\bigr).
\]
\item \emph{Completion identity.} \(Q_i>0\) and every shift
in the finite product \(G_i\) of real and complex Gamma factors
has real part greater than \(-1/2\). On \(\Re s>1/2\),
\[
 \Lambda_i(s)\Lambda_{i^\vee}(s)
      =s^{m_i}Q_i^{s/2}G_i(s)F_i(s).
\]
\item \emph{Reflection.}
\(\Lambda_{i^\vee}(1-s)=\eta_i(s)\Lambda_i(s)\) for all \(s\).
For actual standard functions \(\eta_i\) is a nonzero constant.
The Lean record requires the displayed identity with a supplied
factor, which suffices for the implication from a zero of
\(\Lambda_i\) to a zero of the reflected dual.
\end{enumerate}

\paragraph{What Lean proves from these inputs.}
The public \codelink{Solution.lean\#L93-L111}{location proof}
takes A1--A6 and countable prime-power types as inputs.
In the forward implication, Lean derives right-half-plane
nonvanishing for the ordinary factors from the line assertion
and A5. It proves the zero expansion from the growth input
and bounds the sum of the zero terms, giving the triangular
bound. In the converse, it derives the kernel and the
logarithmic-derivative formula using A1--A3. It excludes
right-hand zeros by the Mellin pole test, with A4 supplying
continuation and A5 transferring the result to the completed
functions. A6 then gives exclusion on the left. The proof
checks both implications for arbitrary supplied data with these
properties.

\paragraph{How the inputs are supplied.}
The following table identifies the rank-one Lean providers
and the mathematical inputs used for \(n\ge2\). The paired
Hecke proof passes the corresponding facts to the common
criterion through its specialized interface. It constructs
the pole-free data and treats norm twists using a separate
Dedekind theorem. For actual higher-rank representations,
the entries in the last column supply A1--A6 in the paper.
The Lean statement takes these conditions as hypotheses.
\begingroup\small
\begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.44\textwidth}
  >{\raggedright\arraybackslash}p{.44\textwidth}@{}}
\toprule
 & Rank one: supplied by Lean & Higher rank: supplied in the paper\\
\midrule
\endhead
A1 &
\codelink{Robin1984/GRH/HeckeEulerProduct.lean\#L330-L368}
{Prime-power norm lemmas} prove the lower bound, local finiteness
and countability for the ideal-prime-power index. &
The same elementary properties of ideal norms give A1 for each
\(K\) and \(\pi\).\\
A2 &
\codelink{Robin1984/GRH/HeckeEulerProduct.lean\#L394}
{summable\_heckePairedCoefficient} bounds the prime-power
coefficients using the unitary local parameters. &
Jacquet--Shalika~\cite[Part I, Theorem 5.3]{JacquetShalika1981}
and \cite[(2.2)]{ThornerZhaoRankinSelberg}, via Cauchy--Schwarz
away from ramification and the local geometric bounds above.\\
A3 &
\codelink{Robin1984/GRH/HeckeEulerProduct.lean\#L556}
{heckePairedEulerProduct\_eq} identifies the exponential
of the paired logarithm with the Euler product. &
Taylor expansion of the standard local factors
\cite[\S\,2.1]{ThornerZhaoRankinSelberg}, with absolute convergence
from A2.\\
A4 &
The \codelink{Robin1984/GRH/HeckeTateFunctionalEquation.lean\#L540}
{pole-free Tate construction} gives entire completions and strip
bounds. The
\codelink{Robin1984/GRH/HeckeArchimedean.lean\#L782}
{strip-bound criterion} proves the paired order-one estimate,
and removes the Gamma factors to construct the entire ordinary factor. &
Godement--Jacquet~\cite[Theorem 13.8]{GodementJacquet1972}, with the
order-one normalization of \cite[\S\,2.1]{ThornerZhaoRankinSelberg}.
Divide by the conductor and Gamma factors to obtain the ordinary
entire functions.\\
A5 &
\codelink{Robin1984/GRH/HeckeConductor.lean\#L467}{Conductor positivity},
\codelink{Robin1984/GRH/HeckeArchimedean.lean\#L418-L428}{nonnegative real shifts},
and the \codelink{Robin1984/GRH/HeckeTateFunctionalEquation.lean\#L479}
{product of completions for inverse characters}. &
The positive conductor \(Q_\pi=|D_K|^n N_\pi\) and the strict
Gamma shift bound of \cite[\S\,2.1 and (2.2)]{ThornerZhaoRankinSelberg}.
Use \(Q_\pi Q_{\widetilde\pi}\) and concatenate the two Gamma lists.\\
A6 &
\codelink{Robin1984/GRH/HeckeTateFunctionalEquation.lean\#L362}
{Tate's functional equation in Lean} gives the reflection
against the inverse character and a unit root number. &
The normalized Godement--Jacquet equation
\cite[Theorem 13.8]{GodementJacquet1972},
\cite[\S\,2.1]{ThornerZhaoRankinSelberg}, with the contragredient as dual.\\
\bottomrule
\end{longtable}
\endgroup

The \codelink{Robin1984/GRH/HeckeStandardRankOne.lean\#L124}
{rank-one location theorem} assembles the separate Dedekind test and
the pole-free Hecke tests from these providers. To express the
single Dedekind test in the generic paired interface, take
\(\Lambda_i=\Lambda_{i^\vee}=\Xi_K\) and \(Z_i=\zeta_K^2\).
Then \(m_i=2\), and the paired remainder is twice the remainder
for \(\zeta_K\). Dividing the bound by two recovers the single
test. All vertical norm translates have the same zero real parts.
Appendix~\ref{app:hecke-formalization} gives the rank-one proof
and the separate construction for the individual multiplicity data.

The \codelink{Challenge.lean\#L457-L475}{individual analytic record}
uses A1, A2 and A4 with individual coefficients \(c_{i,k}\in\mathbb C\).
In A5 it uses the single completion
\(\Lambda_i(s)=s^{m_i}Q_i^{s/2}G_i(s)F_i(s)\).
It replaces A3 by the logarithmic-derivative identification
\[
 \frac{F_i'}{F_i}(s)
   =\frac{m_i}{s-1}-\sum_k c_{i,k}N_{i,k}^{-s},
 \qquad \Re s>1 .
\]
It has no dual index or functional-equation field. Its theorem
assumes the location condition separately. Again, norm twists
are handled through translation of the Dedekind result.

\paragraph{What a concrete higher-rank Lean proof requires.}
For all actual \(\mathrm{GL}_2\) or \(\mathrm{GL}_3\) members of
the standard family, an instantiation would need to construct
the record for each representation and its contragredient.
There are three inputs to this task.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=.15em]
\item \emph{A1, arithmetic indexing.} Reuse the countability
and finite norm cutoffs for prime ideals and their powers.
These depend on \(K\) and are independent of the representation.
\item \emph{A2--A3, finite local factors and convergence.}
Identify the actual standard Euler factor at every finite
place, including ramified places. Establish absolute
summability of its logarithmic coefficients throughout
\(\Re s>1\) and identify the exponential of the summed
logarithm with the ordinary product in that region.
\item \emph{A4--A6, completion of the same function.}
Construct the actual continuation and its entire order-one
completion. Prove the conductor and Gamma identity with the
same ordinary factor, the shift bound, and the functional
equation against the actual contragredient. This includes the
global analytic estimates and the local-to-global normalization.
\end{enumerate}
Once these inputs are supplied, the existing Lean implication
gives the equivalence for those representations. A specialized
construction for a particular family can suffice. For example, an
Euler product with all normalized local parameters of modulus at
most \(1\) makes A2 a comparison with the Dedekind logarithmic
derivative. This observation reduces only the convergence
obligation. The identity and completion of the same \(L\)-function
are separate obligations.

For the full family, a local estimate
\(|\alpha_{\pi,\mathfrak p,k}|\le q^\theta\) with
\(0<\theta<1/2\) leads by itself to
\[
 \sum_{\mathfrak p,j\ge1}
  \frac{|a_{\pi,\mathfrak p,j}|\log q}{q^{j\sigma}}
 \ \leq\ n\sum_{\mathfrak p,j\ge1}
            \frac{\log q}{q^{j(\sigma-\theta)}} .
\]
The right side is finite for \(\sigma>1+\theta\). A2 needs
finiteness for every \(\sigma>1\), including
\(1<\sigma\le1+\theta\). The self Rankin--Selberg estimate
in Section~\ref{sec:grand-research} supplies the missing
summability in the paper. The cited global continuation
and the local Gamma factors supply the other inputs there.
The checked release verifies the generic analytic theorem.
An application in Lean to actual \(\mathrm{GL}_2\) or
\(\mathrm{GL}_3\) functions still needs these constructions
and identifications.

\subsection{Mellin transform of the prime-power remainder}

Two small Lean declarations isolate the analytic steps below.
The \codelink{Robin1984/GRH/TriangularMellin.lean\#L27}
{kernel identity} computes the transform of one prime-power
weight. The \codelink{Robin1984/GRH/TriangularConverse.lean\#L43}
{zero-exclusion theorem} uses the signed Mellin identity to
exclude zeros to the right of the tested edge.

For \(v>1\) and \(\Re s>1\),
\[
 \int_v^\infty (1-v/x)x^{-s-1}\,dx=\frac{v^{-s}}{s(s+1)}.
\]
The absolute convergence of \eqref{eq:standard-log-derivative}
justifies summing these integrals. Using
\(F_Z'/F_Z=m/(s-1)+Z'/Z\), we obtain
\begin{equation}\label{eq:grand-mellin-transform}
 \mathcal{M}R_Z(s)
 =\frac{m}{2(s-1)}+\frac{Z'(s)}{s(s+1)Z(s)}
 =\frac{F_Z'(s)/F_Z(s)+m(s+2)/2}{s(s+1)}.
\end{equation}
The pole correction on the prime side cancels the contribution
of the pole of \(Z\) at \(1\).

If \eqref{eq:grand-rh-prime-power} holds, apply
Lemma~\ref{lem:one-sided-mellin} with \(\alpha=1/2\).
On \(\Re s>1/2\) the poles of \eqref{eq:grand-mellin-transform}
are exactly the zeros of \(F_Z\). At a real zero \(\beta>1/2\)
of multiplicity \(j\) the residue is \(j/(\beta(\beta+1))>0\).
The lemma excludes every pole in this half-plane. Completion
and reflection give the critical-line condition for the standard family.

Conversely, suppose \(F_Z\) is nonvanishing on \(\Re s>1/2\).
In its genus-one logarithmic derivative expansion let \(b\) be
the constant term after isolating the zeros at \(0\) and \(-1\).
Write \(m_0,m_{-1}\) for their multiplicities. With zeros counted
with multiplicity, the expansion is
\[
 \frac{F_Z'}{F_Z}(s)
   = b+\frac{m_0}{s}+\frac{m_{-1}}{s+1}
     +\sum_{\rho\notin\{0,-1\}}
                  \left(\frac{1}{s-\rho}+\frac1\rho\right).
\]
Each term \((s-\rho)^{-1}+\rho^{-1}\), divided by \(s(s+1)\),
has inverse Mellin transform
\((x^\rho-x^{-1})/(\rho(\rho+1))\).
The transforms of \(1-x^{-1}\), \(1-\tfrac12x^{-1}\), and
\(\log x-1+x^{-1}\) supply the first three elementary terms in
the inversion of \eqref{eq:grand-mellin-transform}. For the zero
at \(-1\), the partial fractions are
\[
 \frac{1}{s(s+1)^2}=\frac1s-\frac1{s+1}-\frac1{(s+1)^2}.
\]
Hence
\begin{align}
 R_Z(x)=\Re\Bigg[&
 b(1-x^{-1})+m(1-\tfrac12x^{-1})
 +m_0(\log x-1+x^{-1})
 +m_{-1}(1-x^{-1}-x^{-1}\log x)
 \nonumber\\
 &+\sum_{\rho\notin\{0,-1\}}
             \frac{x^\rho-x^{-1}}{\rho(\rho+1)}\Bigg].
 \label{eq:grand-zeros-inversion}
\end{align}
The zero weights \(1/|\rho(\rho+1)|\) are summable, since the
zero divisor of \(F_Z\) has convergence exponent at most one.
Every \(\Re\rho\leq 1/2\). The zero series is locally uniformly
convergent and dominated by a constant times \(\sqrt{x}+x^{-1}\).
These bounds justify termwise transformation at \(\Re s=2\) and
give pointwise equality by uniqueness and continuity. The prime
side is continuous even at a prime-power threshold, since the
weight there is zero. To make the dependence on the test
explicit, define
\[
 W_Z=\sum_{\rho\notin\{0,-1\}}\frac{1}{|\rho(\rho+1)|},
\]
with the sum over zeros of \(F_Z\), counted with multiplicity.
For \(x\ge1\), \(|x^\rho-x^{-1}|\le2\sqrt{x}\) under
the zero-location assumption in this direction. In the
elementary terms of \eqref{eq:grand-zeros-inversion},
\(1-x^{-1}\), \(1-\tfrac12x^{-1}\), and
\(1-x^{-1}(1+\log x)\) lie between zero and one.
Also \(0\le\log x-1+x^{-1}\le\log x\), and
\(\log x\le(2/e)\sqrt{x}\). It follows that one admissible
choice is
\[
 X_{K,Z}=1,\qquad
 C_{K,Z}=|b|+m+\frac{2}{e}m_0+m_{-1}+2W_Z .
\]
Here \(b,m_0,m_{-1}\) come from the ordinary pole-cleared
factor, and \(m=m_Z\) comes from the test's pole at \(1\).
These quantities depend on \(K\) through the test, and for a
paired test they depend on \(\pi\) and its contragredient
through their product. The formula gives a test-dependent
witness using the full zero divisor. The headline Lean theorem
asks for the two witnesses separately for every test. This proves
\eqref{eq:grand-rh-prime-power} and completes the forward implication.

\subsection{The sharp eventual coefficient}\label{sec:triangular-sharp}

The bound just proved gives a constant valid from \(x=1\).
An eventual bound permits a smaller coefficient because terms
that are \(o(\sqrt{x})\) can be absorbed by moving the cutoff.
We use the following recurrence fact here and in
Section~\ref{sec:ideal-sharp}.

\begin{lemma}[Recurrence of a summable zero sum]
\label{lem:zero-sum-recurrence}
Let \(c_j\) be complex numbers with \(\sum_j|c_j|<\infty\),
and let \(t_j\in\mathbb R\). For
\(P(v)=\Re\sum_j c_j e^{it_jv}\) one has
\(\limsup_{v\to+\infty} P(v)=\sup_{v\in\mathbb R}P(v)\).
\end{lemma}

\begin{proof}
Fix \(v_0\) and a tolerance \(\varepsilon>0\).
Choose a finite set of indices such that the omitted absolute
sum is less than \(\varepsilon/4\).
For those indices, the sequence of vectors
\((e^{it_j n})_j\), \(n\in\mathbb N\), lies in a compact torus.
Choose a convergent subsequence with strictly increasing indices
\(n_k\). Then \(n_{2k}-n_k\ge k\) and
\(e^{it_j(n_{2k}-n_k)}\to1\) on the finite set.
For large \(k\), the change in its contribution between \(v_0\)
and \(v_0+n_{2k}-n_k\) is less than \(\varepsilon/2\).
The two omitted tails contribute at most another
\(\varepsilon/2\). Thus the limsup is at least \(P(v_0)\).
Taking the supremum over \(v_0\) gives equality.
\end{proof}

\begin{theorem}[Sharp triangular coefficient]
\label{thm:triangular-sharp}
Let \(Z\in\mathcal T_K\) satisfy the analytic conditions of
Theorem~\ref{thm:grand-triangular}. Suppose \(F_Z\) has no zeros with
real part greater than \(1/2\), as follows from the
critical-line condition on the corresponding completion.
Then
\begin{equation}\label{eq:triangular-sharp}
 C_Z^\sharp:=\limsup_{x\to\infty}\frac{R_Z(x)}{\sqrt{x}}
 =\sup_{v\in\mathbb R}\Re
   \sum_{\substack{F_Z(\rho)=0\\\rho=1/2+i\tau}}
       \frac{e^{i\tau v}}{\rho(\rho+1)},
\end{equation}
where zeros are repeated according to multiplicity.
Every \(C>C_Z^\sharp\) gives an eventual bound
\(R_Z(x)\le C\sqrt{x}\), and every \(C<C_Z^\sharp\) fails
at arbitrarily large \(x\).
\end{theorem}

\begin{proof}
Divide \eqref{eq:grand-zeros-inversion} by \(\sqrt{x}\).
The elementary terms are \(O_Z((1+\log x)/\sqrt{x})\).
The \(-x^{-1}\) parts of the zero terms contribute
at most \(W_Z x^{-3/2}\). In the remaining sum, the terms with
\(\Re\rho<1/2\) tend to zero individually and are dominated,
for \(x\ge1\), by the summable weights \(1/|\rho(\rho+1)|\).
Dominated convergence thus gives \(R_Z(x)/\sqrt{x}
=P(\log x)+o_Z(1)\), with \(P\) the sum on the right of
\eqref{eq:triangular-sharp}. Lemma~\ref{lem:zero-sum-recurrence}
gives the equality, and the defining property of the limsup
gives the assertions about \(C\).
\end{proof}

The supremum is bounded above by the sum of
\(1/|\rho(\rho+1)|\) over the critical-line zeros of \(F_Z\).
The weights in \eqref{eq:triangular-sharp} have phases, so
the supremum retains the possible relations among the ordinates.
The theorem identifies the infimum of admissible eventual
coefficients. It makes no assertion at the equality endpoint.
The coefficient \(m_Z/2\) of the linear term in \(R_Z\) is
fixed by the pole cancellation in \eqref{eq:grand-mellin-transform}.
Lean verifies existence of a cutoff and a coefficient in
Theorem~\ref{thm:grand-triangular}, with the stated analytic inputs.
The sharp value \eqref{eq:triangular-sharp} and its proof are
manuscript results.

\subsection{Specializations}

For \(Z=\zeta_K\), integrating the step function \(\psi_K\) gives
\[
 R_{\zeta_K}(x)=\frac{x}{2}-\frac{1}{x}\int_0^x\psi_K(t)\,dt .
\]
The location proof applies to this test alone for a fixed \(K\):
\(\Xi_K\) is its own reflected completion, so the Mellin
converse and the forward zero expansion use no condition on
other tests or other fields. By Section~\ref{sec:grh}, this bound is
equivalent to \eqref{eq:ideal-robin} for that field. Restricting
these equivalent tests to the cyclotomic fields yields
Theorem~\ref{thm:dirichlet-cyclotomic}. For a
unitary Hecke character \(\chi\) outside the pure norm family,
the paired coefficient is
\[
 b_{\mathfrak p,j}=2\Re(\alpha_\chi(\mathfrak p)^j)\log N\mathfrak p,
 \qquad \alpha_\chi(\mathfrak p)=0\text{ at ramified primes}.
\]
This is the pole-free degree-one case of
\eqref{eq:grand-rh-prime-power}. The remaining unitary Hecke
characters are the norm twists \(\chi_t=|\cdot|^{it}\). Their
pole-cleared completions are translates of the Dedekind
completion by \(s\mapsto s+it\). It follows that for a fixed
\(K\) the critical-line condition for the entire rank-one family
is equivalent to the Dedekind triangular bound together with
the paired triangular bound for each unitary Hecke character
nontrivial on norm-one idele classes. This specialization is
verified in Appendix~\ref{app:hecke-formalization}.
Products of unitary cuspidal standard factors inherit the
completed zero condition from their factors.

\subsection{Range of the criterion}\label{sec:triangular-scope}

\paragraph{Euler data and a real comparison.}
The finite sum at a given cutoff needs just local
logarithmic-derivative coefficients. Its Mellin identity
requires local finiteness and global absolute summability
in a right half-plane. The converse needs a \emph{real}
remainder, since it uses the nonnegative comparison
\(C\sqrt{x}-R_Z(x)\) beyond the cutoff. For the unitary
standard family the contragredient product provides this
reality even when the individual Euler coefficients are
complex. The paired coefficients themselves may have either sign.

\paragraph{Poles, growth, and reflection.}
If an ordinary factor has a pole at a real point to the right
of \(1/2\), its logarithmic derivative has a negative residue
there. The sign needed by Lemma~\ref{lem:one-sided-mellin}
can then fail. The function \(U(x)=-x^\beta\), \(\beta>1/2\),
satisfies \(U(x)\le0\) but has Mellin transform
\(-1/(s-\beta)\), illustrating the sign obstruction.
A pole in a proposed completion factor can also cancel
a zero of the ordinary function. A5 prevents that problem
on the tested half-plane. The order-one control gives the
summable zero weights used in the forward bound. If the
functional equation is missing, the converse still excludes
right-half-plane zeros when its other hypotheses hold.
The reflection step is needed for the full line assertion.

\paragraph{Other \(L\)-functions.}
A non-standard \(L(s,\pi,r)\) can use the same argument
when its Euler data, pole correction, continuation, growth
and reflection satisfy the corresponding conditions. A
factorization into functions with verified inputs is another
route, provided it controls zero and pole cancellations.
The theorem here supplies the result for standard cuspidal
functions and their indicated tests. Section~\ref{sec:comparison-criteria}
compares the resulting condition to other arithmetic criteria.

\section{The corrected ideal Robin criterion}\label{sec:grh}

Let \(K\) be a number field with discriminant \(D_K\), ring of
integers \(\mathcal O_K\), and residue
\(\kappa_K=\operatorname{Res}_{s=1}\zeta_K(s)>0\).
We use \(N\) for the absolute ideal norm and \(\gamma\) for the
Euler--Mascheroni constant. For a nonzero integral ideal
\(\mathfrak a\), put
\[
 \sigma_K(\mathfrak a)=\sum_{\mathfrak d\mid\mathfrak a}N\mathfrak d,
\]
where all divisors are integral ideals. A statement about sufficiently
large \(N\mathfrak a\) allows a threshold depending on \(K\).

\begin{theorem}[Fieldwise corrected ideal Robin criterion]
\label{thm:ideal-robin}
All zeros of \(\zeta_K(s)\) in \(0<\Re s<1\) have real part \(1/2\)
if and only if there exists \(A_K\in\mathbb N\) such that every
nonzero integral ideal \(\mathfrak a\) with \(N\mathfrak a\geq A_K\)
satisfies
\begin{equation}\label{eq:ideal-robin}
 \frac{\sigma_K(\mathfrak a)}{N\mathfrak a}
 \leq e^\gamma\kappa_K
 \left(\log\log N\mathfrak a+
           \frac{12+3\log|D_K|}{\sqrt{\log N\mathfrak a}}\right).
\end{equation}
\end{theorem}

The quantifier for \(A_K\) is inside the choice of \(K\). There
is one threshold for all ideals of that field, and the theorem
asserts no uniform threshold across fields. In
\codelink{Challenge.lean\#L81}{the Lean predicate}
\path{CorrectedIdealRobin K}, the
existential \path{cutoff : Nat} precedes the universal quantifier
over nonzero ideals. The
\codelink{Solution.lean\#L318}{Lean fieldwise declaration} proves
the equivalence with this predicate.
The separate Lean implications control the ideal sum in the
forward direction and recover the one-sided analytic bound from
the least-common-multiple ideals in the converse. The
\codelink{Robin1984/GRH/DedekindTriangular.lean\#L396}{Dedekind triangular equivalences}
identify both inequalities via the same zero-location predicate.
Thus the specialization from the triangular criterion takes
place in the checked development as well as in the mathematics
of Section~\ref{sec:proof-overview}.

\paragraph{Why the correction has this scale.}
Write \(x=\log N\mathfrak a\). The Mertens formula for the
truncated prime-power logarithm has a boundary term
\(E_K(x)/(x\log x)\), where \(E_K=\psi_K-\mathrm{id}\).
Charging the prime powers of the ideal against their total
logarithmic norm subtracts that term exactly. The remaining
error in the logarithm of the divisor ratio is bounded above
by the weighted tail \(H(x)\) in
\eqref{eq:ideal-supporting-line}.
Under Dedekind RH the zeros contribute \(O_K(\sqrt{x})\)
to \(xH_0(x)\). The weight in \(H(x)\) contributes
a further factor \(1/\log x\) to this tail. The zero expansion below
gives a convenient bound on \(H(x)\) with coefficient \(B_K+1\),
where \(B_K\le9+3\log|D_K|\).
After exponentiation,
\(\log x\,e^{H(x)}=\log x+\log x\,H(x)+O(\log x\,H(x)^2)\).
The \(\log x\) factor therefore converts the logarithmic error
into an additive correction of order \(1/\sqrt{x}\) with the
overall multiplier \(e^\gamma\kappa_K\).
The coefficient \(12+3\log|D_K|\) leaves room above
\(B_K+1\) for the lower-order terms at a field-dependent
cutoff. The proof estimates the zero contribution by absolute
values and discards nonpositive terms in the norm budget.
Section~\ref{sec:ideal-sharp} keeps the exact budget difference
and determines the sharp coefficient.

\subsection{The boundary term in Mertens' formula}

In this section \(q=N\mathfrak p\), with \(\mathfrak p\) a nonzero
prime ideal. Every prime-power sum is over pairs
\((\mathfrak p,j)\), \(j\geq1\), counted separately even when their
norms coincide. Define
\[
 \psi_K(x)=\sum_{q^j\leq x}\log q,\qquad
 E_K(x)=\psi_K(x)-x,\qquad
 A(x)=\sum_{q^j\leq x}\frac{1}{jq^j}.
\]
For \(x>1\) let \(w(x)=(1+\log x)/\log^2 x\), and set
\[
 H(x)=-\int_x^\infty E_K(t)\frac{w(t)}{t^2}\,dt,\qquad
 H_0(x)=-\int_x^\infty E_K(t)\frac{dt}{t^2}.
\]
The fixed-field prime ideal theorem gives
\(E_K(x)=O_K(xe^{-c_K\sqrt{\log x}})\) for some \(c_K>0\).
For example, apply the unconditional effective Chebotarev theorem
to \(K/K\), use partial summation, and include the contributions
from \(j\geq2\). A possible fixed exceptional zero \(\beta<1\)
contributes \(O_K(x^\beta)\), which is absorbed in the same
estimate~\cite{LagariasOdlyzko1977}. In particular the two integrals
converge absolutely, and the prime-ideal counting function is
\(O_K(x/\log x)\).

To obtain the Mertens identity with its boundary term, put
\(f(t)=1/(t\log t)\), so that \(f'(t)=-w(t)/t^2\).
For \(1<b<2\leq x\), no prime-power norm lies at or below \(b\).
The jump of \(\psi_K\) at each \(q^j\) contributes
\((\log q) f(q^j)=1/(j q^j)\). Hence Stieltjes integration by
parts, with the upper endpoint included, gives
\[
 A(x)=\psi_K(x)f(x)-\int_b^x\psi_K(t)f'(t)\,dt
     =\log\log x+C_b+E_K(x)f(x)+H(x),
\]
where
\[
 C_b=b f(b)-\log\log b-\int_b^\infty E_K(t) f'(t)\,dt .
\]
In the second equality the contribution of \(t\) to \(\psi_K(t)\)
is integrated by parts and the integral with \(E_K\) is extended to
infinity. The prime ideal theorem bounds the added tail. Determining
\(C_b\) by the limiting Mertens constant gives
\begin{equation}\label{eq:ideal-mertens}
 A(x)=\gamma+\log\kappa_K+\log\log x+
             \frac{E_K(x)}{x\log x}+H(x).
\end{equation}
To determine the constant, take logarithms in the third Mertens
theorem over \(K\)~\cite[Theorem 1]{GarciaLeeNumberFieldMertens}.
Its prime product, truncated by \(q\leq x\), differs in the
logarithm from \(A(x)\) by
\(\sum_{q\leq x}\sum_{j>k(q)}1/(jq^j)\), where
\(k(q)=\lfloor\log x/\log q\rfloor\). This difference is
\(O_K(x^{-1/2}/\log x)\). Indeed, the inner tail is
\(O(q^{-k(q)-1})\). For \(q\leq\sqrt{x}\) we bound it by \(O(1/x)\)
and use \(O_K(\sqrt{x}/\log x)\) for the number of such primes.
For \(\sqrt{x}<q\le x\) the tail is \(O(q^{-2})\).
If \(P_K(t)\) is the prime-ideal counting function and \(y=\sqrt{x}\),
partial summation gives
\[
 \sum_{q>y} q^{-2}
  =-\frac{P_K(y)}{y^2}+2\int_y^\infty \frac{P_K(t)}{t^3}\,dt
  \ll_K \frac1{y\log y}
\]
for \(y\ge2\), using \(P_K(t)\ll_K t/\log t\).
This proves the asserted tail bound. Thus
\(A(x)-\log\log x\longrightarrow\gamma+\log\kappa_K\).
Partial summation gives \eqref{eq:ideal-mertens} with this constant
because \(E_K(x)/(x\log x)\) and \(H(x)\) tend to zero.

If the exponent of \(\mathfrak p\) in \(\mathfrak a\) is \(k\geq1\),
then
\[
 \log\sum_{j=0}^k q^{-j}-\sum_{j=1}^k\frac{1}{jq^j}
 =\log(1-q^{-k-1})+\sum_{j>k}\frac{1}{jq^j}.
\]
The tail on the right is at most
\(q^{-k-1}/((k+1)(1-q^{-1}))\leq q^{-k-1}\).
The entire right side is nonpositive, and its absolute value is
\(O(q^{-k-1})\) with an absolute implied constant. When \(k=0\)
the discrepancy on the left is zero.

Here is the passage from the local estimate to the norm budget.
Write \(\mathfrak a=\prod_{\mathfrak p}\mathfrak p^{k_{\mathfrak p}}\)
and put \(S_{\mathfrak a}=\{(\mathfrak p,j):1\leq j\leq k_{\mathfrak p}\}\).
The logarithm of the normalized ideal divisor sum is the sum
of the logarithms of its local geometric sums. By the local inequality,
\[
 \log\frac{\sigma_K(\mathfrak a)}{N\mathfrak a}
 \leq\sum_{(\mathfrak p,j)\in S_{\mathfrak a}}\frac1{j q^j},
 \qquad
 x=\log N\mathfrak a
   =\sum_{(\mathfrak p,j)\in S_{\mathfrak a}}\log q .
\]
For \(x>1\) choose \(\lambda=1/(x\log x)\). Each summand equals
\(\lambda\log q+u_{\mathfrak p,j}\), with
\[
 u_{\mathfrak p,j}=(\log q)
       \left(\frac{1}{q^j\log q^j}-\lambda\right).
\]
Since \(v\log v\) is strictly increasing for \(v>1\), the
\(u_{\mathfrak p,j}\) are nonnegative on \(q^j\leq x\) and
nonpositive outside this range. Dropping the outside terms
and adding every missing term inside the range gives the
upper bound \(\lambda x+A(x)-\lambda\psi_K(x)\). Substituting
\eqref{eq:ideal-mertens} cancels \(E_K(x)/(x\log x)\) exactly. Thus
\begin{equation}\label{eq:ideal-supporting-line}
 \log\frac{\sigma_K(\mathfrak a)}{N\mathfrak a}
 \leq A(x)+\frac{x-\psi_K(x)}{x\log x}
 =\gamma+\log\kappa_K+\log\log x+H(x).
\end{equation}

\subsection{The zero expansion and the explicit coefficient}

Write \((r_1,r_2)\) for the signature of \(K\). We use
\(\Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2)\) and
\(\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)\).
The function
\[
 \Xi_K(s)=s(s-1)|D_K|^{s/2}
       \Gamma_{\mathbb R}(s)^{r_1}\Gamma_{\mathbb C}(s)^{r_2}
       \zeta_K(s)
\]
is entire of order at most one, satisfies \(\Xi_K(s)=\Xi_K(1-s)\),
and has precisely the nontrivial zeros of \(\zeta_K\), counted with
multiplicity. The prime ideal estimate above bounds the integrated logarithmic
derivative as the line \(\Re s=1\) is approached from the right.
This excludes zeros on that line away from the pole, and the
functional equation gives the boundary at \(\Re s=0\). We use the standard completion
and its Hadamard product as in~\cite[\S\,3]{GrenieMolteniSmoothed}.

Set \(F_K(s)=(s-1)\zeta_K(s)\) and
\(\Phi_K(s)=(F_K'(s)/F_K(s)+1)/s\).
For \(\Re s>1\), integrate each step of \(\psi_K\) from \(q^j\)
to infinity. The result is \((\log q)q^{-js}/s\), and absolute
convergence of the logarithmic derivative justifies summation.
Subtracting the integral of \(t\) gives
\[
 \mathcal E_K(s):=\int_1^\infty E_K(t)t^{-s-1}\,dt
  =-\frac{\zeta_K'(s)}{s\zeta_K(s)}-\frac{1}{s-1}
  =-\Phi_K(s).
\]
The last equality follows from \(F_K'/F_K=1/(s-1)+\zeta_K'/\zeta_K\).
The function \(\Phi_K\) is meromorphic and regular at \(1\), since
\(F_K(1)=\kappa_K>0\). The prime ideal error is integrable against
\(t^{-2}\), so dominated convergence gives
\(\mathcal E_K(1)=-\Phi_K(1)\). The same majorant bounds
\(\mathcal E_K(s)\) as \(s\) approaches any \(1+i\tau\) from the
right. For \(\tau\ne0\), a zero there would give a pole of the
logarithmic derivative, proving the boundary nonvanishing used above.

In \(-\int_1^\infty x^{-s}\int_x^\infty E_K(t)t^{-2}\,dt\,dx\),
the absolute integral after reversing order is bounded using
\(\int_1^t x^{-\Re s}\,dx\leq1/(\Re s-1)\). Computing the inner
integral \(\int_1^t x^{-s}\,dx=(1-t^{1-s})/(s-1)\) gives
\begin{equation}\label{eq:dedekind-h0-transform}
 \mathcal{M}(xH_0(x))(s)
 =\frac{\mathcal E_K(s)-\mathcal E_K(1)}{s-1}
 =\frac{\Phi_K(s)-\Phi_K(1)}{1-s}.
\end{equation}
The divided difference extends at \(1\) with value
\(-\Phi_K'(1)\). At a zero \(\rho\ne0,1\) of order \(j\) its
residue is \(j/[\rho(1-\rho)]\).
We justify the logarithmic differentiation before inverting the
transform. Count zeros with multiplicity. Since \(\Xi_K(0)\ne0\),
Jensen's formula at radius \(2R\) bounds the number with
\(|\rho|\leq R\) by
\((\log \max_{|s|=2R}|\Xi_K(s)|-\log|\Xi_K(0)|)/\log 2\).
The order-one bound makes this \(O_K(R^{3/2})\) for \(R\ge1\).
On the annulus \(2^\ell<|\rho|\leq 2^{\ell+1}\) the contribution
to \(\sum_\rho|\rho|^{-2}\) is therefore \(O_K(2^{-\ell/2})\).
Finitely many small zeros complete the proof of summability.

Hadamard factorization gives
\(\Xi_K(s)=e^{a+bs}\prod_\rho(1-s/\rho)e^{s/\rho}\).
On \(|s|\leq M\), the factors with \(|\rho|>2M\) have analytic
logarithms \(\log(1-s/\rho)+s/\rho\), bounded in modulus by
\(2M^2/|\rho|^2\) using the Taylor series. Their derivatives
satisfy
\[
 \left|\frac1{s-\rho}+\frac1\rho\right|
 =\left|\frac{s}{\rho(s-\rho)}\right|\leq \frac{2M}{|\rho|^2}.
\]
Both series converge normally on the disk. The finitely many
remaining factors can be differentiated away from their zeros.
Consequently \(\Xi_K'/\Xi_K=b+\sum_\rho((s-\rho)^{-1}+\rho^{-1})\)
holds locally uniformly off the zeros, in particular near
\(2\) and \(-1\). This also justifies the two evaluations used
below to bound \(B_K\).

From the defining completion,
\[
 \frac{F_K'(s)}{F_K(s)}
 =\frac{\Xi_K'(s)}{\Xi_K(s)}-\frac1s-\frac12\log|D_K|
  -r_1\frac{\Gamma_{\mathbb R}'(s)}{\Gamma_{\mathbb R}(s)}
  -r_2\frac{\Gamma_{\mathbb C}'(s)}{\Gamma_{\mathbb C}(s)} .
\]
Let \(\psi_\Gamma=\Gamma'/\Gamma\). The series
\(\psi_\Gamma(z)=-\gamma-z^{-1}
 +\sum_{n\geq1}z/(n(n+z))\) gives
\[
 \Phi_K(s)=\frac{B}{s}+\frac{r_1+r_2-1}{s^2}
  +\sum_\rho\frac{1}{\rho(s-\rho)}
  -r_1\sum_{n\geq1}\frac{1}{2n(s+2n)}
  -r_2\sum_{n\geq1}\frac{1}{n(s+n)}
\]
where \(B=b+1-\tfrac12\log|D_K|+\tfrac{r_1}{2}(\gamma+\log\pi)
+r_2(\gamma+\log(2\pi))\). The real-place terms lie on
the even negative lattice and the complex-place terms on the full
negative lattice. The digamma series converges locally uniformly
off its poles by the same \(O(n^{-2})\) tail comparison.
For \(a\ne1\), the divided difference of \(1/(s-a)\) equals
\(1/((s-a)(1-a))\); that of \(1/s^2\) equals \((s+1)/s^2\).
In \eqref{eq:dedekind-h0-transform} the constant contribution
\(B/s\) therefore stays \(B/s\), the quadratic pole contributes
\((r_1+r_2-1)(1/s+1/s^2)\), and a zero term becomes
\(1/[\rho(1-\rho)(s-\rho)]\). Taking \(a=-2n\) and \(a=-n\)
gives the two Gamma terms. These are exactly the transforms of
\begin{align}
 xH_0(x)={}& B+(r_1+r_2-1)(1+\log x)
       +\sum_\rho\frac{x^\rho}{\rho(1-\rho)}
 \nonumber\\
 &-r_1\sum_{n\geq1}\frac{x^{-2n}}{2n(1+2n)}
  -r_2\sum_{n\geq1}\frac{x^{-n}}{n(1+n)} .
 \label{eq:dedekind-h0-series}
\end{align}
For instance, \((s-\rho)^{-1}\) is the Mellin transform of \(x^\rho\).
For large \(|\rho|\) the coefficient is bounded by \(2/|\rho|^2\).
The remaining zeros avoid \(0\) and \(1\). For \(x\ge1\),
\(|x^\rho|\le x\), so the zero series converges uniformly on
compact \(x\)-intervals and its absolute sum times \(x^{-3}\)
is bounded by an integrable multiple of \(x^{-2}\).
The Gamma series are dominated by their summable \(O(n^{-2})\)
coefficients. This proves the Fubini bound on the full line
\(\Re s=2\). On writing \(x=e^t\), uniqueness of the Fourier
transform of \(L^1\) functions gives equality almost everywhere
for the two inverse functions after weighting by \(e^{-2t}\).
The locally uniform sum is continuous, and \(xH_0(x)\) is
continuous by absolute integrability of its defining tail.
The two functions therefore agree for every \(x>1\).

Now assume Dedekind RH for \(K\). The zero series is bounded in
absolute value by \(B_K\sqrt{x}\), where
\[
 B_K=\sum_\rho \frac{1}{1/4+(\Im\rho)^2}.
\]
Let \(\xi_K=\Xi_K'/\Xi_K\). In \(\xi_K(2)-\xi_K(-1)\)
the Hadamard constant \(b\) and each subtraction constant
\(\rho^{-1}\) cancel. The resulting terms are \(O(|\rho|^{-2})\),
so the difference can be summed absolutely. By the functional
equation \(\xi_K(-1)=-\xi_K(2)\). Under Dedekind RH write each
zero as \(\rho=1/2+i\tau\), counted with its order. The
contribution of this zero is
\[
 \frac{1}{2-\rho}-\frac{1}{-1-\rho}
 =\frac{1}{3/2-i\tau}+\frac{1}{3/2+i\tau}
 =\frac{3}{9/4+\tau^2}.
\]
In particular all summands in \(2\xi_K(2)\) are nonnegative.
Since \(9(1/4+\tau^2)-(9/4+\tau^2)=8\tau^2\geq0\), summing the
pointwise comparisons gives
\[
 B_K=\sum_\rho\frac{1}{1/4+\tau^2}
 \leq\sum_\rho\frac{9}{9/4+\tau^2}
 =3\sum_\rho\left(\frac1{2-\rho}-\frac1{-1-\rho}\right)
 =6\xi_K(2).
\]
Differentiation of the defining
completion at \(2\) gives
\begin{align*}
 \xi_K(2)={}&\frac32+\frac12\log|D_K|
   +\frac{r_1}{2}\bigl(\psi_\Gamma(1)-\log\pi\bigr)\\
   &+r_2\bigl(\psi_\Gamma(2)-\log(2\pi)\bigr)
   -\sum_{\mathfrak p,\ j\geq1}(\log q)q^{-2j}.
\end{align*}
The \(3/2\) is the contribution \(1/2+1\) from \(s(s-1)\).
The Gamma recurrence gives \(\psi_\Gamma(1)=-\gamma\) and
\(\psi_\Gamma(2)=1-\gamma\). Both archimedean parentheses are
negative, and the Euler product gives the last nonpositive term.
Thus
\[
 B_K\leq6\left(\frac32+\frac12\log|D_K|\right)=9+3\log|D_K|.
\]

For \(x\geq1\), each nontrivial-zero term in
\eqref{eq:dedekind-h0-series} has absolute value
\(\sqrt{x}/(1/4+\tau^2)\), because \(1-\rho=\overline\rho\).
The absolute sum of the two negative-lattice Gamma series is at
most \((r_1/4+r_2)\sum_{n\geq1}n^{-2}\). Thus for the finite
constant
\[
 M_K=|B|+|r_1+r_2-1|+(r_1/4+r_2)\sum_{n\geq1}n^{-2},
\]
the triangle inequality gives
\[
 |xH_0(x)|\leq B_K\sqrt{x}+M_K(1+\log x).
\]
Because \((1+\log x)/\sqrt{x}\to0\), enlarge the field-dependent
cutoff until \(M_K(1+\log x)\leq\sqrt{x}\). Division by \(x\) gives
\(|H_0(x)|\leq (B_K+1)/\sqrt{x}\) above that cutoff.

To estimate \(H\), use \(H_0'(t)=E_K(t)/t^2\) almost everywhere.
On \([x,T]\) integration by parts gives
\[
 -\int_x^T w(t)H_0'(t)\,dt
   =w(x)H_0(x)-w(T)H_0(T)+\int_x^T w'(t)H_0(t)\,dt.
\]
The bound on \(H_0\) makes \(w(T)H_0(T)\to0\).
The derivative of \(w(t)=(\log t)^{-1}+(\log t)^{-2}\)
has absolute value at most \(3/(t\log^2 t)\) for \(t\geq e\).
For sufficiently large \(x\geq e\),
\[
 \int_x^\infty |w'(t)H_0(t)|\,dt
 \leq\frac{3(B_K+1)}{\log^2 x}\int_x^\infty t^{-3/2}\,dt
 =\frac{6(B_K+1)}{\sqrt{x}\log^2 x}.
\]
The term \(w(x)H_0(x)\) gives the leading bound
\((B_K+1)/(\sqrt{x}\log x)\) and one more copy of
\((B_K+1)/(\sqrt{x}\log^2 x)\). Hence
\[
 |H(x)|\leq\frac{B_K+1}{\sqrt{x}\log x}
          +\frac{7(B_K+1)}{\sqrt{x}\log^2 x}
\]
eventually. In \eqref{eq:ideal-supporting-line}, exponentiation
multiplies \(\log x\) by \(e^{H(x)}\). The last estimate and
\(e^u=1+u+O(u^2)\) for \(u\to0\) bound the result above by
\(\log x+(B_K+1+o_K(1))/\sqrt{x}\).
Since \(B_K+1\leq10+3\log|D_K|<12+3\log|D_K|\),
this proves \eqref{eq:ideal-robin} in the forward direction.

\subsection{The converse from least common multiples of ideals}

For \(x>1\), take
\[
 \mathfrak L_x=\prod_{\substack{\mathfrak p,\ j\geq1\\q^j\leq x}}\mathfrak p .
\]
Its logarithmic norm is \(\psi_K(x)\). The local discrepancy
computed above, summed with the same cutoff at \(\sqrt{x}\), gives
\[
 \log\frac{\sigma_K(\mathfrak L_x)}{N\mathfrak L_x}
        =A(x)+O_K\!\left(\frac{1}{\sqrt{x}\log x}\right).
\]
Write \(d(x)=\log(\sigma_K(\mathfrak L_x)/N\mathfrak L_x)-A(x)\).
The local calculation gives \(d(x)\leq0\) and
\(-d(x)\ll_K 1/(\sqrt{x}\log x)\). Apply the assumed ideal bound
at \(\mathfrak L_x\), where \(\log N\mathfrak L_x=\psi_K(x)\).
Taking logs and using \(\log(1+y)\leq y\) yields
\begin{align*}
 A(x)+d(x)\leq {}&\gamma+\log\kappa_K+\log\log\psi_K(x)\\
 &+\frac{12+3\log|D_K|}{\sqrt{\psi_K(x)}\log\psi_K(x)}.
\end{align*}
By concavity of \(\log\log t\) on \(t>1\), the log-log term is
at most \(\log\log x+E_K(x)/(x\log x)\). Substituting
\eqref{eq:ideal-mertens}, the terms \(E_K(x)/(x\log x)\) cancel.
The resulting upper bound on \(H(x)\) is the last displayed
correction minus \(d(x)\). Since \(\psi_K(x)\sim x\), take \(C_K>0\)
so that \(H(t)\leq C_K/(\sqrt t\log t)\) for every sufficiently
large \(t\).

Put \(u(t)=1/w(t)=(\log t)^2/(1+\log t)\), so \(u(t)\leq\log t\)
and \(0\leq u'(t)=(1-(1+\log t)^{-2})/t\leq1/t\) for \(t>1\).
On compact subintervals of \((1,\infty)\), \(H\) is absolutely
continuous and \(u(t)H'(t)=E_K(t)/t^2\) almost everywhere.
Consequently for \(T>x>1\),
\[
 -\int_x^T E_K(t)t^{-2}\,dt
 =u(x)H(x)-u(T)H(T)+\int_x^T u'(t)H(t)\,dt.
\]
Using \(w(t)\leq2/\log t\) for \(t\geq e\), the prime ideal error
bound gives
\[
 |H(T)|\ll_K
 \int_{\sqrt{\log T}}^\infty \frac{e^{-c_K v}}{v}\,dv
 \ll_K \frac{e^{-c_K\sqrt{\log T}}}{\sqrt{\log T}} .
\]
Thus \(u(T)H(T)\to0\) and the integral against \(u'\) is absolutely
convergent. The nonnegative weights \(u(x)\) and \(u'(t)\) permit
the upper bound on \(H\) to be used on each term. For large \(x\geq e\),
\begin{align*}
 H_0(x)
 &=u(x)H(x)+\int_x^\infty u'(t)H(t)\,dt\\
 &\leq\frac{C_K}{\sqrt{x}}
      +\frac{C_K}{\log x}\int_x^\infty t^{-3/2}\,dt
  =\frac{C_K}{\sqrt{x}}\left(1+\frac{2}{\log x}\right).
\end{align*}

By \eqref{eq:dedekind-h0-transform},
\(\mathcal{M}(xH_0(x))\) is meromorphic on \(\Re s>1/2\).
Its poles there occur exactly at zeros of \(\zeta_K\) in that
half-plane. The apparent singularity at \(1\) is removable.
At a real zero \(\beta\in(1/2,1)\) of multiplicity \(j\) the
transform has residue \(j/[\beta(1-\beta)]>0\).
Lemma~\ref{lem:one-sided-mellin} excludes all the poles, both real
and nonreal. Reflection under the functional equation gives Dedekind
RH. This proves Theorem~\ref{thm:ideal-robin}.

\subsection{The sharp fieldwise correction}\label{sec:ideal-sharp}

The coefficient in \eqref{eq:ideal-robin} is the one used by
the formal criterion. For a fixed field and a cutoff allowed
to depend on the coefficient, the exact first-order threshold
comes from retaining the local increments of the divisor ratio.
Write \(h(\mathfrak a)=\log N\mathfrak a\), and for
\(h(\mathfrak a)>1\) put
\[
 U_K(\mathfrak a)=\sqrt{h(\mathfrak a)}
 \left(\frac{\sigma_K(\mathfrak a)}
 {e^\gamma\kappa_K N\mathfrak a}-\log h(\mathfrak a)\right).
\]

\begin{theorem}[Sharp ideal Robin coefficient]\label{thm:ideal-sharp}
Fix a number field \(K\). If \(\zeta_K\) satisfies Dedekind RH, then
\begin{equation}\label{eq:ideal-sharp}
 \limsup_{N\mathfrak a\to\infty}U_K(\mathfrak a)
   = C_K^\sharp
   :=2\frac{\Xi_K'(1)}{\Xi_K(1)}-(2\sqrt2-2)
   = B_K-(2\sqrt2-2).
\end{equation}
If Dedekind RH fails for \(K\), the limsup is \(+\infty\).
Consequently, for any fixed \(\varepsilon>0\), the eventual ideal
inequality with coefficient \(C_K^\sharp+\varepsilon\) in
place of \(12+3\log|D_K|\) is equivalent to Dedekind RH for
\(K\). Under Dedekind RH, every coefficient below \(C_K^\sharp\)
fails at arbitrarily large norms.
\end{theorem}

Here \(C_K^\sharp\) is defined without a zero-location assumption
by the logarithmic derivative at \(1\). Its expression using
\(B_K\) is for the critical-line case. The theorem determines
the infimum of eventual coefficients. It leaves the inequality
with coefficient exactly \(C_K^\sharp\) undecided by the
limsup formula.

\begin{proof}
Assume Dedekind RH for \(K\). The real and absolutely convergent
zero sum
\[
 \mathcal P_K(v)=\sum_{\rho=1/2+i\tau}
               \frac{\cos(\tau v)}{1/4+\tau^2}
\]
has supremum \(B_K=\mathcal P_K(0)\), with zeros counted with
multiplicity. By Lemma~\ref{lem:zero-sum-recurrence} this is also
its limsup as \(v\to+\infty\). The zero expansion
\eqref{eq:dedekind-h0-series} gives
\[
 H_0(x)=x^{-1/2}\mathcal P_K(\log x)+O_K((1+\log x)/x).
\]
The integration by parts used above bounds the integral with
\(w'\) by \(O_K(x^{-1/2}\log^{-2}x)\).
Since \(w(x)=1/\log x+1/\log^2 x\), it follows that
\begin{equation}\label{eq:sharp-weighted-tail}
 \sqrt{x}\log x\,H(x)=\mathcal P_K(\log x)+o_K(1).
\end{equation}

\emph{Exact optimization at a fixed budget price.}
For \(x>1\), set \(\lambda=(x\log x)^{-1}\).
The exact increase at the \(j\)-th power of a prime ideal of
norm \(q\) is
\[
 g(q,j)=\log\frac{1-q^{-j-1}}{1-q^{-j}}
       =\log\left(1+\frac{1-q^{-1}}{q^j-1}\right).
\]
It decreases strictly with \(j\).
Define \(v(q,j)=1/(j q^j)\) and \([u]_+=\max(u,0)\).
The sums
\begin{align*}
 S_g(x)&=\sum_{\mathfrak p,\,j\ge1}[g(q,j)-\lambda\log q]_+,\\
 S_v(x)&=\sum_{\mathfrak p,\,j\ge1}[v(q,j)-\lambda\log q]_+
       =A(x)-\lambda\psi_K(x)
\end{align*}
have finite support. Indeed \(g(q,j)\le q^{-j}\), by
\(\log(1+t)\le t\) and \(q^{-j}\le q^{-1}\), and
\(v(q,j)\le q^{-j}\) as well. A positive summand requires
\(q^j\log q<x\log x\).
Telescoping the exact increments gives, for every ideal
\(\mathfrak a\),
\begin{equation}\label{eq:sharp-price-bound}
 \log\frac{\sigma_K(\mathfrak a)}{N\mathfrak a}
      \le \lambda h(\mathfrak a)+S_g(x).
\end{equation}
For each prime ideal take exactly the powers for which
\(g(q,j)>\lambda\log q\). These powers form an initial
segment by monotonicity, and define an integral ideal
\(\mathfrak b_x\), for which \eqref{eq:sharp-price-bound}
is an equality. Powers at equality may be omitted.

\emph{The difference between the two optimized sums.}
Put \(Q=(3x)^{1/3}\). For sufficiently large \(x\) and
\(q\le Q\) the exponent \(k=\lfloor\log x/\log q\rfloor\)
is at least \(2\). The first exact increment is
\(\log(1+q^{-1})\ge 1/(2q)\), so it exceeds the budget
cost. For \(2\le j\le k\),
\[
 g(q,j)=\int_{q^{-j-1}}^{q^{-j}}\frac{dt}{1-t}
       \ge (1-q^{-1})q^{-j}\ge v(q,j).
\]
The first \(k\) powers can therefore be included in both
optimized sums, with any zero-price-difference power
contributing zero. At these powers the difference is
\(O(q^{-k-1})\) by the local logarithmic comparison preceding
\eqref{eq:ideal-supporting-line}. Any extra exact increments
have total at most \(\sum_{j>k}q^{-j}\le2q^{-k-1}\).
Since \(q^{k+1}>x\), the difference at each such prime ideal
is \(O(1/x)\). Each integer norm occurs for at most
\([K:\mathbb Q]\) prime ideals, because it must be a rational
prime power and there are at most that many primes above its
rational prime. Thus the total for \(q\le Q\) is \(O_K(x^{-2/3})\).

For \(q>Q\) there are no positive terms with \(j\ge3\)
in either sum, since \(q^3\log q>x\log x\). Uniformly \(q\ge2\),
\[
 g(q,1)=q^{-1}-\tfrac12 q^{-2}+O(q^{-3}),\qquad
 g(q,2)=q^{-2}+O(q^{-3}).
\]
Replacing \(g\) by these main terms in the positive parts
costs \(O_K(\sum_{n>Q}n^{-3})=O_K(x^{-2/3})\), by the
Lipschitz bound for \([\,\cdot\,]_+\).
In the first-power terms this gives a difference
\(-1/(2q^2)\) for \(Q<q\le x-3\) and zero for \(q>x\).
To see the former, for \(q\le x/2\) we have
\(q^{-1}-\lambda\log q\ge1/(2q)\). For \(x/2<q\le x-3\)
the derivative of \(t^{-1}-\lambda\log t\) is at most
\(-1/x^2\) on \([q,x]\), so the margin is at least
\(3/x^2>1/(2q^2)\). The remaining interval \(x-3<q\le x\)
accounts for \(O_K(x^{-2})\), since there are \(O_K(1)\)
prime ideals with those norms.

Let \(y=y(x)>1\) satisfy \(y^2\log y=x\log x\).
The model second increment \(q^{-2}\) is included up to \(y\).
The comparison second increment \(1/(2q^2)\) is included
up to \(\sqrt{x}\). For \(Q<q\le\sqrt{x}\) their difference
\(1/(2q^2)\) cancels the loss at the first power. Hence,
for large \(x\) with \(Q<\sqrt{x}<y<x\),
\begin{align}
 S_g(x)-S_v(x)={}&
 -\frac12\sum_{\substack{\mathfrak p\\ \sqrt{x}<q\le x}} q^{-2}
 +\sum_{\substack{\mathfrak p\\ \sqrt{x}<q\le y}} q^{-2}
 -\lambda\sum_{\substack{\mathfrak p\\ \sqrt{x}<q\le y}}\log q
 +O_K(x^{-2/3}).
 \label{eq:sharp-price-difference}
\end{align}
All three sums are over prime ideals, so equal norms
are counted separately.

For fixed \(K\), the prime ideal theorem gives
\(\vartheta_K(t):=\sum_{q\le t}\log q\sim t\).
Indeed the difference between \(\psi_K(t)\) and this
sum is \(O_K(\sqrt t\log^2 t)\) by summing the higher
powers over \(q\le\sqrt t\). Partial summation gives
\(P_K(t):=\#\{\mathfrak p:q\le t\}\sim
t/\log t\).
Using this last asymptotic in the tail identity for
\(\sum_{q>u}q^{-2}\) in Section~\ref{sec:grh} gives
\(\sum_{q>u}q^{-2}\sim 1/(u\log u)\).
For example, the boundary term is asymptotic to
\(-1/(u\log u)\) and the integral is asymptotic to
\(2/(u\log u)\), by integration by parts. Also
\(y/\sqrt{x}\to\sqrt2\): for fixed \(c>0\) the ratio
\((c\sqrt{x})^2\log(c\sqrt{x})/(x\log x)\) tends to
\(c^2/2\), so the increasing function \(t^2\log t\)
brackets \(y\) between \(c\sqrt{x}\) for any two \(c\)
straddling \(\sqrt2\).
Upon multiplying \eqref{eq:sharp-price-difference} by
\(\sqrt{x}\log x\), the three terms tend respectively to
\(-1\), \(2-\sqrt2\), and \(-(\sqrt2-1)\). Thus
\begin{equation}\label{eq:sharp-price-asymptotic}
 S_g(x)-S_v(x)=\frac{2-2\sqrt2+o_K(1)}{\sqrt{x}\log x}.
\end{equation}

\emph{Upper bound and a matching family of ideals.}
The Mertens identity \eqref{eq:ideal-mertens} gives
\[
 S_v(x)+\lambda x=\gamma+\log\kappa_K+\log\log x+H(x).
\]
For any ideal with \(x=h(\mathfrak a)>1\), substitute
this identity and \eqref{eq:sharp-price-asymptotic} into
\eqref{eq:sharp-price-bound}. By \eqref{eq:sharp-weighted-tail},
the resulting inequality is
\[
 \log\frac{\sigma_K(\mathfrak a)}{N\mathfrak a}
 \le \gamma+\log\kappa_K+\log\log x+
 \frac{\mathcal P_K(\log x)+2-2\sqrt2+o_K(1)}{\sqrt{x}\log x}.
\]
Since \(\mathcal P_K\) is bounded, exponentiating gives
\(U_K(\mathfrak a)\le \mathcal P_K(\log x)+2-2\sqrt2+o_K(1)\),
uniformly over the ideals as \(h(\mathfrak a)\to\infty\).

For the equality ideal \(\mathfrak b_x\), put
\(T_x=h(\mathfrak b_x)\).
We have
\begin{equation}\label{eq:sharp-height}
 T_x=x+O_K(\sqrt{x}\log^2 x).
\end{equation}
To verify this, first compare with \(\psi_K(x)\).
The condition for an exact first increment can differ from
\(q\le x\) only in \(x-3<q\le x\). This follows from
\(q^{-1}-1/(2q^2)\le\log(1+q^{-1})\le q^{-1}\)
and the margin estimate above. The contribution of the
difference there is \(O_K(\log x)\). For \(j\ge2\), every
selected exact power satisfies \(q^j<X=x\log x/\log 2\).
Using \(\vartheta_K(u)\ll_K u\), their total log norm
is at most
\[
 \sum_{2\le j\le\log X/\log 2}\vartheta_K(X^{1/j})
 \ll_K \sqrt X + X^{1/3}\log X\ll_K\sqrt X.
\]
The comparison powers with \(j\ge2\) have the same bound.
Thus \(T_x-\psi_K(x)=O_K(\sqrt{x\log x})\).
Now \(\psi_K(x)-x=O_K(\sqrt{x}\log^2 x)\) under
Dedekind RH by~\cite[Corollary~1.2]{GrenieMolteniPIT}.
This proves \eqref{eq:sharp-height}.

The equality in \eqref{eq:sharp-price-bound} includes
\(\lambda(T_x-x)\) in addition to the preceding expansion.
Because \(\lambda\) is the derivative of \(\log\log x\),
Taylor's theorem and \eqref{eq:sharp-height} give
\[
 \log\log T_x-\log\log x-\lambda(T_x-x)
 = O_K\!\left(\frac{(T_x-x)^2}{x^2\log x}\right)
 = o_K\!\left(\frac{1}{\sqrt{x}\log x}\right).
\]
Also \(\sqrt{T_x}\log T_x/(\sqrt{x}\log x)\to1\).
Exponentiating the equality at the actual height gives
\[
 U_K(\mathfrak b_x)=\mathcal P_K(\log x)+2-2\sqrt2+o_K(1).
\]
Taking \(x\) along a sequence for which \(\mathcal P_K(\log x)\to B_K\)
establishes the matching lower bound.

Finally, by the functional equation
\(\xi_K(1)-\xi_K(0)=2\xi_K(1)\), where
\(\xi_K=\Xi_K'/\Xi_K\).
The difference of the Hadamard expansions at \(1\) and \(0\)
is the absolutely convergent sum of \(1/[\rho(1-\rho)]\).
Under Dedekind RH it equals \(B_K\). This identifies the
coefficient in \eqref{eq:ideal-sharp}.
If Dedekind RH fails, the converse proof of Theorem~\ref{thm:ideal-robin}
applies to any fixed positive coefficient: only the order
\(O_K(1/(\sqrt{x}\log x))\) is used in the upper bound
on \(H(x)\). If the limsup were finite or \(-\infty\),
one such coefficient would work eventually, a contradiction.
The equivalence with \(C_K^\sharp+\varepsilon\) follows.
\end{proof}

\paragraph{Evaluation and dependence on the field.}
If \(\zeta_K(s)=\kappa_K/(s-1)+a_K+O_K(s-1)\), write
\(\gamma_K=a_K/\kappa_K\) for the Euler--Kronecker constant.
Logarithmically differentiating the completion at \(1\)
and using \(\psi_\Gamma(1)=-\gamma\) and
\(\psi_\Gamma(1/2)=-\gamma-2\log 2\) gives
\begin{align}
 C_K^\sharp={}&
 \log|D_K|+2\gamma_K
 -r_1(\gamma+\log(4\pi))
 -2r_2(\gamma+\log(2\pi))
 +4-2\sqrt2 .
 \label{eq:sharp-euler-kronecker}
\end{align}
For \(K=\mathbb Q\), \(\gamma_K=\gamma\) and \(\kappa_K=1\).
The normalized coefficient is \(4+\gamma-\log(4\pi)-2\sqrt2\),
approximately \(-0.782236\). Multiplying by \(e^\gamma\)
recovers Ramanujan's upper constant \(-1.393218\ldots\)
for the unnormalized divisor ratio~\cite{RamanujanNicolasRobin1997}.

For \(L=\log|D_K|\to\infty\), Ihara's upper bound
\(\gamma_K\le ((L/2+1)/(L/2-1))(2\log(L/2)+1)\)
under Dedekind RH for sufficiently large \(L\) gives
\(C_K^\sharp\le L+4\log L+O(1)\) with an absolute
implied constant. The signature terms in
\eqref{eq:sharp-euler-kronecker} are nonpositive.
Along quadratic fields, Ihara's fixed-degree lower bound
also gives \(\gamma_K\gg-\log L\) under Dedekind RH,
so \(C_K^\sharp=L+O(\log L)\) there. Consequently the
leading factor \(1\) of \(L\) is sharp for a
discriminant-only upper bound under ERH.
\cite[Section~1.6, Theorem~1 and Corollary~1 to Theorem~3]{Ihara2006}

The sharp coefficient applies to the Dirichlet specialization by
using each cyclotomic field in Theorem~\ref{thm:dirichlet-cyclotomic}.
Theorem~\ref{thm:ideal-sharp} and
\eqref{eq:sharp-euler-kronecker} are manuscript results.
The checked ideal and cyclotomic equivalences use
the sufficient coefficient in \eqref{eq:ideal-robin}.

\section{Dirichlet GRH and Dedekind ERH}\label{sec:dirichlet-erh}

\begin{theorem}[Dirichlet GRH]\label{thm:dirichlet-cyclotomic}
Every zero in \(0<\Re s<1\) of every Dirichlet \(L(s,\chi)\), over
all positive moduli and all characters, has real part \(1/2\) if
and only if \eqref{eq:ideal-robin} holds in every cyclotomic field
\(K=\mathbb Q(\zeta_m)\), \(m\geq1\), with its own norm cutoff.
\end{theorem}

\begin{proof}
For \(G=(\mathbb Z/m\mathbb Z)^\times\) and \(\chi\in\widehat G\),
let \(\chi^*\) denote the primitive character inducing \(\chi\).
The abelian zeta factorization in this case is
\begin{equation}\label{eq:cyclotomic-product}
 \zeta_{\mathbb Q(\zeta_m)}(s)=\prod_{\chi\in\widehat G}L(s,\chi^*).
\end{equation}
We check the Euler factors, including primes dividing \(m\).
For a rational prime \(\ell\), write \(m=\ell^a m'\) with
\((m',\ell)=1\). The inertia quotient is
\(G/I_\ell=(\mathbb Z/m'\mathbb Z)^\times\). The class of \(\ell\)
in this quotient is the Frobenius and has order \(f\), the residue
degree. There are \(g=|G/I_\ell|/f\) primes over \(\ell\),
each of norm \(\ell^f\). These assertions follow from cyclotomic
ramification and the Frobenius action on roots of unity
\cite[Ch.\,2 and 4]{WashingtonCyclotomic}.
The primitive character contributes a factor at \(\ell\) exactly
when \(\chi\) is trivial on \(I_\ell\). Among these characters every
\(f\)-th root of unity occurs \(g\) times at Frobenius, by restriction
of characters to its cyclic subgroup. The local product is thus
\((1-\ell^{-fs})^{-g}\), the Dedekind Euler factor. A trivial inertia
quotient has \(f=g=1\). Equality for \(\Re s>1\) gives
\eqref{eq:cyclotomic-product} by continuation.

All the factors in \eqref{eq:cyclotomic-product} are holomorphic
in the open strip. A zero of any one of them is a zero of the
product, and every zero of the product comes from a factor.
Every primitive character occurs in \eqref{eq:cyclotomic-product}
at its conductor. If \(\chi\) is imprimitive, then
\[
 L(s,\chi)=L(s,\chi^*)\prod_{\ell\mid m,\;\ell\nmid
                  \operatorname{cond}(\chi^*)}
                    (1-\chi^*(\ell)\ell^{-s}).
\]
The extra factors have no zeros for \(\Re s>0\). Thus the open-strip
assertion for all the cyclotomic zeta functions is equivalent to
Dirichlet GRH. Apply Theorem~\ref{thm:ideal-robin} in each cyclotomic
field.
\end{proof}

In Lean, the bridge
\codelink{Robin1984/GRH/CyclotomicFactorization.lean\#L201}{between Dirichlet and cyclotomic RH}
has the same two quantifiers used in this proof. The argument is
composed with the fieldwise ideal equivalence in
\codelink{Solution.lean\#L56}{the advertised Dirichlet theorem}.
In particular the cyclotomic statement enters as a proved
intermediate result, while the theorem still speaks directly
about Dirichlet \(L\)-functions.

\begin{theorem}[Dedekind ERH]\label{thm:dedekind-erh}
Every zero in \(0<\Re s<1\) of \(\zeta_K(s)\), for every number field
\(K\), has real part \(1/2\) if and only if \eqref{eq:ideal-robin} holds
in every number field.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:ideal-robin} for each \(K\). The threshold
in each inequality may depend on \(K\).
\end{proof}

In particular Dedekind ERH implies Dirichlet GRH. Over a general
base field \(K\), a finite-order Hecke character factors through
the Galois group of a finite abelian extension \(E/K\) by global
reciprocity~\cite{ArtinTateCFT}. The Artin factorization is
\[
  \zeta_E(s)=\prod_{\eta\in\widehat{\operatorname{Gal}(E/K)}}L(s,\eta),
\]
where the factors are the Hecke \(L\)-functions with their primitive
local factors, and the trivial factor is \(\zeta_K(s)\).
All the factors are holomorphic in \(0<\Re s<1\). Thus a zero
off the critical line of any one factor would be a zero of
\(\zeta_E\) there. The trivial Hecke character over each \(K\)
gives the converse. Dedekind ERH is therefore equivalent to the
critical-line assertion over all fields for finite-order Hecke
characters. Brauer induction and induction invariance of Artin
\(L\)-functions write each Artin \(L\)-function as a quotient of
products of such Hecke factors over intermediate fields
\cite{BrauerArtin1947}. This also excludes Artin zeros and poles
off the critical line in the open critical strip under Dedekind ERH.
The next criterion includes Hecke characters of infinite order
and higher-rank standard functions.

\section{The exact classical criteria}\label{app:classical-criteria}

For a positive integer $n$, let
\[
  \sig(n)=\sum_{d\mid n}d,
  \qquad
  \A(n)=\frac{\sig(n)}{n},
\]
and let $\euler$ be the Euler--Mascheroni constant.  Robin's theorem is the
following exact criterion.  Throughout, $\RH$ denotes the standard
zero-locus formulation: every zero $s$ of the analytically continued
Riemann zeta function which is neither a negative even integer nor the pole
at $1$ satisfies $\Re s=1/2$.  This is also Mathlib's definition of
\leanname{RiemannHypothesis}; it is stronger in presentation, but equivalent
in the usual way, to saying that zeta has no zero with $\Re s>1/2$.

\begin{theorem}[Robin~\cite{Robin1984}]\label{thm:main}
The Riemann hypothesis holds if and only if
\begin{equation}\label{eq:robin}
  \sig(n)<e^{\euler}n\log\log n
\end{equation}
for every integer $n>5040$.
\end{theorem}

The cutoff is part of the theorem.  In particular, the result is not merely
an eventual estimate.  It combines an analytic argument above an explicit
height with a finite proof below that height.

The second principal result makes Robin's extremal reduction explicit.  For
$\eps>0$, put
\begin{equation}\label{eq:ca-objective}
  Q_{\eps}(m)=\frac{\sig(m)}{m^{1+\eps}}
             =\frac{\A(m)}{m^{\eps}}.
\end{equation}
We say that $N>1$ is colossally abundant with parameter $\eps$ if
$Q_{\eps}(m)\le Q_{\eps}(N)$ for every $m>1$.

\begin{theorem}\label{thm:ca-main}
The Riemann hypothesis holds if and only if \eqref{eq:robin} holds for every
$N>5040$ which is colossally abundant with some positive parameter.
\end{theorem}

Write $H_n=\sum_{k=1}^n 1/k$.  Lagarias proved the following elementary
reformulation of the Riemann hypothesis~\cite{Lagarias2002}.

\begin{theorem}[Lagarias]\label{thm:lagarias}
The Riemann hypothesis holds if and only if every positive integer $n$
satisfies
\begin{equation}\label{eq:lagarias}
  \sig(n)\le H_n+e^{H_n}\log H_n.
\end{equation}
\end{theorem}

Colossally abundant numbers were introduced by Alaoglu and
Erd\H{o}s~\cite{AlaogluErdos1944}; their use in the criterion is
due to Robin. The exact threshold \(5040\) requires a separate
finite argument. Appendix~\ref{sec:informal} gives the proof
roadmap and checked dependencies for the classical criteria.
It includes the extremal reduction, the finite certificates,
the explicit large-height estimate and the Nicolas--Landau
converse. Appendix~\ref{sec:lagarias} gives the transfer to the
harmonic-number bound.

\section{Critical-line location with prescribed multiplicities}
\label{sec:multiplicity}

The triangular bound controls the locations of the zeros. A second test
records the order at each point, including zeros shared by several
factors. We use the sublevel-area test for simple zeros developed in
\emph{Prime Factor Oscillations} and extend its threshold to any
nonnegative integer.\footnote{See
\href{https://github.com/kimihiro64/prime-factor-oscillations/blob/5aa03e03423b7f9cee75f31798e9d68dde8c5dbf/PrimeFactorOscillations/Helpers/ZeroSmallValueArea.lean}{\texttt{ZeroSmallValueArea.lean}}
and the coprimality application
\href{https://github.com/kimihiro64/prime-factor-oscillations/blob/5aa03e03423b7f9cee75f31798e9d68dde8c5dbf/PrimeFactorOscillations/Assembly/CarmichaelSimplicityCriterion.lean}{\texttt{CarmichaelSimplicityCriterion.lean}}.}
For a holomorphic function \(F\) with a nonzero germ at \(w\), let
\[
 A_F(w,R,\eta)=
 \operatorname{area}\{z\in\mathbb C:|z-w|<R,\ |F(z)|\leq\eta\}.
\]
For every integer \(B\geq 0\),
\begin{equation}
 \operatorname{ord}_w F\leq B
 \quad\Longleftrightarrow\quad
 \exists R>0:\quad
 A_F(w,R,\varepsilon^{B+1})=o(\varepsilon^2)
 \quad(\varepsilon\downarrow0).
 \label{eq:order-area-threshold}
\end{equation}
The disk on the right is taken inside the domain of \(F\).
To prove \eqref{eq:order-area-threshold}, write
\(F(z)=(z-w)^m g(z)\), with \(m=\operatorname{ord}_w F\) and
\(g(w)\ne0\). Choose \(r>0\) so the closed disk of radius \(r\)
lies in the domain and \(0<c\leq|g(z)|\leq C\) on it.
For \(m=0\) the sublevel area in that disk is zero for \(\eta<c\).
For \(m>0\) and \(0<\eta<cr^m\), the sublevel set contains
the disk of radius \((\eta/C)^{1/m}\) and is contained in the
closed disk of radius \((\eta/c)^{1/m}\). Hence
\[
 \pi(\eta/C)^{2/m}\leq A_F(w,r,\eta)\leq\pi(\eta/c)^{2/m}.
\]
Substituting \(\eta=\varepsilon^{B+1}\) makes the area divided by
\(\varepsilon^2\) comparable to
\(\varepsilon^{2(B+1)/m-2}\). Its exponent is positive exactly
when \(m\leq B\). If \(m>B\), start with any proposed disk of
radius \(R\) and use the lower bound in a smaller disk of radius
at most \(r\) and \(R\). The area ratio in the proposed disk is
then bounded below by a positive constant or diverges. This
proves both directions. Taking \(B=1\) and putting
\(\eta=\varepsilon^2\) gives \(A_F(w,R,\eta)=o(\eta)\).

Suppose a chosen factorization on the strip has the form
\[
 F(s)=U(s)\prod_{j=1}^{r}F_j(s)^{e_j},
\]
where \(U\) is holomorphic and nowhere zero, the \(F_j\) are holomorphic
with nonzero germs, and \(e_j\) are positive integers. Fix lower bounds
\(b_j(w)\le\operatorname{ord}_w F_j\). The basic choice is \(b_j(w)=1\)
at a zero of \(F_j\) and \(0\) elsewhere. A known order or a larger
proved lower bound can be used at an exceptional point. Set
\(B_F(w)=\sum_{j=1}^{r}e_j b_j(w)\). Factoring each germ gives a
product of units times a power of \(s-w\), whose exponent is the
sum of the factor orders with their weights. In particular,
\[
 \operatorname{ord}_w F-B_F(w)
  =\sum_{j=1}^r e_j\bigl(\operatorname{ord}_w F_j-b_j(w)\bigr).
\]
All terms are nonnegative and each \(e_j>0\). The area test with
cap \(B_F(w)\) therefore holds exactly when every factor attains
its lower bound. At a common zero the contributions add.
If simplicity is required away from a factor's intrinsic center, its
condition at that center can instead be omitted in the factorwise test.
If an exact central order is prescribed, it can be tested by applying
\eqref{eq:order-area-threshold} at that order and, for positive order,
requiring failure at the preceding integer.

Thus the combined location and multiplicity assertion is equivalent to
\eqref{eq:order-area-threshold} at every point of the open critical strip
with cap \(0\) off the line and cap \(B_F(w)\) on the line. Equivalently,
one can use the corrected Robin inequality or the triangular inequality
from the corresponding theorem for location, and test area only on the
line.

For a completed function, apply the test to its holomorphic germ
after clearing the poles of the completion. In particular the
Dedekind norm twist uses \(\Xi_K(s+it)\), which clears the
translated boundary poles. At a pole of an individual Gamma factor,
use the completed germ so that cancellation is accounted for.
For meromorphic germs the identity
\(\operatorname{ord}_w(GF)=\operatorname{ord}_w G+
\operatorname{ord}_w F\) counts poles with negative order.
For a standard unitary completion on \(\Re w=1/2\), the Gamma
shift bound in Section~\ref{sec:grand-research} makes the Gamma
factors holomorphic units at \(w\). For Dedekind and primitive
Dirichlet completions these factors are units throughout the open
strip. Multiplication by a holomorphic unit preserves the order
and either area test. We may therefore use the following arithmetic
carriers, whose identities hold first in the half-plane of absolute
convergence and then by continuation:
\begin{align*}
 C_{\chi}(s)
 &=\frac{L(s,\chi)}{L(s+1,\chi)}
   =\sum_{n\ge1}\frac{\chi(n)\varphi(n)}{n^{s+1}},\\
 C_K(s)
 &=\frac{\zeta_K(s)}{\zeta_K(s+1)}
   =\sum_{\mathfrak a\ne(0)}
     \frac{\varphi_K(\mathfrak a)}{(N\mathfrak a)^{s+1}},
 \qquad
 \varphi_K(\mathfrak a)=N\mathfrak a
         \prod_{\mathfrak p\mid\mathfrak a}(1-(N\mathfrak p)^{-1}).
\end{align*}
The ideal sum is over nonzero integral ideals. Both identities follow
by taking local geometric series with the coprimality weight at each
positive exponent. The denominators are nonzero on the strip. For an
individual automorphic \(L\)-function use
\(C_\pi(s)=Z_\pi(s)/L(s+1,\pi)\), where \(Z_\pi\) is its individual
pole-cleared completion. The finite part \(L(s,\pi)/L(s+1,\pi)\) has local
factors
\[
 \prod_{j=1}^n
   \frac{1-\alpha_{\pi,j}(\mathfrak p)q^{-s-1}}
        {1-\alpha_{\pi,j}(\mathfrak p)q^{-s}},
 \qquad q=N\mathfrak p .
\]
For each Satake coordinate the factor at exponent \(k\ge1\) is
\((1-q^{-1})\alpha_{\pi,j}(\mathfrak p)^k\), with constant term \(1\).
Use the ramified parameters from the local standard factor, padded by
zeros as above. The individual completions measure the orders of the
original functions. Testing a paired completion instead adds the orders
of both members.

For Dirichlet GRH the natural additional requirement is simplicity
for each character. Finite Euler factors for imprimitive characters
are units in the open strip. For Dedekind ERH use the exponents of the
specified holomorphic factorization, for example the character
factorization of an abelian field. In a full irreducible Artin
factorization, the exponents are the multiplicities in the permutation
representation. Using all these factors as holomorphic functions for
an arbitrary field requires their holomorphy. Even in the known
holomorphic cases, the exponents can exceed one. For the \(S_3\)
splitting field of \(X^3-2\), the standard two-dimensional constituent
occurs twice in the regular representation. A zero of its holomorphic
\(L\)-function therefore contributes at least two to the order of the
Dedekind zeta function. In the standard-family case, apply the criterion to each
individual cuspidal standard completion and specify any intrinsic
central exceptions. Higher central orders can occur already in degree
two; the level \(389\) elliptic curve \texttt{389a1} supplies an
example.\footnote{\href{https://www.lmfdb.org/EllipticCurve/Q/389a1/}
{LMFDB entry for \texttt{389a1}} records analytic rank two.}
The location equivalences above and the area threshold together give
criteria with the chosen multiplicity requirements. Proving the
resulting area bounds is an additional assertion.

\subsection{Multiplicity from the same prime-power remainder}

For a triangular remainder \(R_Z\) as in
\eqref{eq:grand-mellin-transform}, its square-root bound is equivalent
to the location condition, and the forward direction of that equivalence
gives \(|R_Z(x)|=O_Z(\sqrt{x})\). Under these equivalent conditions,
\(\mathcal{M}R_Z(s)\) is an absolutely convergent integral for
\(\Re s>1/2\). Equation~\eqref{eq:grand-mellin-transform} holds there by
analytic continuation. Let \(w=1/2+i\gamma\), \(s=w+\delta\) with
\(\delta>0\), and set
\[
 D_Z(w,\delta)=\delta\,s(s+1)
       \int_1^\infty R_Z(x)x^{-s-1}\,dx .
\]
The logarithmic derivative of \(F_Z\) is
\(\operatorname{ord}_w F_Z/(s-w)\) plus a function holomorphic in a
neighborhood of \(w\). Thus
\[
 \lim_{\delta\downarrow0}D_Z(w,\delta)=\operatorname{ord}_w F_Z.
\]
The limit exists also at a nonzero value of \(F_Z\), where it is zero.
Consequently the area bound at a prescribed maximum order
\(B\in\mathbb Z_{\ge0}\) has a test involving the very same arithmetic
remainder:
\begin{equation}
 \Re D_Z(w,\delta)\ \le\ B+\tfrac12
 \qquad\text{for every sufficiently small }\delta>0 .
 \label{eq:triangular-order-test}
\end{equation}
The half-integer threshold uses the fact that the limit is an integer.
Changing variables \(x=e^u\) identifies the integral as the exponentially
damped Fourier transform of \(e^{-u/2}R_Z(e^u)\) at frequency \(\gamma\).
Thus the square-root bound and the boundary tests
\eqref{eq:triangular-order-test} use one arithmetic input. The order of
the full completion agrees with this limit when the additional completion
factor is a unit at \(w\). In general, if that factor is \(G_Z\), the
expression for the full completion includes
\(\delta G_Z'(s)/G_Z(s)\). For a holomorphic product, the boundary
test with the sum of proved lower bounds as cap enforces equality
factor by factor because each excess order is nonnegative.

\subsection{A global mean-square criterion}

One can test all ordinates together. Assume the location inequality for
\(R_Z\) and put \(A_Z(t)=e^{-t/2}R_Z(e^t)\) for \(t\ge0\), extended by
zero for \(t<0\). Write \(\rho_\gamma=1/2+i\gamma\) and
\(m_\gamma=\operatorname{ord}_{\rho_\gamma}F_Z\). In the following sums,
the ordinates with \(m_\gamma>0\) are distinct. The inversion
\eqref{eq:grand-zeros-inversion} gives
\begin{equation}
 A_Z(t)=
 \sum_{\gamma}
 \frac{m_\gamma}{\rho_\gamma(\rho_\gamma+1)}\,e^{i\gamma t}
 +o(1)\qquad(t\to\infty).
 \label{eq:multiplicity-log-series}
\end{equation}
The sum converges absolutely and uniformly. Zeros strictly to the
left of the line contribute \(o(1)\) by dominated convergence using
the summable inverse Mellin weights. For the real paired data, the
conjugate zeros make the displayed series real. For an individual
complex factor, use its own complex prime-power coefficients and
omit the real part in the inversion, which follows from the same
absolute convergence and uniqueness. Pure norm translates use
the corresponding translated ordinate and polar term.

Use the Fourier convention
\(\widehat k(\gamma)=\int_{\mathbb R}k(v)e^{-i\gamma v}\,dv\).
For \(a=1,2\), put
\[
 g_a(v)=\frac{e^{-v^2/(4a)}}{\sqrt{4\pi a}},\qquad
 k_a=\Bigl(\frac{d}{dv}+\tfrac12\Bigr)
     \Bigl(\frac{d}{dv}+\tfrac32\Bigr)g_a,\qquad
 H_a(t)=\int_{\mathbb R}k_a(v)A_Z(t-v)\,dv .
\]
In particular, \(\widehat k_a(\gamma)=
\rho_\gamma(\rho_\gamma+1)e^{-a\gamma^2}\).
Let \(E\subset\mathbb R\) be a finite set of ordinates at which a
different order is allowed. Define \(\widetilde H_a(t)\) by subtracting,
for \(\gamma\in E\), the terms \(h_a(\gamma)e^{i\gamma t}\), where
\[
 h_a(\gamma)=\lim_{T\to\infty}\frac1T
               \int_0^T H_a(t)e^{-i\gamma t}\,dt .
\]
The basic case is \(E=\varnothing\). All transforms
use the arithmetic remainder and the chosen exceptional ordinates.

\begin{equation}
 \lim_{T\to\infty}\frac1T\int_0^T|\widetilde H_1(t)|^2\,dt
 \ \le\ \limsup_{t\to\infty}\Re\widetilde H_2(t)
 \label{eq:global-multiplicity-energy}
\end{equation}
holds if and only if every zero on the line outside \(E\) is simple.
To see this, convolve \eqref{eq:multiplicity-log-series} termwise
with \(k_a\in L^1(\mathbb R)\). The remainder is bounded and tends
to zero at positive infinity, so its convolution also tends to zero.
The smoothed series has coefficient
\(m_\gamma e^{-a\gamma^2}\). Averaging its product with
\(e^{-i\gamma t}\) recovers that coefficient, giving the asserted
exception removal.\footnote{For logarithmic frequency recovery in the
zeta setting, see
\href{https://github.com/kimihiro64/prime-factor-oscillations/blob/5aa03e03423b7f9cee75f31798e9d68dde8c5dbf/PrimeFactorOscillations/Helpers/XiZeroLogSpectrum.lean}{\texttt{XiZeroLogSpectrum.lean}}.}
\paragraph{Error bounds and nearby ordinates.}
For one individual function, let \(r_Z(t)\) be the difference
between \(A_Z(t)\) and the line series in
\eqref{eq:multiplicity-log-series}, defined also for \(t<0\).
By \eqref{eq:grand-zeros-inversion} there is a constant \(C_Z\)
for which, at \(t\ge0\),
\[
 |r_Z(t)|\leq\mathcal E_Z(t):=
 C_Z(1+t)e^{-t/2}
 +\sum_{\substack{\rho\notin\{0,-1\}\\\Re\rho<1/2}}
  \frac{e^{-(1/2-\Re\rho)t}}{|\rho(\rho+1)|}.
\]
The sum repeats a zero of order \(m\) exactly \(m\) times.
The weights have finite total mass. At any \(d>0\), the part
with \(1/2-\Re\rho\ge d\) is bounded by that total mass times
\(e^{-dt}\). The other part is bounded by the weight of
\(0<1/2-\Re\rho<d\), which tends to zero as \(d\downarrow0\).
This proves decay even when no uniform positive horizontal gap
is available.

Write the smoothed signal as the line series with coefficients
\(m_\gamma e^{-a\gamma^2}\) plus \(r_{Z,a}=k_a*r_Z\).
The explicit kernel is
\[
 k_a(v)=\left(\frac{v^2}{4a^2}-\frac{v}{a}
                +\frac34-\frac1{2a}\right)g_a(v).
\]
Let \(M_Z=\sup_{\mathbb R}|r_Z|\), which is finite by the
series bound and the zero extension of \(A_Z\), and choose
\(C_a'\) so \(|k_a(v)|\le C_a'(1+v^2)e^{-v^2/(4a)}\).
Splitting the integral at \(|v|=t/2\) gives, for \(t\ge2\),
\begin{equation}\label{eq:smoothing-error}
 |r_{Z,a}(t)|
 \leq \|k_a\|_1\,\mathcal E_Z(t/2)
       +M_Z C_a''e^{-t^2/(32a)},
 \quad
 C_a''=C_a'\int_{\mathbb R}(1+v^2)e^{-v^2/(8a)}\,dv.
\end{equation}
For the inner part, \(\mathcal E_Z\) is decreasing on
\([1,\infty)\); for the outer part the Gaussian supplies the
displayed tail. For norm twists these bounds apply in the
translated ordinate coordinates used by the Dedekind test.

For an ordinate \(u\), the finite-time average used to compute
\(h_a(u)\) differs from \(m_u e^{-au^2}\) by a quantity of modulus
at most
\[
 \frac{1}{T}\int_0^T|r_{Z,a}(t)|\,dt
 +\sum_{\gamma\ne u}m_\gamma e^{-a\gamma^2}
       \min\!\left(1,\frac{2}{T|\gamma-u|}\right).
\]
Indeed, the average of \(e^{i(\gamma-u)t}\) is bounded by
the displayed minimum. The error converges to zero by
\eqref{eq:smoothing-error} and dominated convergence over the
absolutely summable Gaussian weights. This argument needs no
global minimum spacing of distinct zeros. Nearby frequencies
can slow finite-time recovery, while coincident frequencies
contribute a single coefficient with their total order.

The energy computation has the same control. Put
\(v_\gamma=m_\gamma e^{-\gamma^2}\) for the retained ordinates
and \(V=\sum_\gamma v_\gamma\). The cross terms at distinct
frequencies in the average squared modulus are bounded by
\[
 \sum_{\gamma\ne\gamma'}v_\gamma v_{\gamma'}
        \min\!\left(1,\frac{2}{T|\gamma-\gamma'|}\right),
\]
with both indices restricted to the retained set. The contribution
from replacing the line series by the smoothed signal is at most
\(T^{-1}\int_0^T (2V|r_{Z,1}(t)|+|r_{Z,1}(t)|^2)\,dt\).
Both errors tend to zero. In particular high orders enter
with full weight \(m_\gamma\) in the recovered coefficient and
with \(m_\gamma^2\) in the energy.

Orthogonality of distinct frequencies in the mean and absolute
convergence give the left side of
\eqref{eq:global-multiplicity-energy} as
\(\sum_{\gamma\notin E}m_\gamma^2e^{-2\gamma^2}\).
The real part of the \(a=2\) series is at most the sum of its
nonnegative coefficients. It approaches that bound arbitrarily far
out. For a finite set of frequencies, take the difference of two
arbitrarily distant indices in a convergent subsequence of
\((e^{i\gamma n})_\gamma\) in the finite torus. At those differences all
the phases approach \(1\). Absolute convergence makes the tail of the
infinite series arbitrarily small. The right side is therefore
\(\sum_{\gamma\notin E}m_\gamma e^{-2\gamma^2}\).
Their difference is the sum of
\(m_\gamma(m_\gamma-1)e^{-2\gamma^2}\), which vanishes exactly
when every retained zero is simple.

For a chosen positive factorization, apply
\eqref{eq:global-multiplicity-energy} to the individual factors and
sum the two sides with the factorization weights \(e_j\). This gives
one inequality for the product. A common zero contributes once to
each factor's test, and its order in the product is the weighted
sum. To test a prescribed exact order \(r\) at an exceptional
ordinate \(\gamma\), add
\(\lvert h_1(\gamma)-r e^{-\gamma^2}\rvert^2\) to the left side for
that factor. Under the location criterion, the resulting inequality
requires those exact orders and simplicity at every remaining
zero. If \(G_Z\) is the additional factor in the full completion,
set \(g_\gamma=\operatorname{ord}_{\rho_\gamma}G_Z\), allowing negative
orders at poles. Before removing exceptional frequencies, add
\[
 \sum_{\gamma:\,g_\gamma\ne0}
       g_\gamma e^{-a\gamma^2}e^{i\gamma t}
\]
to \(H_a\). The sum is finite for the gamma, exponential, and
polynomial factors used here. The resulting coefficients use the
orders in the full completion. When \(G_Z\) is a unit on the line,
the inversion in \eqref{eq:multiplicity-log-series} gives these
multiplicities directly.

\subsection{Four conditional multiplicity equivalences}

The area calculation above detects a local order bound on a
holomorphic germ. The advertised Lean theorems instead test the
same zero-order assertions by the arithmetic mean-square criterion.
The \codelink{Robin1984/GRH/StandardAutomorphicMultiplicity.lean\#L90}{standard-family multiplicity proof}
uses the individual completed functions and their logarithmic
data. The \codelink{Robin1984/GRH/DedekindTriangular.lean\#L539}{Dedekind prescribed-order proof}
uses the prime ideals of the field directly. The
\codelink{Robin1984/GRH/HeckeStandardRankOne.lean\#L80}{rank-one prescribed-order theorem}
combines this Dedekind test with the individual pole-free Hecke
tests and shifts the norm-character ordinates.

Write \(\mathcal E(Z;E)\) for the mean-square limit on the left of
\eqref{eq:global-multiplicity-energy}, including the completion
correction where needed. Write \(\mathcal S(Z;E)\) for the limit superior
on the right. For a finite set \(J\) and prescribed
orders \(r(\gamma)\ge0\) on \(J\), put
\[
 \mathcal P(Z;J,r)
 =\sum_{\gamma\in J}
       \bigl|h_1(\gamma)-r(\gamma)e^{-\gamma^2}\bigr|^2.
\]
Here \(h_1\) is computed before removing the ordinates in \(E\).
Thus \(E\setminus J\) permits arbitrary orders, and \(J\) prescribes
exact orders. Orders prescribed outside \(E\) are also subject to the
simplicity requirement.

\begin{theorem}[RH and simplicity]\label{thm:rh-multiplicity}
Assume the Riemann hypothesis. Every nontrivial zero of \(\zeta\)
is simple if and only if
\[
 \mathcal E(\zeta;\varnothing)\le\mathcal S(\zeta;\varnothing).
\]
The input is \(R_Z\) for \(Z=\zeta_{\mathbb Q}\).
\end{theorem}

\begin{theorem}[Dirichlet GRH and simplicity]\label{thm:grh-multiplicity}
Assume Dirichlet GRH. Every nontrivial zero of every Dirichlet
\(L\)-function is simple if and only if, for every Dirichlet character
\(\chi\),
\[
 \mathcal E(L(\cdot,\chi);\varnothing)
 \le\mathcal S(L(\cdot,\chi);\varnothing).
\]
It suffices on both sides to take primitive characters.
\end{theorem}

\begin{theorem}[Dedekind ERH and simplicity]\label{thm:erh-multiplicity}
Let \(K\) be any number field and assume Dedekind RH for \(K\).
Every nontrivial zero of \(\zeta_K\) is simple if and only if
\[
 \mathcal E(\zeta_K;\varnothing)\le\mathcal S(\zeta_K;\varnothing).
\]
The arithmetic input is \(R_{\zeta_K}\), with one term of weight
\(\log N\mathfrak p\) for each prime ideal power in the triangular sum.
\end{theorem}

\begin{theorem}[Multiplicity in a positive Dedekind factorization]
\label{thm:erh-factorwise-multiplicity}
Assume Dedekind ERH. Fix a positive holomorphic factorization
\(\zeta_K=U_K\prod_{j\in I_K}L_{K,j}^{e_{K,j}}\) on the strip for
each field in the test, with \(U_K\) a unit and factors admitting
the prime-power inversion above. Then for every such \(K\) and
\(w\) on the line,
\[
 \operatorname{ord}_w\zeta_K
  =\sum_{j\in I_K}e_{K,j}\,\mathbf1_{\{L_{K,j}(w)=0\}}
\]
if and only if, for every such \(K\),
\[
 \sum_{j\in I_K}e_{K,j}\mathcal E(L_{K,j};\varnothing)
 \le
 \sum_{j\in I_K}e_{K,j}\mathcal S(L_{K,j};\varnothing).
\]
In a full holomorphic Artin factorization the weights are the
irreducible multiplicities of the permutation representation.
\end{theorem}

\begin{theorem}[Grand RH and multiplicity of standard \(L\)-functions]
\label{thm:grand-multiplicity}
Assume the critical-line condition for the standard family. For each
individual unitary cuspidal standard \(L\)-function over a number
field, fix finite sets \(E_\pi,J_\pi\) and orders \(r_\pi\) as above.
All nontrivial zeros outside \(E_\pi\)
are simple and all orders on \(J_\pi\) equal \(r_\pi\), for every
\(\pi\), if and only if, for every \(\pi\),
\[
 \mathcal E(L(\cdot,\pi);E_\pi)
 +\mathcal P(L(\cdot,\pi);J_\pi,r_\pi)
 \le \mathcal S(L(\cdot,\pi);E_\pi).
\]
An intrinsic center can be included in \(E_\pi\) with its order
left free or placed in \(J_\pi\) with an exact order specified.
For a pure norm twist of the trivial character use the untranslated
zeta function, shifting the prescribed ordinates accordingly.
\end{theorem}

\begin{proof}
The RH and Dirichlet statements apply
\eqref{eq:global-multiplicity-energy} to the individual functions.
The additional Euler factors of an imprimitive character are units
in the open strip.

For Theorem~\ref{thm:erh-multiplicity}, use \(F_K(s)=(s-1)\zeta_K(s)\).
Its logarithmic derivative for \(\Re s>1\) is
\[
 \frac{F_K'}{F_K}(s)=\frac{1}{s-1}
    -\sum_{\mathfrak p}\sum_{j\ge1}
      \log N\mathfrak p\,(N\mathfrak p)^{-js}.
\]
The series is absolutely convergent in this half-plane. The completed
pole-cleared function \(s Z_\infty(K,s)F_K(s)\) is entire of order at
most one. The reciprocal of \(Z_\infty(K,s)\) is a product of
reciprocal Gamma factors and exponentials of linear functions, each
entire of order at most one. Multiplying the two functions gives
\(s F_K(s)\) by analytic continuation. Removing the factor \(s\)
preserves the order-one bound, so the inversion applies to \(F_K\).
The simple pole at \(1\) and nonvanishing of \(\zeta_K\) on
\(\Re s=1\) make \(F_K\) nonvanishing on \(\Re s\ge1\).
Dedekind RH then gives \(\Re s\le1/2\) at every zero of \(F_K\).
The factor \(s-1\) is a unit throughout the open strip, so the
order at each critical-line zero is the order of \(\zeta_K\).

In Theorem~\ref{thm:erh-factorwise-multiplicity}, positivity of the
factorization makes every zero of a factor in the open strip a zero
of \(\zeta_K\), hence a critical-line zero under ERH.
The difference of the two weighted sums is nonnegative and is zero
precisely when each factor has only simple zeros. Additivity of
orders gives the displayed equality, including coincidences between
different factors. For Grand RH the difference of the two sides is
again a sum of nonnegative multiplicity terms plus the squares in
\(\mathcal P\). Each vanishes precisely at the claimed orders.
\end{proof}

The four equivalences assume the corresponding location hypothesis.
Combining any of them with the location equivalence gives a
simultaneous arithmetic criterion for location and the specified
orders. The direct Dedekind test applies to every number field using
its own prime ideals. The factorwise refinement uses a supplied
holomorphic factorization. An application of that refinement with
all irreducible Artin factors requires their holomorphy.

\section{Related zero-location and multiplicity criteria}\label{sec:comparison-criteria}
\label{sec:riesz-comparison}

\emph{The Riemann zeta function.} Write
\(\psi(t)=\sum_{n\leq t}\Lambda(n)\). For \(x\geq2\) the
triangular remainder for \(\zeta_{\mathbb Q}\) satisfies
\[
 R_{\zeta_{\mathbb Q}}(x)=\frac{2}{x}
       -\frac{1}{x}\int_2^x(\psi(t)-t)\,dt .
\]
Johnston~\cite[Lemmas~2.6 and~2.8 in the arXiv version]{JohnstonAveragePrimeCount}
proves an absolute \(O(x^{3/2})\) bound on the integral under RH.
If RH fails, his negative oscillation result with \(c=0\) gives
values of the integral below \(-c_1 x^{3/2+\eta}\) at arbitrarily
large \(x\), for some \(c_1,\eta>0\). Thus the exact eventual
one-sided \(O(\sqrt{x})\) criterion in the zeta case already follows
from Johnston's results.

\emph{Smoothed prime ideals.} For \(Z=\zeta_K\), the sum subtracted in
\eqref{eq:grand-rh-prime-power} is
\(x^{-1}\int_1^x\psi_K(t)\,dt\), with \(\psi_K\) defined in
Section~\ref{sec:grh}. This is the first Riesz mean of Greni\'e and
Molteni divided by \(x\). Their explicit two-sided estimate under
Dedekind RH implies the one-sided bound used here
\cite[Theorem~1.1]{GrenieMolteniSmoothed}. The converse can be obtained
from the same first-mean Mellin formula by Landau's argument, as in
the proof of Theorem~\ref{thm:grand-triangular}. Consequently the
fieldwise one-sided condition and their explicit estimates are
equivalent through Dedekind RH in the stated range. The explicit
two-sided estimate also supplies quantitative information. The
ideal-divisor inequality \eqref{eq:ideal-robin} gives a separate
norm-budget form with an explicit correction coefficient and a
field-dependent cutoff.

\emph{Inverse Dirichlet series.} Dixit, Gupta, and Vatwani
\cite[Theorem~1.4]{DixitGuptaVatwani2022} use coefficients \(c_K(n)\)
of \(1/\zeta_K(s)\) and the Mellin--Barnes kernel \(Z_{r_1,r_2}\)
associated with \(\Gamma(s/2)^{r_1}\Gamma(s)^{r_2}\).
Their statistic is
\[
 P_K(y)=\sum_{n\geq1}\frac{c_K(n)}{n}
            Z_{r_1,r_2}(\sqrt{y}/n).
\]
The estimate \(P_K(y)=O_{K,\delta}(y^{-1/4+\delta})\) for every
\(\delta>0\) implies Dedekind RH. Their GRH asymptotic has a
signature-dependent logarithmic term when \(r_1+r_2-1>0\).
For unit rank zero, which includes \(\mathbb Q\) and the
imaginary quadratic fields, the decay estimate and our triangular
test are equivalent through Dedekind RH. In higher unit rank the
triangular test implies the RH asymptotic with its extra term.
The inverse-series theorem gives the implication from the raw
decay estimate to RH. These directions give no strict separation
between the arithmetic tests in general.
Garg and Maji give criteria for a class of \(L\)-functions, including
full-level holomorphic Hecke eigenforms, using exponential weights on
inverse Dirichlet coefficients~\cite[Theorem~3.10 and
Corollary~3.12]{GargMajiGrand}. Our triangular statistic is a finite
sum at each \(x\). Its Mellin transform contains the logarithmic
derivative \(Z'/Z\) with denominator \(s(s+1)\), so a zero of any order
contributes a simple pole with residue proportional to its order.
Section~\ref{sec:multiplicity} uses this fact to detect multiplicity.

\emph{Li coefficients and the choice of test.}
For the unitary cuspidal standard family over \(\mathbb Q\)
in Lagarias's formulation, nonnegativity of the real parts
of all the Li coefficients is equivalent to the critical-line
condition~\cite[Theorem~2.4]{LagariasAutomorphicLi}.
For a common standard test, both criteria therefore have
the same logical strength. The Li test uses one inequality
at each positive integer index of the sequence attached
to the completed function. The triangular test uses the
finite sum of local logarithmic coefficients at each
real cutoff \(x\). Its forward proof is an explicit formula
with absolutely summable zero weights
\(1/|\rho(\rho+1)|\), and the converse uses only an eventual
upper bound on that sum's signed remainder. This is useful
when an arithmetic estimate naturally gives a lower bound
on the smoothed prime-power total. The same logarithmic
derivative also records zero orders through simple residues,
which Section~\ref{sec:multiplicity} uses for a separate test.

\emph{Other one-sided prime-power criteria.}
Suzuki's criterion for self-dual \(L\)-functions uses eventual
constancy of sign for sums associated to a quotient of the
completions shifted by \(-\omega\) and \(+\omega\), for every
\(0<\omega<1/2\). The converse assumes real-axis nonvanishing to the
right of the tested threshold
\cite[Theorem~2.3 and Eq.~(4.3)]{SuzukiMonotonicity}.
In a separate result for Dirichlet characters, Suzuki studies the
weight \(n^{-1/2}\log(x/n)\), deriving a zero-location implication
from an eventual sign and equivalences from limiting conditions
under their stated hypotheses
\cite[Theorems~6 and~8]{SuzukiChebyshev}.

In the Alp\"oge--Claude argument, the one-sided estimates concern
positive combinations of centered twisted prime-power sums on
arbitrarily large power windows \([Y,Y^\lambda]\).
The raw sum has weight \(x/n-1\) and Mellin denominator \(s(s-1)\)
\cite[Eq.~(2.3) and Proposition~2.2]{SlijepcevicAlpogeOutline}
\cite[Proposition~2.1 and Eq.~(2.1)]{ZhangAlpogeNote}.
For a raw sum \(S(x)=\sum_{n\le x}a(n)(x/n-1)\), the triangular
sum with the same coefficients is
\[
 \sum_{n\le x}a(n)(1-n/x)=S(x)-\frac{2}{x}\int_1^x S(t)\,dt .
\]
The negative coefficient on the integral means that a one-sided
upper bound for \(S\) alone does not directly bound this difference.

\emph{Contribution for the standard automorphic family.}
Theorem~\ref{thm:grand-triangular} gives an equivalence with a single
eventual upper bound \(R_Z(x)\leq C_{K,Z}\sqrt{x}\) for each
prescribed test \(Z\), using the fixed prime-power weight
\(1-q^j/x\). Both the constant and the cutoff may depend on the
field and the test. The family covers standard \(L\)-functions of
unitary cuspidal representations of \(\mathrm{GL}_n\) over every
number field and in every rank. Pairing a factor with its
contragredient gives real coefficients that may have either sign.
At a real zero \(\beta>1/2\) of order \(r\), the triangular
remainder has Mellin residue \(r/[\beta(\beta+1)]>0\).
It enters the Mellin transform of the nonnegative comparison with a
minus sign, so Landau's argument also excludes real off-line zeros.
The criterion combines this treatment of real zeros with the exact
square-root exponent for one fixed weight across the whole standard
family.

\subsection{Comparison with earlier multiplicity criteria}
\label{sec:multiplicity-comparison}

The area and Mellin tests in Section~\ref{sec:multiplicity} use
classical local facts. A zero of order \(m>0\) gives sublevel area
of order \(\eta^{2/m}\), and \(F'/F\) has residue \(m\) at that zero.
The arithmetic feature of \eqref{eq:triangular-order-test} is that
it recovers the residue from the triangular remainder used in the
location theorem.

\emph{Mean square and the simplicity defect.}
Akbary, Ng, and Shahabi compute mean squares of logarithmically
normalized prime-counting errors by almost-periodic Parseval.
Their automorphic formula under the critical-line hypothesis
already has squared multiplicities
\cite[Theorem~1.14 and Corollary~1.15(i)]{AkbaryNgShahabiMeanSquare}.
Caceres goes further for \(\zeta\). He computes the log-scale
mean square of a slope obtained from a logarithmically weighted
prime-power sum. Under RH the energy is
\(2\sum_{\gamma>0}m_\gamma^2/\gamma^2\), with the sum over distinct
positive zero ordinates. He compares it with
\((\log\xi)''(1/2)=2\sum_{\gamma>0}m_\gamma/\gamma^2\).
His Theorem~4.6 gives the joint equivalence with RH and simplicity.
If RH fails, the log-scale mean square has infinite limit superior
\cite[Proposition~4.1 and Theorem~4.6]{CaceresRiemannMargin}.
This is a precedent for a global arithmetic simplicity criterion
based on the defect \(m_\gamma^2-m_\gamma\).

\emph{The multiplicity spectrum from screw functions.}
Suzuki's screw function in the extended Selberg class already
contains the multiplicities. In the semi-extended Selberg class
he computes it from logarithmic Dirichlet coefficients and
completion data, without a list of zeros
\cite[Eq.~(1.1) and Theorem~4.1]{SuzukiSelbergScrew}.
Write \(\Psi_F=-g_F\) in Suzuki's notation and use the ordinate
convention \(\rho_\gamma=1/2+i\gamma\) of this paper. Under the
critical-line condition, \(\Psi_F\) is the sum of a linear term,
\(m_0t^2/2\), and the series with terms
\(m_\gamma(1-e^{i\gamma t})/\gamma^2\) for distinct nonzero
ordinates. Its convolution with the second derivative of the
Gaussian \(g_a\) from Section~\ref{sec:multiplicity} is
\[
 (g_a''*\Psi_F)(t)
 = m_0+\sum_{\substack{\gamma\ne0\\m_\gamma>0}}
           m_\gamma e^{-a\gamma^2}e^{i\gamma t}.
\]
Indeed, the convolution kills the affine terms, sends \(t^2/2\)
to \(1\), and has Fourier multiplier \(-\gamma^2e^{-a\gamma^2}\)
on the nonconstant modes. The series before convolution is
absolutely summable and \(g_a''\) is integrable, so the convolution
can be taken termwise. This gives the same limiting multiplicity
spectrum as our Gaussian-smoothed triangular signal. Suzuki also
uses the screw function in an eventual sign criterion for location
under a real-axis nonvanishing hypothesis
\cite[Theorem~1.1]{SuzukiSelbergScrew}.

\emph{Contribution of the triangular test.}
Equation~\eqref{eq:global-multiplicity-energy} gives both sides of
the simplicity comparison from \(e^{-t/2}R_Z(e^t)\), using the fixed
weight \(1-q^j/x\) and the completion correction where required.
The log-scale mean square of the first smoothing and the limit
superior of the real part of the second have matching weights.
In the notation of Section~\ref{sec:multiplicity}, their difference is
\[
 \mathcal E(Z;E)-\mathcal S(Z;E)
 =\sum_{\substack{\gamma\notin E\\m_\gamma>0}}
     m_\gamma(m_\gamma-1)e^{-2\gamma^2},
\]
where the sum is over distinct retained ordinates. The basic
simplicity test uses no zero ordinates as inputs.
For prescribed orders, the only ordinates supplied are the finite
exceptions and the points at which an order is prescribed.

The location theorem uses paired coefficients where necessary
to give a real remainder. The multiplicity comparison uses the
same triangular construction for each individual factor, so a
zero shared by two factors contributes separately to the two
tests. Theorem~\ref{thm:grand-multiplicity} applies this formulation
to the standard unitary cuspidal family in every rank over every
number field and allows finite prescribed orders, including at
the center. Theorem~\ref{thm:erh-multiplicity} uses the field's own
prime ideals, and Theorem~\ref{thm:erh-factorwise-multiplicity}
gives the corresponding weighted comparison when a positive
holomorphic factorization is supplied.

\subsection{Comparison with formal proofs and other Lean criteria}
\label{sec:prior-lean}

The Alp\"oge--Claude development proves the classical and Dirichlet
zero-location assertions themselves. The five theorem statements in
Sutherland's verification record range over the Riemann zeta
function and Dirichlet \(L\)-functions, including the statement for
all characters over all positive moduli
\cite{Alpoge2026,Sutherland2026}. Alp\"oge describes a
Stepanov-inspired argument that uses chains of theta lifts to
control von Mangoldt sums~\cite{Alpoge2026}. The scope of the
present formalization is arithmetic equivalence. Its proof relates
the zero assertions to divisor and prime-power bounds through
Mellin transforms, and its Dedekind theorem quantifies over every
number field. For an actual higher-rank standard family, the
generic Lean equivalence uses the analytic inputs listed in
Section~\ref{sec:lean-analytic-interface}.

The two developments can be composed at the level of theorem types.
Sutherland's verification record combines Alp\"oge's proofs with an
earlier Robin1984 revision to obtain the classical Robin and
Lagarias inequalities and the corrected ideal inequality for
every cyclotomic field~\cite{Sutherland2026}. The all-field and
standard automorphic zero assertions are outside the scope of that
composition. The reusable part of the infrastructure here is the
proof that a bound on a real prime-power remainder controls poles
of a Mellin transform under explicit analytic hypotheses. The
individual version of the arithmetic data also supports the
prime-power multiplicity tests.

The Jensen--P\'olya criterion concerns real-rootedness of
polynomials formed from the central Taylor coefficients of a
completed zeta function~\cite{OnoJensenPolya2026}.
The related \emph{RiemannJensen} Lean project states and proves
root-count bounds for the unshifted Jensen polynomials
\cite{AxiomRiemannJensen}. Its Dedekind theorem gives at least
\(d-C_K\sqrt{d\log d}\) distinct negative real roots in degree
\(d\) for sufficiently large \(d\), with constants depending on
\(K\). This is a quantitative approximation to real-rootedness.
The equivalence here uses the prime ideals of \(K\) and uses
the logarithmic derivative instead of Taylor coefficients.
It gives an exact criterion for the zero assertion over \(K\).

\section{Formal verification and source availability}
\label{sec:formalization-summary}

The formalization used here is
\href{\repositoryurl/releases/tag/v1.3.0}{release \texttt{v1.3.0}}
at \commitlink{\proofrevision}{b359826}. Appendix~\ref{app:exact-lean}
reproduces the exact types of all ten headline declarations. The
\codefile{Challenge.lean} file supplies Mathlib-only definitions and
the statements to be checked. It uses proof placeholders in those
statements. The proofs are in \codefile{Solution.lean}.
All ten entries in \codefile{comparator.json} are proved in Lean
and replayed at their displayed types. The table gives their
mathematical content and the names checked by Comparator.
Rows 1--6 concern location. Rows 7--10 test multiplicity assuming
the indicated location condition. Rows 1--3 are in namespace
\path{Robin1984} and rows 4--10 are in \path{Robin1984.GRH}.
Each declaration links to its source and uses the same number
as the exact type in Appendix~\ref{app:exact-lean}.

\begin{longtable}{@{}r p{0.88\textwidth}@{}}
\toprule
 & Headline equivalence and Lean declaration \\
\midrule
\endfirsthead
\toprule
 & Headline equivalence and Lean declaration \\
\midrule
\endhead
  1 & Classical RH \(\Longleftrightarrow\) Robin's strict inequality for every
integer \(n>5040\) (Theorem~\ref{thm:main}).\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L201-L203}{\path{robin_inequality_iff_riemannHypothesis}} \\[3pt]
  2 & Classical RH \(\Longleftrightarrow\) Robin's inequality for every
colossally abundant integer \(n>5040\) (Theorem~\ref{thm:ca-main}).\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L209-L212}{\path{riemannHypothesis_iff_colossallyAbundant_robin}} \\[3pt]
  3 & Classical RH \(\Longleftrightarrow\) Lagarias's harmonic-number
inequality for every \(n\ge1\) (Theorem~\ref{thm:lagarias}).\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L218-L219}{\path{riemann_hypothesis_iff_lagarias_elementary_criterion}} \\[3pt]
  4 & Dirichlet GRH for all moduli and characters \(\Longleftrightarrow\)
the corrected ideal inequality \eqref{eq:ideal-robin} in every
cyclotomic field.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L233-L239}{\path{dirichletGRH_iff_cyclotomicCorrectedIdealRobin}} \\[3pt]
  5 & Dedekind ERH \(\Longleftrightarrow\) the corrected ideal inequality
\eqref{eq:ideal-robin} in every number field, with its own cutoff.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L246-L248}{\path{dedekindERH_iff_correctedIdealRobin}} \\[3pt]
  6 & All supplied completed zeros lie on the line \(\Longleftrightarrow\)
each paired test satisfies the eventual triangular upper bound
\eqref{eq:grand-rh-prime-power}. Inputs are A1--A6.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L259-L264}{\path{grandRH_iff_triangularPrimePowerBound}} \\[3pt]
  7 & Under RH, simplicity of the nontrivial zeta zeros
\(\Longleftrightarrow\) the zeta mean-square inequality
\eqref{eq:global-multiplicity-energy} with no exceptions.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L304-L307}{\path{riemannRH_iff_globalPrimePowerMultiplicityInequality}} \\[3pt]
  8 & Under Dirichlet GRH, simplicity of the nontrivial zeros of
every Dirichlet \(L\)-function \(\Longleftrightarrow\) the individual inequality
\eqref{eq:global-multiplicity-energy} for every character.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L359-L364}{\path{dirichletGRH_iff_globalPrimePowerMultiplicityInequality}} \\[3pt]
  9 & For a field \(K\) under Dedekind RH, simplicity of the nontrivial
zeros of \(\zeta_K\) \(\Longleftrightarrow\) the prime-ideal
mean-square inequality \eqref{eq:global-multiplicity-energy}.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L415-L417}{\path{dedekindERH_iff_globalPrimePowerMultiplicityInequality}} \\[3pt]
  10 & With supplied individual data and the line condition, simplicity
outside \(E\) and the prescribed orders on \(J\) for every member
\(\Longleftrightarrow\) the mean-square inequality with the squared
order errors of Theorem~\ref{thm:grand-multiplicity}.\newline
  \href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L534-L542}{\path{grandRH_iff_globalPrimePowerMultiplicityInequality}} \\[3pt]
\bottomrule
\end{longtable}

Rows 1--5 prove unconditional equivalences between the stated
propositions. In particular the location assertion in an
equivalence is itself one side of the theorem. Rows 7--10 take
the location assertion as an input to a separate multiplicity
equivalence. Only rows 6 and 10 take a standard-family analytic
record as an input. The properties of this record for actual
higher-rank representations come from the cited analytic
theorems in Sections~\ref{sec:grand-research}
and~\ref{sec:lean-analytic-interface}.

The fieldwise helper \path{dedekindRH_iff_correctedIdealRobin}
underlies statements 4 and 5. Statement 9, for Dedekind simplicity,
uses prime-ideal coefficients for each field. The separate result
for a positive holomorphic factorization takes its factors and their
analytic properties as inputs. In the standard family, statement 6
uses paired Euler logarithms, and statement 10 uses the individual
ones. The \codefile{Robin1984/GRH/HeckeStandardRankOne.lean} module
constructs both sets of analytic inputs for the actual standard
\(\mathrm{GL}_1\) family, as detailed in
Appendix~\ref{app:hecke-formalization}. For higher ranks the paper
uses the cited analytic theorems to instantiate the reasoning.

\subsection{What was checked}\label{sec:formalization}

\paragraph{Scope for the correction constants.}
Rows 4 and 5 verify the corrected ideal inequality with
\(12+3\log|D_K|\), and row 6 verifies the existence of a
triangular coefficient and cutoff for each test with the
supplied analytic data. The sharp limsup formulas in
Theorems~\ref{thm:triangular-sharp} and~\ref{thm:ideal-sharp},
including the refined cyclotomic coefficient, are proved in
the manuscript. Neither is among the ten exported theorem
types or part of the reported kernel replays.

The \href{\repositoryurl/actions/runs/45793028032/job/139816678988}
{Lean build job} and the
\href{\repositoryurl/actions/runs/45793028032/job/139868568337}
{Comparator job} both succeeded on the same source commit.
The latter job exports Challenge and Solution separately.
Its transcript lists the same ten theorem names in both exports.
Comparator checks the exported theorem types and all fixed
definitions they reach. The \codefile{comparator.json} file
allows no definition holes. Comparator also traverses the
Solution proof dependencies and permits only \path{propext},
\path{Classical.choice}, and \path{Quot.sound}. This rejects,
in particular, any transitive use of \path{sorryAx} in a solution.

\paragraph{Analytic hypotheses and the verification boundary.}
A1--A6 are fields of the proposition
\path{HasStandardAutomorphicAnalytics family}. The location
theorem takes a proof of that proposition as an explicit
argument. These fields assert properties of the data supplied
to the theorem. In a concrete instantiation, Lean must receive
proofs of these properties before the equivalence can be applied
to that family. The axiom audit checks the dependencies of the
proof of the implication with its stated arguments.

\paragraph{Trusted components of the replay.}
The reference point is the pinned Mathlib-only statement
environment and its fixed definitions. The proof export,
Comparator's statement and axiom checks, and the isolated
build environment must preserve that reference point.
The replay submits the resulting Solution export to Lean's
default kernel and to NanoDa, an independently implemented
checker of the same type theory. This gives two checks of the
proof terms against their types. The
\href{https://raw.githubusercontent.com/leanprover/comparator/68a064109f01c08f47c8edc9f51d6a2bbffaa188/README.md}
{pinned Comparator documentation} spells out the assumptions
on the statement environment and isolation. Sutherland's
separate replay in Section~\ref{sec:external-review}
checks concrete compositions with zero-location proofs,
using a different challenge consisting of the three
arithmetic consequences. The last three acceptance lines
in the hosted Robin1984 job transcript of
26 November 2026 are:
\begin{verbatim}
Nanoda kernel accepts the solution
Lean default kernel accepts the solution
Your solution is okay!
\end{verbatim}
The release supplies the source commit, the two job records and
the matching compiled archive. The archive is a Linux build
artifact, and the checkers used source exports. The record
validates the types printed in Appendix~\ref{app:exact-lean}.
For supplied-data theorems it verifies the implication from those
data. For actual higher-rank representations, the mathematical
identification of the data is the argument in
Section~\ref{sec:lean-analytic-interface}. The concrete rank-one
instantiation is a separate library result documented in
Appendix~\ref{app:hecke-formalization}. The hosted statement
replay is for the ten declarations listed here. It does not
export the specialized rank-one declaration as an additional
headline.

\subsection{Source and replay recipe}

Use Lean~4.33.1 and the package revisions in
\codefile{lake-manifest.json}, listed in Appendix~\ref{app:dependency-pins}.
In a Linux checkout with Git, Elan, Go, Cargo and Python~3,
the build and statement replay are:
\begin{verbatim}
git clone https://github.com/kimihiro64/Robin1984.git
cd Robin1984
git checkout b359826e62c50b6cef55db4b2fcab793232498cc
lake exe cache get
lake build
bash scripts/verify-comparator.sh
\end{verbatim}
The cache step retrieves the artifacts matching the pinned
Mathlib dependency. The \codefile{scripts/verify-comparator.sh}
recipe fixes the export and checker versions, together with
the Landrun sandbox. The \codefile{comparator.json} file
specifies both modules and the entire theorem list. The linked
hosted jobs document the actual execution of the build and
replay. The binary archive
\href{\repositoryurl/releases/download/v1.3.0/robin1984-linux-lean-v1.3.0.tar.zst}
{\path{robin1984-linux-lean-v1.3.0.tar.zst}}
has SHA-256
\begin{center}
\texttt{\small fd95a4de7c8999053672b3e2bdfc11b4bc085e256ec2fd402acc439c7c6f0896}
\end{center}

\subsection{Use in Sutherland's independent GRH verification}
\label{sec:external-review}

Andrew Sutherland's verification report~\cite{Sutherland2026}
records a separate check of Robin1984 at commit \path{5ce18bf3}.
That revision exposed five theorems to Comparator.
Sutherland reports acceptance of all five by unmodified
Comparator with NanoDa and Lean's default kernel. A separate
replay from exports also used Lean's paranoid kernel. The
\href{https://math.mit.edu/~drew/grh/robin1984-comparator-v4.33.0.log}
{Comparator transcript} records the former check.

The report publishes the three consequences as a separate
\href{https://math.mit.edu/~drew/grh/ArithChallenge.lean}{Mathlib-only challenge}.
The proofs in
\href{https://math.mit.edu/~drew/grh/ArithSolution.lean}{\texttt{ArithSolution.lean}}
import \path{Main} from the Alp\"oge--Claude submission and
\path{Solution} from Robin1984. They apply three of the
biconditionals in the headline table as follows.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=.3em]
\item \path{robin_inequality} proves
\(\sigma(n)<e^\gamma n\log\log n\) for every integer \(n>5040\).
It applies the right-to-left implication of row 1 to
\path{riemannHypothesis} from \path{Main}.
\item \path{lagarias_inequality} proves
\(\sigma(n)\le H_n+e^{H_n}\log H_n\) for every \(n\ge1\).
It applies the left-to-right implication of row 3 to the same
classical RH proof.
\item \path{cyclotomic_corrected_ideal_robin} proves that for every
\(m\ge1\) there is a cutoff \(A_m\in\mathbb N\) such that every
nonzero integral ideal of \(\mathbb Q(\zeta_m)\) with norm at
least \(A_m\) satisfies \eqref{eq:ideal-robin}. It applies the
left-to-right implication of row 4 to \path{LFunction_eq_zero_re},
the theorem of \path{Main} for zeros in the open strip of
every Dirichlet \(L\)-function, with all characters allowed.
\end{enumerate}
In this composition the zero-location theorems are proof inputs,
so the three arithmetic conclusions have no remaining RH or GRH
assumption. The Mathlib-only challenge spells out the integer
inequalities and gives the fixed ideal-divisor and cutoff
definitions for the third result. The report records statement
comparison by con-leche and con-ron against that challenge,
a \href{https://math.mit.edu/~drew/grh/arith-audit.log}{per-theorem axiom audit},
and an independent
\href{https://math.mit.edu/~drew/grh/arith-nanoda.log}{NanoDa replay of the combined export}.
The scope of this composition is the three displayed consequences.
The ten-theorem evidence for v1.3.0 comes from the separate hosted
replay in Section~\ref{sec:formalization}.

\appendix

\section{Pinned dependency and checker versions}\label{app:dependency-pins}

The Lean toolchain is \path{leanprover/lean4:v4.33.1}.
The package pins below are from \codefile{lake-manifest.json}
at commit \commitlink{\proofrevision}{b359826}.
The last four entries are the checker's tooling pins from
\codefile{scripts/verify-comparator.sh}.

\begingroup\small
\begin{longtable}{@{}lp{.72\textwidth}@{}}
\toprule
Dependency & Git commit\\
\midrule
\endhead
\texttt{mathlib} & \texttt{0df444a360eaa60ab8c11dca51a86af692955474}\\
\texttt{leancert} & \texttt{621a43d7cf21f87872392a01e874f2f1dbddc926}\\
\texttt{PrimeNumberTheoremAnd} & \texttt{f8f58c749d6cde8a641348fcd5e4702993651cd6}\\
\texttt{plausible} & \texttt{b7eb3304aeae834b12dda98993a37f6a41f6f0bb}\\
\texttt{LeanSearchClient} & \texttt{5f4d51b81cbd3f6b32b156bfad9056621a040404}\\
\texttt{importGraph} & \texttt{16f02aa7642864af59f1ff0e384a015994db9118}\\
\texttt{proofwidgets} & \texttt{4be2e3d5087eeb272cf5a8853b8f9dd025ef5957}\\
\texttt{aesop} & \texttt{3448c0bcc5ce01b2d1546e483ec3620e32df3d0e}\\
\texttt{Qq} & \texttt{92c15be17b7caf78c2ad767ec40f89052d908d81}\\
\texttt{batteries} & \texttt{4488d40d070b9700d4d5a6aa342f0d40c31b2a2d}\\
\texttt{PrimeCert} & \texttt{916ee9c35a57af128d5089a69172415051e700ca}\\
\texttt{LeanArchitect} & \texttt{d9013cc08bd2b5483e837368dfa4cc7ead92a5c2}\\
\texttt{Cli} & \texttt{6130a47896ce867c6a4a55373441e59e565bad0f}\\
\midrule
Comparator & \texttt{68a064109f01c08f47c8edc9f51d6a2bbffaa188}\\
lean4export & \texttt{15f6055e299ad5b89345e533cc2192f4cc00f659}\\
Landrun & \texttt{811cfff51ceaf3d9843708aa6d22e9b84ccac8b4}\\
NanoDa & \texttt{68d5ca9db226849b41a6fff59d796ff19d0a8840}\\
\bottomrule
\end{longtable}
\endgroup

\section{Exact headline Lean statements}\label{app:exact-lean}

These are verbatim statement excerpts from \codefile{Challenge.lean}
at the verified revision in Section~\ref{sec:formalization-summary},
with the proof markers omitted. Statements 1--3 are in namespace
\path{Robin1984}; statements 4--10 are in \path{Robin1984.GRH}.
The links give the original line ranges and their definition context.
The prefixes of statements 6 and 10 display the supplied standard
family and its analytic hypotheses. Comparator compares the elaborated
versions of these types and the fixed definitions on which they depend.

{\footnotesize
\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L201-L203}{Statement 1}.
\begin{verbatim}
theorem robin_inequality_iff_riemannHypothesis :
    (forall n : Nat, 5040 < n -> robinInequality n) <->
      RiemannHypothesis
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L209-L212}{Statement 2}.
\begin{verbatim}
theorem riemannHypothesis_iff_colossallyAbundant_robin :
    RiemannHypothesis <->
      (forall n : Nat, forall eps : Real, 5040 < n ->
        IsColossallyAbundantWith n eps -> robinInequality n)
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L218-L219}{Statement 3}.
\begin{verbatim}
theorem riemann_hypothesis_iff_lagarias_elementary_criterion :
    RiemannHypothesis <-> LagariasElementaryCriterion
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L233-L239}{Statement 4}.
\begin{verbatim}
theorem dirichletGRH_iff_cyclotomicCorrectedIdealRobin :
    (forall (modulus : Nat) [NeZero modulus]
      (chi : DirichletCharacter Complex modulus) (s : Complex),
      0 < s.re -> s.re < 1 -> DirichletCharacter.LFunction chi s = 0 ->
        s.re = 1 / 2) <->
    (forall (modulus : Nat) [NeZero modulus],
      CorrectedIdealRobin (CyclotomicField modulus Rat))
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L246-L248}{Statement 5}.
\begin{verbatim}
theorem dedekindERH_iff_correctedIdealRobin :
    (forall (K : Type u) [Field K] [NumberField K], DedekindRH K) <->
      (forall (K : Type u) [Field K] [NumberField K], CorrectedIdealRobin K)
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L259-L264}{Statement 6}.
\begin{verbatim}
theorem grandRH_iff_triangularPrimePowerBound {index : Type u} {powers : index -> Type u}
    [forall pi, Countable (powers pi)]
    (family : StandardAutomorphicFamilyData index powers)
    (analytics : HasStandardAutomorphicAnalytics family) :
    (forall (pi : index) (s : Complex), family.completedL pi s = 0 -> s.re = 1 / 2) <->
      (forall pi, StandardFamilyTriangularBound family pi)
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L304-L307}{Statement 7}.
\begin{verbatim}
theorem riemannRH_iff_globalPrimePowerMultiplicityInequality
    (hRH : RiemannHypothesis) :
    (forall z : Complex, 0 < z.re -> z.re < 1 -> riemannZeta z = 0 ->
      analyticOrderNatAt riemannZeta z = 1) <-> RiemannPrimePowerMultiplicityInequality
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L359-L364}{Statement 8}.
\begin{verbatim}
theorem dirichletGRH_iff_globalPrimePowerMultiplicityInequality (hGRH : DirichletGRH) :
    (forall (N : Nat) [NeZero N] (chi : DirichletCharacter Complex N) (z : Complex),
      0 < z.re -> z.re < 1 -> DirichletCharacter.LFunction chi z = 0 ->
        analyticOrderNatAt (DirichletCharacter.LFunction chi) z = 1) <->
    (forall (N : Nat) [NeZero N] (chi : DirichletCharacter Complex N),
      DirichletPrimePowerMultiplicityInequality chi)
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L415-L417}{Statement 9}.
\begin{verbatim}
theorem dedekindERH_iff_globalPrimePowerMultiplicityInequality
    (K : Type u) [Field K] [NumberField K] (hERH : DedekindRH K) :
    DedekindPrimeIdealSimpleZeros K <-> DedekindPrimePowerMultiplicityInequality K
\end{verbatim}
\end{minipage}\par\smallskip

\noindent\begin{minipage}{\linewidth}
\noindent\href{\repositoryurl/blob/\proofrevision/Challenge.lean\#L534-L542}{Statement 10}.
\begin{verbatim}
theorem grandRH_iff_globalPrimePowerMultiplicityInequality
    {index : Type u} {powers : index -> Type v} [forall pi, Countable (powers pi)]
    (family : StandardMultiplicityFamilyData index powers)
    (analytics : HasStandardMultiplicityAnalytics family)
    (E J : index -> Finset Real) (order : index -> Real -> Nat)
    (hRH : forall pi s, family.completedL pi s = 0 -> s.re = 1 / 2) :
    (forall pi, HasPrescribedZeroOrders (family.completedL pi) (E pi) (J pi) (order pi)) <->
    (forall pi, GrandPrimePowerMultiplicityInequality (standardMultiplicityLogSignal family pi)
      (E pi) (J pi) (order pi))
\end{verbatim}
\end{minipage}\par\smallskip
}

\section{The exact classical criteria: proof roadmap}\label{sec:informal}

The rational corrected criterion is eventual. The exact classical
theorem additionally proves the strict inequality for every integer
above the cutoff \(5040\). The following graph identifies the proof
of that stronger arithmetic conclusion under RH and its converse.

The proof and its checked endpoints can be read as the following directed
graph.  The declaration names are printed here so that a reader can move from
the mathematical route to the exact Lean statement without searching the
repository.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}
  >{\raggedright\arraybackslash}p{.66\textwidth}@{}}
\toprule
mathematical stage & paper endpoint and checked declaration \\
\midrule
CA extremal reduction
& Proposition~\ref{prop:ca-reduction};
  \path{nativeRobinInequalityAll_iff_colossallyAbundant} in
  \codelink{Robin1984/ColossallyAbundant/CAReduction.lean}{CAReduction}
  \\
finite range
& Theorem~\ref{thm:finite}; \path{nativeRobinInequality_finite_log} in
  \codelink{Robin1984/Finite/FiniteComplete.lean}{FiniteComplete}
  \\
large-height RH branch
& Theorem~\ref{thm:rh-forward};
  \path{nativeRobinInequality_of_RH_large_log} in
  \codelink{Robin1984/Equivalence/LargeHeightRobin.lean}{LargeHeightRobin}
  \\
false-RH converse
& Theorem~\ref{thm:converse};
  \path{riemannHypothesis_of_nativeRobinInequalityAll} in
  \codelink{Robin1984/NicolasLandau/NicolasLandauRobinBridge.lean}{LCM bridge}
  \\
public biconditionals
& Theorems~\ref{thm:main} and~\ref{thm:ca-main};
  \path{Robin1984.robin_inequality_iff_riemannHypothesis} and
  \path{Robin1984.riemannHypothesis_iff_colossallyAbundant_robin} in
  \codelink{Solution.lean}{Solution}
  \\
\bottomrule
\end{tabular}
\end{center}

\subsection{What Robin's inequality measures}

The ratio $\A(n)=\sig(n)/n$ measures how rich $n$ is in divisors relative to
its size.  If
\[
 n=\prod_p p^{a_p},
\]
then $\A(n)$ is a product of local factors, one for each prime dividing $n$.
Small primes increase this ratio most efficiently, and raising a prime to a
higher power gives progressively smaller additional gains.  Integers built
from many small prime powers are therefore the difficult cases for an upper
bound on $\A(n)$.

Robin's inequality says that even these difficult integers satisfy
\[
 \A(n)<e^\euler\log\log n
\]
once $n>5040$, exactly when $\RH$ is true.  Taking logarithms turns the
comparison into the sign of
\[
 \M(n)=\log\A(n)-\euler-\log\log\log n.
\]
The proof is consequently a search for structural reasons why this margin is
negative, or, if $\RH$ fails, why it must sometimes be positive.

\subsection{Why the extremal integers suffice}

For a positive penalty $\eps$, the quantity
\[
 Q_\eps(m)=\A(m)m^{-\eps}
\]
rewards divisors but charges for size.  Its maximizers are the colossally
abundant integers.  They are useful because the penalty separates into
independent prime-power decisions: include a prime-power event when its
marginal gain exceeds its size cost, exclude it when the cost is larger.

Given a general integer $n$, choose the penalty
\[
 \eps=\frac{1}{\log n\,\log\log n}.
\]
Let $q$ maximize $Q_\eps$.  Maximality says that the logarithmic abundancy of
$n$ lies below the affine line determined by $q$ and this penalty.  The
function appearing in Robin's bound is concave, and the chosen penalty is its
tangent slope at $n$.  The tangent inequality therefore transfers Robin's
inequality from $q$ back to $n$.  A short exact calculation at the transition
$5040\leftrightarrow55440$ ensures that the chosen maximizer lies above the
exceptional cutoff whenever this reduction is used.  The bounded interval
not covered by that argument is settled separately.  This explains why
checking colossally abundant integers is both sufficient and necessary.

\subsection{Why the Riemann hypothesis implies the inequality}

Write $h=\log n$.  The prime-power factorization of $n$ expresses
$\log\A(n)$ as a sum of marginal gains.  Completing this sum to a convenient
set of small primes produces two competing quantities.  One is an analytic
error term, controlled through weighted estimates for the Chebyshev
functions $\vartheta$ and $\psi$.  The other is a definite arithmetic
deduction: an integer of height $h$ cannot take every small-prime gain for
free, so omitted primes or finite exponents impose a cost.

Under $\RH$, the weighted explicit formula bounds the analytic error on the
natural square-root scale
\[
 S(h)=h^{-1/2}(\log h)^{-1}.
\]
For $h\ge74500$, the proof shows that the total error is strictly less than
$(113/50)S(h)$, while a complete block of prime squares guarantees a cost of
at least $(113/50)S(h)$.  Hence error minus cost is negative, which is exactly
$\M(n)<0$.

The square-root scale has a simple spectral interpretation.  The explicit
formula rewrites the weighted prime-counting discrepancy as a superposition
of contributions resembling $h^\rho$, one for each nontrivial zero $\rho$ of
zeta.  Under $\RH$, every contribution has magnitude on the $h^{1/2}$ scale;
the weight damps the oscillation and the inverse-square zero sum controls the
aggregate amplitude.  The displayed error term is therefore a rigorous
envelope for all of those waves, not a numerical fit.

The prime cost is the complementary combinatorial picture.  An integer with
logarithmic size $h$ has a finite budget of prime exponents.  It cannot collect
every favorable small-prime contribution without spending that budget.  The
minimum in \eqref{eq:prime-cost} records whichever of two unavoidable losses
is cheaper for a prime.  The strict coefficient gap says that even this
conservative total loss is larger than the worst analytic envelope.

Below that analytic height, the argument is finite but not a decimal
computation.  Exact factorizations handle the first interval.  The remaining
range is covered by rational log-height rows.  Each row lists a finite box of
possible profitable prime powers and proves, by exact integer products and
rational logarithm bounds, that the Robin margin is negative throughout the
whole interval.  Thus the finite and analytic halves meet at $h=74500$
without an unverified numerical gap.

\subsection{Why the inequality implies the Riemann hypothesis}

The converse is best read contrapositively.  If $\RH$ is false, symmetry of
the zeta function supplies a nontrivial zero to the right of the critical
line.  That zero becomes a pole of a Mellin transform built from a weighted
prime-counting error.  Landau's positivity principle says that this transform
cannot remain analytic as far as that pole if the underlying error is
eventually of one sign.  Consequently the error has negative excursions of a
fixed power size arbitrarily far out.

Geometrically, the real axis of convergence acts like a wall.  Eventual
one-sidedness turns the Mellin transform, after $x=e^y$, into the Laplace
transform of a positive measure.  Positivity forces convergence to advance
whenever the transform analytically crosses that wall.  An off-critical zero,
however, creates a genuine pole just beyond it.  The two statements are
incompatible, so the assumed one-sided tail must fail repeatedly.  Section
\ref{sec:oscillation} replaces this picture by the exact continuation,
integrability, and pole calculations.

Nicolas's finite product $F(P)$ converts those analytic excursions into
negative excursions of $\log F(P)$.  To obtain actual integers, take
\[
 L_P=\operatorname{lcm}(1,2,\ldots,P).
\]
This least common multiple contains precisely the prime powers up to $P$ and
satisfies $\log L_P=\psi(P)$.  An exact identity expresses its Robin margin
as
\[
 \M(L_P)=-\log F(P)-D(P)-T(P),
\]
where the height loss $D(P)$ and the finite-prime-power reserve $T(P)$ are
nonnegative but smaller than the oscillation.  The negative excursions of
$\log F(P)$ therefore give positive values of $\M(L_P)$ for arbitrarily
large $P$.  These are violations of Robin's inequality above $5040$.
Hence universal validity of the inequality forces $\RH$.

The technical proof that follows adds the exact thresholds, constants,
convergence arguments, and finite data needed to make this outline rigorous;
it does not change the four-step logical route.

\section{Historical comparison and scope of novelty}\label{sec:comparison}

The theorem, the use of colossally abundant extrema, the weighted
prime-function estimates, and the Nicolas--Landau oscillation mechanism are
classical.  The contributions to the classical proof are its reconstruction,
exact certificate bounds, and machine-checked implementation.  Its contributions occur at
three different levels: an English reconstruction of Robin's proof; several
exact decompositions and interfaces chosen to make that proof formalizable;
and a checked Lean artifact with independent statement and kernel replay.
The distinction is summarized below.

\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.18\textwidth}
  >{\raggedright\arraybackslash}p{.30\textwidth}
  >{\raggedright\arraybackslash}p{.42\textwidth}@{}}
\toprule
stage & classical source & present reconstruction \tabularnewline
\midrule
criterion and cutoff
& Robin's Theorem~1~\cite{Robin1984}
& The same theorem and cutoff, stated directly over Mathlib objects; no new
  mathematical claim. \tabularnewline
CA reduction
& Robin's Section~3, Proposition~1, compares successive CA integers using the
  convexity of $x\mapsto\eps x-\log\log x$.
& Proposition~\ref{prop:tangent-transfer} expresses the same supporting-line
  geometry at an arbitrary target and separates the exact
  $5040\leftrightarrow55440$ startup transition.  The reformulation and its
  quantifier-exact assembly are project work; the reduction is Robin's.
  \tabularnewline
RH implication
& Robin's Section~3, especially Lemmas~2--8 and Proposition~3, combines a
  weighted explicit formula with prime-product estimates, following Nicolas
  but requiring finer bounds.
& The complete exponent budget packages every actual exponent into an error
  term and a nonnegative prime cost, then proves a single exact coefficient
  gap at $h\ge74500$.  This is a project-authored formal decomposition and
  explicit cutoff, not a claim of a new asymptotic estimate or an optimal
  constant. \tabularnewline
finite range
& Robin reports computing 2347 CA integers below the analytic range and then
  checking the remaining integers below $55440$.
& Exact startup factorizations, a tangent interval, and rational certificate
  rows replace the historical computer calculation by kernel-checkable data
  plus a general soundness theorem. \tabularnewline
false-RH converse
& Robin invokes Nicolas's oscillation theorem, itself based on Landau's
  principle, and transfers the conclusion directly to CA integers.
& Sections~\ref{sec:oscillation} and~\ref{sec:lcm} reconstruct the transform
  argument, isolate the positive-transform theorem, and use least common
  multiples to obtain literal integer counterexamples before applying the CA
  equivalence.  This is an alternative formal proof architecture, not a new
  oscillation theorem attributed to this project. \tabularnewline
\bottomrule
\end{tabular}
\end{center}

Two formal interfaces merit a more precise explanation.  First, a classical
sum over zeta zeros is normally understood to repeat a zero according to its
analytic multiplicity.  That convention is not enough for the interchanges
needed in Lean.  The multiplicity-aware infrastructure supplies an explicit
index type for the divisor of $\xi$, a value map from indices to nonzero zeros,
inverse-norm summability, and the hypotheses licensing each exchange of an
integral with an infinite sum.  It proves no new fact about where the zeros
lie; it turns the classical convention into a reusable formal interface.

Second, the complete prime cost in \eqref{eq:prime-cost} is a
bookkeeping device.  Robin estimates several prime products separately.  The
present proof first sums the actual exponent choices of an arbitrary integer,
then completes to all relevant primes.  Each missing prime or prematurely
terminated exponent pays the smaller of two explicit penalties, so the
analytic error and arithmetic loss can be bounded in independent modules.
This modularity is useful for verification, but no theorem here says that it
is computationally minimal or analytically more efficient than every earlier
argument.

Third, Lemma~\ref{lem:nicolas-comparison} is called a ``finite Nicolas
comparison'' because it connects Nicolas's finite product to the analytic
error used in his oscillation theorem.  The product, Mertens series, and
partial-summation idea are classical.  The repository-owned contribution is
the exact identity
$\log F=R_M+R_\vartheta+K$, the explicit $4/x$ tail, and the separately proved
signs $R_\vartheta\le0$ and $K\le J$ that make the comparison usable without
asymptotic shorthand.  This is again a formal reconstruction and reusable
interface, not a new oscillation phenomenon.

\section{Arithmetic preliminaries}

For $n>e^e$, set
\begin{equation}\label{eq:margin}
  \M(n)=\log \A(n)-\euler-\log\log\log n.
\end{equation}
All logarithms in \eqref{eq:margin} are then defined, and Robin's inequality
is equivalent to $\M(n)<0$.

Write $n=\prod_p p^{a_p}$.  For a prime $p$ and an integer $j\ge1$, define
the marginal gain and threshold
\begin{equation}\label{eq:event}
  g_{p,j}
  =\log\!\left(\frac{1-p^{-(j+1)}}{1-p^{-j}}\right),
  \qquad
  \tau_{p,j}=\frac{g_{p,j}}{\log p}.
\end{equation}
The event $(p,j)$ records the change from exponent $j-1$ to exponent $j$.

\begin{lemma}[Prime-power event decomposition]\label{lem:event-decomp}
For every positive integer $n$ and every $\eps>0$,
\begin{align}
  \log \A(n)
    &=\sum_p\sum_{1\le j\le a_p}g_{p,j},\label{eq:event-abundancy}\\
  \log Q_{\eps}(n)
    &=\sum_p\sum_{1\le j\le a_p}
       \bigl(g_{p,j}-\eps\log p\bigr).\label{eq:event-ca}
\end{align}
For fixed $p$, the sequences $g_{p,j}$ and $\tau_{p,j}$ are nonincreasing in
$j$.
\end{lemma}

\begin{proof}
The geometric-series identity gives
\[
  \frac{\sig(p^a)}{p^a}
  =\frac{1-p^{-(a+1)}}{1-p^{-1}}
  =\prod_{j=1}^{a}
    \frac{1-p^{-(j+1)}}{1-p^{-j}}.
\]
Multiplicativity and logarithms give \eqref{eq:event-abundancy}; subtracting
$\eps\log n$ gives \eqref{eq:event-ca}.  If $q=p^{-1}\in(0,1)$, direct
cross-multiplication shows that
$(1-q^{j+2})/(1-q^{j+1})\le(1-q^{j+1})/(1-q^j)$.
Taking logarithms and then dividing by $\log p>0$ proves the monotonicity.
\end{proof}

The reduced weight of an event at parameter $\eps$ is
\begin{equation}\label{eq:reduced-weight}
  w_{\eps}(p,j)=g_{p,j}-\eps\log p
               =(\tau_{p,j}-\eps)\log p.
\end{equation}
Thus events above the threshold have nonnegative reduced weight and events
below it have nonpositive reduced weight.  This is the elementary
complementary-slackness description of a colossally abundant factorization.

\begin{lemma}[Existence of a maximizer]\label{lem:ca-exists}
For every $\eps>0$ there exists an integer $N>1$ maximizing $Q_{\eps}$.
\end{lemma}

\begin{proof}
The divisor bound
\[
  \A(n)=\sum_{d\mid n}\frac1d
  \le \sum_{1\le d\le n}\frac1d
  \le 1+\log n
\]
implies
$Q_{\eps}(n)\le(1+\log n)n^{-\eps}\to0$.  Beyond a finite point the
objective is below its value at $2$.  A maximum over the remaining finite
set is therefore a global maximum.
\end{proof}

\section{The colossally abundant tangent reduction}\label{sec:extremal}

Put $H_n=\log n$ and
\begin{equation}\label{eq:lambda}
  \lambda(n)=\frac1{H_n\log H_n}.
\end{equation}
This is the derivative at $H_n$ of the concave function
$\phi(h)=\log\log h$.

\begin{lemma}[Global tangent inequality]\label{lem:tangent}
If $L,U>1$, then
\begin{equation}\label{eq:tangent}
  \log\log U-\log\log L
  \le \frac{U-L}{L\log L}.
\end{equation}
\end{lemma}

\begin{proof}
Apply $\log y\le y-1$ first to
$y=(\log U)/(\log L)$ and then to $y=U/L$.  Division by the positive
quantities $L$ and $\log L$ gives \eqref{eq:tangent}.  This proof applies
whether $U$ lies to the left or to the right of $L$.
\end{proof}

\begin{proposition}[Tangent transfer]\label{prop:tangent-transfer}
Let $n,q>5040$.  Suppose that
\begin{equation}\label{eq:tangent-objective}
  \log Q_{\lambda(n)}(n)
  \le \log Q_{\lambda(n)}(q).
\end{equation}
If Robin's inequality holds at $q$, then it holds at $n$.
\end{proposition}

\begin{proof}
Writing $L=H_n$ and $U=H_q$, inequality
\eqref{eq:tangent-objective} becomes
\[
  \log\A(n)-\lambda(n)L
  \le \log\A(q)-\lambda(n)U.
\]
By Lemma~\ref{lem:tangent},
$\phi(U)-\phi(L)\le\lambda(n)(U-L)$.  Adding the two inequalities yields
\[
  \log\A(n)-\phi(L)
  \le \log\A(q)-\phi(U).
\]
After subtracting $\euler$, the left- and right-hand sides are precisely
$\M(n)$ and $\M(q)$.  Hence $\M(q)<0$ implies $\M(n)<0$.
\end{proof}

The remaining point is to ensure that a maximizer at the tangent parameter
is itself above the exceptional cutoff.  The exact startup transition is
particularly useful.  Let
\begin{equation}\label{eq:epsilon-zero}
  \eps_0=\frac{\log(12/11)}{\log 11}.
\end{equation}
The event $(11,1)$ changes $5040$ into $55440=11\cdot5040$ and has threshold
$\eps_0$.

\begin{lemma}[The startup tie]\label{lem:startup-tie}
Both $5040$ and $55440$ maximize $Q_{\eps_0}$.  Moreover
\begin{equation}\label{eq:epsilon-enclosure}
  \frac1{34}<\eps_0<\frac1{22}.
\end{equation}
\end{lemma}

\begin{proof}
The factorization $5040=2^4 3^2 5\cdot7$ determines its included and first
excluded events.  Put
\[
  r_{p,j}=\frac{1-p^{-(j+1)}}{1-p^{-j}},
  \qquad \tau_{p,j}=\frac{\log r_{p,j}}{\log p}.
\]
The complete boundary calculation is small enough to display:
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule
event & $r_{p,j}$ & comparison with $\eps_0$ \\
\midrule
$(2,4)$ & $31/30$ & $\tau_{2,4}>\eps_0$ \\
$(3,2)$ & $13/12$ & $\tau_{3,2}>\eps_0$ \\
$(5,1)$ & $6/5$   & $\tau_{5,1}>\eps_0$ \\
$(7,1)$ & $8/7$   & $\tau_{7,1}>\eps_0$ \\
\midrule
$(2,5)$ & $63/62$ & $\tau_{2,5}<\eps_0$ \\
$(3,3)$ & $40/39$ & $\tau_{3,3}<\eps_0$ \\
$(5,2)$ & $31/30$ & $\tau_{5,2}<\eps_0$ \\
$(7,2)$ & $57/56$ & $\tau_{7,2}<\eps_0$ \\
$(11,1)$ & $12/11$ & $\tau_{11,1}=\eps_0$ \\
\bottomrule
\end{tabular}
\end{center}
Here is the complete arithmetic behind the strict signs.  For an event with
base $p$ and gain ratio $r$, positivity of logarithms gives
\[
 p<r^N\ \Longrightarrow\ \frac1N<\frac{\log r}{\log p},
 \qquad
 r^N<p\ \Longrightarrow\ \frac{\log r}{\log p}<\frac1N.
\]
The cutoff enclosure~\eqref{eq:epsilon-enclosure} follows from the two exact
rational inequalities
\[
 11<(12/11)^{34},\qquad (12/11)^{22}<11.
\]
For the four included top events the kernel checks
\[
 2<(31/30)^{22},\quad 3<(13/12)^{22},\quad
 5<(6/5)^{22},\quad 7<(8/7)^{22};
\]
hence their thresholds exceed $1/22>\eps_0$.  For the four first-missing
events it checks
\[
 (63/62)^{34}<2,\quad (40/39)^{34}<3,\quad
 (31/30)^{34}<5,\quad (57/56)^{34}<7;
\]
hence their thresholds lie below $1/34<\eps_0$.  These are integer
comparisons after denominators are cleared; the tie $(11,1)$ is definitional.

For a fixed prime, monotonicity in $j$ propagates the displayed top-event
and first-missing-event signs through every layer.  Every prime not dividing
$5040$ is at least $11$, and the first-layer threshold is nonincreasing in
the prime; hence its reduced weight is nonpositive, with equality only at
$(11,1)$.  Equation~\eqref{eq:reduced-weight} now compares the event packet
of $5040$ term by term with every competitor.  Thus $5040$ maximizes
$Q_{\eps_0}$.  The tied event has weight zero, and adjoining it multiplies
$5040$ by $11$, proving the same maximality for $55440$.
\end{proof}

\begin{lemma}\label{lem:maximizer-above}
If $n\ge720720$ and $q$ maximizes $Q_{\lambda(n)}$, then $q>5040$.
\end{lemma}

\begin{proof}
The function $\lambda(n)$ is nonincreasing above $5040$.  Exact logarithmic
bounds give
\[
  \lambda(720720)<\frac1{34}<\eps_0,
\]
and hence $\lambda(n)<\eps_0$.  Write $\lambda=\lambda(n)$.  If
$q\le5040$, then maximality at $\eps_0$ gives
\[
 \log Q_\lambda(q)-\log Q_\lambda(5040)
 =\log Q_{\eps_0}(q)-\log Q_{\eps_0}(5040)
  +(\eps_0-\lambda)\log\frac q{5040}\le0.
\]
On the other hand, the exact tie of Lemma~\ref{lem:startup-tie} gives
\[
 \log Q_\lambda(55440)-\log Q_\lambda(5040)
   =(\eps_0-\lambda)\log 11>0.
\]
Thus no $q\le5040$ can maximize $Q_\lambda$, because $55440$ has strictly
larger objective value.
\end{proof}

\begin{proposition}[Reduction to colossally abundant integers]
\label{prop:ca-reduction}
Assume Robin's inequality for $5040<n<720720$.  Then the following are
equivalent:
\begin{enumerate}[label=(\roman*)]
  \item Robin's inequality holds for every $n>5040$;
  \item it holds for every colossally abundant $N>5040$.
\end{enumerate}
\end{proposition}

\begin{proof}
Only (ii)$\Rightarrow$(i) needs proof.  Let $n\ge720720$.  By
Lemma~\ref{lem:ca-exists}, choose a maximizer $q$ for
$Q_{\lambda(n)}$.  Lemma~\ref{lem:maximizer-above} gives $q>5040$, so (ii)
gives Robin's inequality at $q$.  Maximality gives
\eqref{eq:tangent-objective}, and Proposition~\ref{prop:tangent-transfer}
transfers the inequality to $n$.  The assumed finite interval handles the
remaining integers.
\end{proof}

\section{The finite range}\label{sec:finite}

The analytic argument in Section~\ref{sec:rh-forward} starts at
$\log n=74500$.  The exact cutoff therefore requires a proof for all
$5040<n$ below that logarithmic height.  We divide it into three pieces.

\begin{proposition}\label{prop:small-factor}
For $5041\le n<7560$,
\begin{equation}\label{eq:127-35}
  35\sig(n)\le127n.
\end{equation}
Consequently Robin's inequality holds throughout this interval.
\end{proposition}

\begin{proof}
For each integer in the interval, an exact prime-power factorization is
given.  Pairwise coprimality and the identity
$\sig(p^a)=1+p+\cdots+p^a$ reduce \eqref{eq:127-35} to natural-number
arithmetic.  To pass from \eqref{eq:127-35} to Robin's inequality, use the
exact bounds
\[
  e^{\euler}>\frac{177}{100},
  \qquad
  \log\log n>\frac{103}{50},
  \qquad
  \frac{127}{35}<\frac{177}{100}\frac{103}{50}.
\]
\end{proof}

\begin{proposition}\label{prop:startup-tangent}
Robin's inequality holds for $7560\le n<720720$.
\end{proposition}

\begin{proof}
The maximality of $5040$ at $\eps_0$ gives
\[
  \log\A(n)-\eps_0\log n
  \le \log\A(5040)-\eps_0\log5040.
\]
Set $y=\log n$.  It is enough to prove positivity of the explicit gap
\[
 G(y)=\euler+\log\log y-\log\A(5040)
      -\eps_0\bigl(y-\log5040\bigr),
\]
because the preceding inequality then places $\log\A(n)$ strictly below
$\euler+\log\log y$.  The curvature used at this step is explicit:
\[
 G''(y)=-\frac{\log y+1}{y^2(\log y)^2}<0\qquad(y>1).
\]
Thus $G$ is concave, and its value at every point of a closed interval is at
least the smaller of its two endpoint values.  The endpoint checks use the
following strict rational bounds:
\begin{center}
\begin{tabular}{@{}cp{.72\textwidth}@{}}
\toprule
endpoint & certified inequalities \\
\midrule
$7560$ & $\euler>577/1000$, $\log\log\log7560>3917/5000$,
  $\log\A(5040)<269/200$, and
  $\eps_0\log(3/2)<203/13500$ \\
$720720$ & $\euler>72/125$, $\log\log\log720720>191/200$,
  $\log\A(5040)<269/200$, and $\eps_0\log143<5/27$ \\
\bottomrule
\end{tabular}
\end{center}
Here $\A(5040)=403/105$, and the arguments of the last two logarithms arise
from $7560/5040=3/2$ and $720720/5040=143$.  Substitution makes each endpoint
gap a strict rational inequality, so concavity proves positivity throughout
the interval.
\end{proof}

For the much larger interval above $720720$, a compact rational certificate
replaces integer-by-integer factorization.  A certificate row consists of a
log-height interval $[L,U]$, a rational slope $\lambda$, prime-layer cutoffs,
an upper bound for the corresponding product, a lower height bound, and
lower bounds for $\log L$ and $\log U$.  The layer inequalities certify which
prime-power events can have positive reduced weight.  The product inequality
bounds the maximum possible value of
$\log\A(n)-\lambda\log n$.  Finally, concavity reduces the Robin comparison
on $[L,U]$ to two endpoint inequalities.

More precisely, for a cutoff vector $c=(c_1,\ldots,c_d)$ define the layer box
\[
 \mathcal B(c)=\{(p,j):p\ \hbox{prime},\ 1\le j\le d,\ p\le c_j\}.
\]
The reduced weight of an event is
\begin{equation}\label{eq:row-reduced-weight}
 w_{p,j}(\lambda)=g_{p,j}-\lambda\log p
 =\log p\,(\tau_{p,j}-\lambda).
\end{equation}
To state the integer boundary checks without pretending that a cutoff is
prime, extend this expression to every real base $x>1$ by
\[
 \widetilde w_j(x;\lambda)=
 \log\!\left(1+\frac{x-1}{x(x^j-1)}\right)-\lambda\log x.
\]
For a prime $p$, this is exactly $w_{p,j}(\lambda)$.  For every layer $j$,
the row proves
\[
 \widetilde w_j(c_j;\lambda)\ge0,
 \qquad \widetilde w_j(c_j+1;\lambda)\le0,
\]
using the rational logarithm bounds below.  The gain decreases with the base,
so these two boundary signs classify every prime in that layer.  The extra
check $\widetilde w_{d+1}(2;\lambda)\le0$, together with monotonicity in the
layer and base, excludes every event above the stored vector.  Thus events inside
$\mathcal B(c)$ have nonnegative weight and all events outside have
nonpositive weight.  Any integer's actual exponent packet is consequently
bounded above by the sum over this finite box; this is the precise sense in
which the box is a valid worst case.

Appendix~\ref{app:certificate} prints the complete first row, the scaled
logarithm checker, and the two endpoint predicates.  Appendix
\ref{app:cover-inventory} lists all 36 intervals and their main structural
parameters.  Keeping those arithmetic audits separate here leaves the main
argument focused on the row schema and its soundness theorem.

The logarithm certificates used here are elementary and explicit.  For a
rational $q\ge1$, put $z=(q-1)/(q+1)$.  Then $0\le z<1$ and, for $N\ge1$,
\begin{align}
 L_N(q)&=2\sum_{i=0}^{N-1}\frac{z^{2i+1}}{2i+1},\notag\\
 U_N(q)&=L_N(q)+\frac{2z^{2N+1}}{1-z^2},\label{eq:log-series}\\
 L_N(q)&\le\log q\le U_N(q).\notag
\end{align}
The upper remainder is deliberately coarse: it follows by deleting the
denominators $2i+1$ from the positive tail of the atanh series.  Consequently
both bounds in \eqref{eq:log-series} are rational and their soundness is proved
once for arbitrary $q$ and $N$.  Every row in this proof uses $N=20$.

\paragraph{Certificate discovery versus certificate checking.}
A practical way to find a row is to choose rational $L,U,\lambda$ and then,
for layer $j$, choose an integer cutoff $c_j$.  The checker compares the
threshold formula at $c_j$ and $c_j+1$: the former must have nonnegative
reduced weight and the latter nonpositive reduced weight.  Monotonicity in
the base then proves the signs for every prime in that layer.  A final check
at base $2$ proves that no still higher layer can contribute positively.
From the resulting finite box one computes the exact integer products
\[
A=\prod(p^{j+1}-1),\qquad
B=\prod p(p^j-1),\qquad
Q=\prod p.
\]
All three products are over $\mathcal B(c)$.  Their logarithms give exactly
\[
\sum_{(p,j)\in\mathcal B(c)}w_{p,j}(\lambda)
 =\log A-\log B-\lambda\log Q.
\]
For example, Row~00 has $c=[17,5,3,2,2]$.  Its layers contain respectively
the prime bases
\[
 \{2,3,5,7,11,13,17\},\quad \{2,3,5\},\quad
 \{2,3\},\quad \{2\},\quad \{2\}.
\]
Direct multiplication gives
\begin{align*}
 A&=8\,490\,305\,136\,604\,741\,632\,000,\qquad
 B=1\,651\,300\,226\,181\,365\,760\,000,\\
 Q&=367\,567\,200.
\end{align*}
The kernel then verifies, among the remaining row predicates,
\[
 A\le\frac{5141587823941}{10^{12}}B,
 \qquad
 2^{28}\frac{11486475}{8388608}\le Q.
\]
Rational bounds of the forms $A\le(\text{gain upper})B$ and
$2^e m\le Q$, together with \eqref{eq:log-series}, produce the objective and
height bounds.  If either endpoint inequality fails, one changes the slope
or shortens the interval; accepted endpoints are then chained exactly.
This search is only certificate discovery.  It need not be trusted or even
reproduced: the stored row contains all of its outputs, the general soundness
lemma proves what successful checks imply, and Lean's kernel evaluates every
row predicate from those visible rational and integer values.

The discovery process was iterative, not an optimization computation.  An
earlier checked cover contained 39 rows.  The cancellation-aware coefficient
revision in \commitlink{208b44750090b7b0e2254e3d511b4d119052cd03}{208b447}
lowered the analytic handoff from $100000$ to $74500$ and removed the last
three rows, leaving the present 36-row witness.  Rejected candidate rows were
not retained as a stable trace, so no numerical count of trial proposals is
claimed.  Nor is 36 claimed minimal: it is an upper bound supplied by one
accepted cover, and there is no nontrivial lower bound or optimality theorem
for this certificate format.  Different slopes, interval widths, or
logarithm approximants could change the row count without changing the
soundness argument.

The historical discovery runs were not instrumented per candidate, so the
paper does not report invented search times or a trial count.  Appendix
\ref{app:cover-inventory} instead reports a reproducible quantity: the elapsed
time for each accepted row module in one identified clean CI build.  Those
times measure elaboration and kernel checking on that runner, not intrinsic
certificate complexity; they vary with hardware, toolchain, and cache state.

The height data certify that the relevant prime-base product is at least
$2^e m$; the checker turns this into a lower logarithmic height with a
20-term rational log series.  The gain bound is likewise converted into an
upper logarithmic objective.  Thus this row checks the two literal rational
inequalities displayed in Lemma~\ref{lem:row-sound}, not floating-point
approximations.  Its complete definition and kernel proof are
\codefile{Robin1984/Finite/Certificates/Row00.lean}.  The other rows have the
same schema; the full list and gap-free cover proof are
\codefile{Robin1984/Finite/Certificates/AllRows.lean}, with all individual
records in \codedir{Robin1984/Finite/Certificates}.

\begin{lemma}[Soundness of a finite row]\label{lem:row-sound}
Suppose a row $[L,U]$ satisfies its layer-sign, product, height, and endpoint
inequalities.  If $n>5040$ and $L\le\log n\le U$, then $\M(n)<0$.
\end{lemma}

\begin{proof}
The sign checks and \eqref{eq:reduced-weight} bound the actual factorization
packet by the finite threshold box.  The exact product bounds convert that
box into an upper bound $B$ for
$\log\A(n)-\lambda\log n$.  The two endpoint checks state
\[
  B<\euler+\log\log L-\lambda L,
  \qquad
  B<\euler+\log\log U-\lambda U.
\]
Concavity of $y\mapsto\log\log y-\lambda y$ gives the same strict inequality
at $y=\log n$.  Rearrangement is $\M(n)<0$.
\end{proof}

\begin{proposition}[Certified finite cover]\label{prop:finite-cover}
Robin's inequality holds whenever
\begin{equation}\label{eq:finite-log-range}
  720720\le n,
  \qquad
  \log n<74500.
\end{equation}
\end{proposition}

\begin{proof}
Thirty-six rational rows form a gap-free chain from $336/25$ to
$37283397387/500000$, an endpoint strictly larger than $74500$.  Since
$336/25<\log720720$, they cover \eqref{eq:finite-log-range}.  Every row
satisfies the hypotheses of Lemma~\ref{lem:row-sound}.  In the final retained
row the first-layer product includes every prime at most $70849$; it is split
into 105 contiguous blocks, whose exact products concatenate to the required
prefix.  The blocks cover the half-open base range $[0,70850)$ without a gap,
and each block proves its numerator, denominator, and prime-base product.
Concatenation therefore reconstructs the same first-layer factors in $A,B,Q$
that a monolithic product would contain; the split changes evaluation cost,
not the mathematical packet.
All comparisons are integer or rational inequalities.  Thus the list of rows
and their checks constitute a finite proof of the proposition.
\end{proof}

Combining Propositions~\ref{prop:small-factor},
\ref{prop:startup-tangent}, and~\ref{prop:finite-cover} gives the following.

\begin{theorem}[Finite completion]\label{thm:finite}
If $5040<n$ and $\log n<74500$, then Robin's inequality holds.
\end{theorem}

In particular, Proposition~\ref{prop:ca-reduction} is now unconditional.

\section{The implication under the Riemann hypothesis}
\label{sec:rh-forward}

Let
\[
  \vartheta(x)=\sum_{p\le x}\log p,
  \qquad
  \psi(x)=\sum_{p^k\le x}\log p.
\]
The analytic estimate is most transparent after setting $h=\log n$ and
\begin{equation}\label{eq:natural-scale}
  S(h)=h^{-1/2}(\log h)^{-1}.
\end{equation}

The section is easiest read backward from its last line.  We seek
$\M(n)<0$.  Proposition~\ref{prop:budget} bounds this margin by an analytic
debit $\E(h)$ minus an arithmetic credit $\Pcost(h)$.  The weighted explicit
formula controls the debit; a complete block of prime squares supplies the
credit; and Proposition~\ref{prop:coefficient-gap} proves that, once
$h\ge74500$, the credit is at least $(113/50)S(h)$ while the debit is
strictly smaller.  The formulas below establish these three statements but
do not add another logical layer.

For a first reading, Lemma~\ref{lem:weighted-ef} may be used as the analytic
input and its kernel-estimate proof skipped; the narrative resumes at the
definition of $\Pcost(h)$ and $\E(h)$.  The intervening integration-by-parts
calculation is retained because it explains the exact constant $c_0$, the
asymmetric error bound, and the otherwise delicate endpoint $m=1$.

We first record the weighted explicit-formula input.  For $m\ge1$, define
\begin{equation}\label{eq:weight}
  w_m(t)=t^{-m-1}\frac{m\log t+1}{(\log t)^2},
  \qquad
  I_m(x)=\int_x^{\infty}(\psi(t)-t)w_m(t)\,dt.
\end{equation}
For a nontrivial zero $\rho$ of $\zeta$, counted with multiplicity, put
\[
  K_m(\rho,x)=\int_x^{\infty}
    t^{\rho-m-1}\frac{m\log t+1}{(\log t)^2}\,dt.
\]

\begin{lemma}[Robin's weighted explicit formula]\label{lem:weighted-ef}
Assume $\RH$.  For $m\ge1$ and $x\ge2$,
\begin{equation}\label{eq:weighted-ef}
  I_m(x)=-\sum_{\rho}\frac{K_m(\rho,x)}{\rho}-T_m(x),
\end{equation}
where the pole, gamma-factor, and trivial-zero correction is the explicit
nonnegative integral
\begin{equation}\label{eq:trivial-correction}
 T_m(x)=\int_x^\infty w_m(t)
 \left(\log(2\pi)+\frac12\log(1-t^{-2})\right)\,dt.
\end{equation}
For $t\ge2$ the parenthesis lies between $0$ and $\log(2\pi)$, and hence
\begin{equation}\label{eq:trivial-correction-bound}
 0\le T_m(x)\le
 \frac{\log(2\pi)x^{-m}}{\log x}.
\end{equation}
If
\[
  c_0=\euler+2-\log(4\pi),
\]
then
\begin{equation}\label{eq:weighted-bound}
 -B_m(x)-\frac{\log(2\pi)x^{-m}}{\log x}
 \le I_m(x)\le B_m(x),
\end{equation}
where
\begin{equation}\label{eq:Bmx}
 B_m(x)=c_0x^{1/2-m}(\log x)^{-1}
 \left(m+(\log x)^{-1}
 +\frac{4}{(2m-1)(\log x)^2}\right).
\end{equation}
\end{lemma}

\begin{proof}
Apply the explicit formula to the continuous cutoff whose Mellin transform
is $K_m(s,x)/s$.  The arithmetic side is the von Mangoldt sum associated
with $I_m(x)$; moving the vertical line separates the pole at $1$, the
nontrivial zeros, and the negative even zeros.  Every interchange is
justified by an explicit summable norm majorant, so the zero sum retains
analytic multiplicity rather than choosing an enumeration without proof.

The kernel calculation is not a black box.  Since
\[
 -\frac{d}{dt}\frac{t^{-m}}{\log t}
 =t^{-m-1}\frac{m\log t+1}{(\log t)^2},
\]
one integration by parts gives
\begin{equation}\label{eq:kernel-first-parts}
 \frac{K_m(\rho,x)}{\rho}
 =\frac{x^{\rho-m}}{\rho\log x}
  \int_x^\infty\frac{t^{\rho-m-1}}{\log t}\,dt.
\end{equation}
A second integration by parts, with
$d(t^{\rho-m})=(\rho-m)t^{\rho-m-1}\,dt$, separates the leading term
\[
 \frac{m}{\rho(m-\rho)}
 \frac{x^{\rho-m}}{\log x}
\]
from a remainder containing $(\log t)^{-2}$.  Bounding that remainder once
more by integration against $(\log t)^{-3}$ gives, under
$\RH$ and hence $\Re\rho=1/2$, the pointwise majorant
\[
 \left|\frac{K_m(\rho,x)}{\rho}\right|
 \le \frac1{|\rho|^2}\,
 x^{1/2-m}(\log x)^{-1}
 \left(m+(\log x)^{-1}
       +\frac4{(2m-1)(\log x)^2}\right).
\]
Hadamard factorization of the completed zeta function supplies the exact
multiplicity-counted identity
\[
  \sum_{\rho}|\rho|^{-2}=\euler+2-\log(4\pi)=c_0.
\]
Summing the majorant gives $B_m(x)$.  The combined pole/trivial-zero factor
is exactly \eqref{eq:trivial-correction}; its integrand bound and
$\int_x^\infty w_m(t)\,dt=x^{-m}/\log x$ prove
\eqref{eq:trivial-correction-bound}, explaining the asymmetry in
\eqref{eq:weighted-bound}.

The contour identity initially covers $m\ge2$.  For the endpoint let
\[
 q(t)=\frac{t(\log t+1)}{2\log t+1},\qquad
 q'(t)=\frac{\log t(2\log t+3)}{(2\log t+1)^2}.
\]
Exact integration by parts gives
\[
 I_1(x)=q(x)I_2(x)+\int_x^\infty q'(t)I_2(t)\,dt.
\]
The same identity is proved separately for the zero series and for
$T_m$, with absolute-integrability bounds licensing each interchange.
Substitution of the $m=2$ formula therefore yields \eqref{eq:weighted-ef}
at $m=1$, rather than obtaining it by a limiting convention.  This is
Robin's Lemma~2 with no omitted endpoint.
\end{proof}

Costa Pereira's estimates for $\psi-\vartheta$, with the corrected constants
from~\cite{CostaPereira1987}, control the prime-power part separated from
\eqref{eq:weighted-ef}.  Abel summation supplies the complementary lower
bound for a complete block of prime squares.

Define the complete prime cost
\begin{equation}\label{eq:prime-cost}
  \Pcost(h)=\sum_{p\le h/2}
  \min\!\left\{\frac{\log p}{h\log h},\frac1{p^2}\right\}.
\end{equation}
Also define
\begin{align}
  \E(h)={}&(2+c_0)\frac{h^{-1/2}}{\log h}
  +(c_0-2)\frac{h^{-1/2}}{(\log h)^2}\notag\\
  &+(8+4c_0)\frac{h^{-1/2}}{(\log h)^3}
  +2\frac{h^{-2/3}}{\log h}
  +\log(2\pi)\frac{h^{-1}}{\log h}.
  \label{eq:mertens-scalar}
\end{align}
Thus $\E(h)$ is a uniform upper bound assembled from the weighted
prime-function errors, whereas $\Pcost(h)$ is a nonnegative deduction forced
by completing the exponent sum to all small primes.  Their names record
their roles in \eqref{eq:budget}; neither is a new number-theoretic function
outside this proof.

\begin{proposition}[Complete exponent budget]\label{prop:budget}
Assume $\RH$.  If $n\ge1$ and $h=\log n\ge20000$, then
\begin{equation}\label{eq:budget}
  \M(n)\le \E(h)-\Pcost(h).
\end{equation}
\end{proposition}

\begin{proof}
For a prime $p$ occurring in $n$ with exponent $a$, the telescoping identity
from Lemma~\ref{lem:event-decomp} and $\log y\le y-1$ give
\begin{equation}\label{eq:prime-gain}
 \log\frac{1-p^{-(a+1)}}{1-p^{-1}}
 \le \frac1p-p^{-(a+1)}-m_p,
 \qquad
 m_p=\log(1-p^{-1})+p^{-1}\le0.
\end{equation}
Subtract $a\log p/(h\log h)$ from each prime contribution.  Completing the
sum to all primes $p\le h$ does not lose the omitted primes: if $a=0$ and
$p\le h/2$, the benchmark contribution pays at least the minimum in
\eqref{eq:prime-cost}.  Summation therefore yields a prime-reciprocal
expression minus $\Pcost(h)$.

Partial summation writes the prime-reciprocal expression as
$\log\log h$ plus the Meissel--Mertens constant and a weighted
$\vartheta$-error.
Replacing $\vartheta$ by $\psi$ separates the nonnegative prime-power tail.
Lemma~\ref{lem:weighted-ef} and the Costa Pereira bounds show that the
remaining weighted error is at most \eqref{eq:mertens-scalar}.  The Mertens
constants cancel with the sum of the $m_p$, giving exactly
\eqref{eq:budget}.
\end{proof}

The numerical heart of the large-height proof is the following strict gap.

\begin{proposition}[Explicit coefficient gap]\label{prop:coefficient-gap}
Assume $\RH$.  For $h\ge74500$,
\begin{equation}\label{eq:two-coefficients}
  \E(h)<\frac{113}{50}S(h),
  \qquad
  \Pcost(h)\ge\frac{113}{50}S(h).
\end{equation}
\end{proposition}

\begin{proof}
For the first inequality, divide \eqref{eq:mertens-scalar} by $S(h)$.
The exact identity becomes
\[
  2+c_0+(c_0-2)(\log h)^{-1}
  +(8+4c_0)(\log h)^{-2}
  +2H^{-1/6}+\log(2\pi)h^{-1/2}.
\]
Uniform rational bounds valid for every $h\ge74500$ control
$(\log h)^{-1}$, $h^{-1/6}$, $h^{-1/2}$, $c_0$, and $\log(2\pi)$.
The values actually used are
\begin{equation}\label{eq:error-rational-data}
\begin{aligned}
 \log h&\ge\frac{56}{5}, &
 (\log h)^{-1}&\le\frac5{56}, &
 (\log h)h^{-1/6}&\le\frac{87}{50},\\
 h^{-1/2}&\le\frac1{272}, &
 c_0&\le\frac1{20}, &
 \log(2\pi)&\le\frac{46}{25}.
\end{aligned}
\end{equation}
There is no numerical conflict in the bound for $c_0$:
\[
 c_0=\euler+2-\log(4\pi)
     =0.0461914179\ldots < 0.05=\frac1{20}.
\]
The proof does not depend on that decimal evaluation.  The harmonic-number
and logarithm bounds in Appendix~\ref{app:coefficients} prove
$c_0<154/3125<1/20$ rationally.  Substitution into
\eqref{eq:error-rational-data}, while retaining the favorable negative
coefficient $c_0-2$, gives the exact margin
\[
 \frac{\E(h)}{S(h)}\le\frac{3010451}{1332800}
 =\frac{113}{50}-\frac{1677}{1332800}<\frac{113}{50}.
\]

For the second inequality, take the complete prime-square block between
$\sqrt{2H}$ and $h/2$.  Abel summation gives a dominant normalized main term
tending to $2\sqrt2$, while the prime-function error, endpoint, and
prime-power terms are lower order.  The calculation retains the RH error at
the far endpoint instead of replacing the whole $\vartheta$ tail by a coarse
global bound; only after that cancellation is the remaining nonnegative
prime-power contribution discarded.  Appendix~\ref{app:coefficients} gives
the complete normalized expression and every rational substitution.  The
resulting exact lower margin is
\[
 \frac{\Pcost(h)}{S(h)}\ge
 \frac{15537277889}{6868000000}
 =\frac{113}{50}+\frac{15597889}{6868000000}>
 \frac{113}{50}.
\]
Thus the two sides of the gap are proved independently and meet with positive
rational margins.
\end{proof}

\begin{theorem}[The RH implication]\label{thm:rh-forward}
If $\RH$ holds, then Robin's inequality holds for every $n>5040$.
\end{theorem}

\begin{proof}
If $\log n<74500$, use Theorem~\ref{thm:finite}.  Otherwise combine
Propositions~\ref{prop:budget} and~\ref{prop:coefficient-gap}:
\[
  \M(n)
  <\left(\frac{113}{50}-\frac{113}{50}\right)S(\log n)
  =0.
\]
This is equivalent to Robin's inequality.
\end{proof}

\section{The Nicolas--Landau oscillation}\label{sec:oscillation}

Define Nicolas's finite product and normalized function by
\begin{equation}\label{eq:nicolas-function}
  \Pprod(x)=\prod_{p\le x}\left(1-\frac1p\right),
  \qquad
  F(x)=e^{\euler}\log\vartheta(x)\,\Pprod(x).
\end{equation}
The signed quantity used below is $\log F(x)$.

Let
\[
  k(t)=\frac{(\log t)^{-1}+(\log t)^{-2}}{t^2},
\]
and put
\begin{equation}\label{eq:KJ}
 K(x)=\int_x^{\infty}(\vartheta(t)-t)k(t)\,dt,
 \qquad
 J(x)=\int_x^{\infty}(\psi(t)-t)k(t)\,dt.
\end{equation}

For functions $g,h:\R\to\R$, write $g=\Omega_-(h)$ at infinity if there
is $c>0$ such that, for every $X$, some $x\ge X$ satisfies
$g(x)\le-c h(x)$.

Only two outputs of this section are needed later.  First,
$\log F(x)$ is bounded above by the weighted prime error $J(x)$ plus a term
of order $x^{-1}$.  Second, if $\RH$ fails, Landau's principle forces
$J(x)$ below a negative multiple of $x^{-b}$ arbitrarily far out for some
$b<1/2$.  Since $x^{-1}=o(x^{-b})$, the first output transfers the second
one to $\log F$.  Section~\ref{sec:lcm} then absorbs the remaining LCM
losses, which are only of order $P^{-1/2}\log P$.

\begin{lemma}[Finite Nicolas comparison]\label{lem:nicolas-comparison}
For all sufficiently large $x$,
\begin{equation}\label{eq:nicolas-upper}
  \log F(x)\le J(x)+\frac4x.
\end{equation}
\end{lemma}

\begin{proof}
The exact decomposition, with no asymptotic notation, is
\begin{align}
 \log F(x)={}&R_M(x)+R_\vartheta(x)+K(x),
 \label{eq:finite-nicolas-split}\\
 R_M(x)={}&
 \sum_{0<n\le\lfloor x\rfloor}
 \left(\log(1-n^{-1})+n^{-1}\right)-(M-\euler),\notag\\
 R_\vartheta(x)={}&
 \log\log\vartheta(x)-\log\log x
 -\frac{\vartheta(x)-x}{x\log x},\notag
\end{align}
where the summand is understood to be zero for nonprimes and $M$ is the
Meissel--Mertens constant in the convergent prime summand series.  The
explicit tail estimate gives $|R_M(x)|\le4/x$.  The inequality
$\log y\le y-1$, applied to the ratio of the two logarithmic heights, is
exactly $R_\vartheta(x)\le0$ after simplification.

Finally
\[
 J(x)-K(x)=\int_x^\infty
   \bigl(\psi(t)-\vartheta(t)\bigr)k(t)\,dt\ge0,
\]
because both factors are nonnegative.  Applying these three bounds to
\eqref{eq:finite-nicolas-split} gives \eqref{eq:nicolas-upper}.
\end{proof}

\begin{proposition}[Nicolas--Landau negative oscillation]
\label{prop:nicolas-landau}
If $\RH$ is false, then there is $b$ with
\begin{equation}\label{eq:b-range}
  0<b<\frac12
\end{equation}
such that
\begin{equation}\label{eq:J-omega}
  J(x)=\Omega_-(x^{-b}).
\end{equation}
\end{proposition}

\begin{proof}
Failure of $\RH$, together with the functional equation and conjugation
symmetry, gives a nontrivial zero $\rho$ of $\zeta$ with
$1/2<\Re\rho<1$.  On its horizontal line choose a zero $\rho_*$ with
maximal real part.  Choose
\[
 1-\Re\rho_*<b<\frac12.
\]

The contradiction is an instance of a simple positivity obstruction.
If the corrected tail $J(x)+x^{-b}$ were eventually positive, its Mellin
transform would be the Laplace transform, under $x=e^y$, of a positive
measure.  Positivity makes convergence propagate to every real point that
the analytic continuation can cross.  The zeta logarithmic derivative,
however, gives that continuation a pole at $s=1-\rho_*$, strictly inside
the propagated half-plane.  The remainder of the proof makes each part of
this obstruction precise.

Suppose \eqref{eq:J-omega} fails.  Then, beyond some $X$,
\begin{equation}\label{eq:positive-tail}
  J(x)+x^{-b}>0.
\end{equation}
Define the positive measure
\[
  d\mu_b(x)=\boldsymbol{1}_{(X,\infty)}(x)
       x^{-1}\bigl(J(x)+x^{-b}\bigr)\,dx
\]
and use $Y(x)=\log x$ as the random variable.  Its complex
moment-generating function is the Mellin transform
\begin{equation}\label{eq:landau-mgf}
  M_b(s)=\int_X^\infty x^{s-1}\bigl(J(x)+x^{-b}\bigr)\,dx.
\end{equation}
For $\Re s<0$ the integral is computed directly.  Integration by parts in
the $J$ term expresses it through the Mellin transform of $\psi(x)-x$ and
hence through $-\zeta'(1-s)/\zeta(1-s)$ after its pole at $1$ is removed.
The added power has the exact transform
\[
  \int_X^\infty x^{s-b-1}\,dx=\frac{X^{s-b}}{b-s}
  \qquad(\Re s<b).
\]
These formulas define an analytic continuation $H_b(s)$ wherever the zeta
factor is regular.

Here is the transform calculation used in that sentence.  The Frullani
identity
\[
 k(t)=\int_0^\infty (u+1)t^{-(u+2)}\,du
\]
and Fubini's theorem give, for $\Re s<0$,
\begin{equation}\label{eq:J-mellin-explicit}
 \int_3^\infty x^{s-1}J(x)\,dx
 =\int_0^\infty (u+1)
 \frac{\Phi_3(u+1-s)-3^s\Phi_3(u+1)}{s}\,du,
\end{equation}
where
\begin{align}
 \Phi_3(z)={}&
 \left(\frac{-\zeta'(z)}{z\zeta(z)}-\frac1{z-1}\right)\notag\\
 &-\int_1^3(\psi(t)-t)t^{-z-1}\,dt.
 \label{eq:psi-tail-continuation}
\end{align}
The apparent value at $s=0$ is filled by analytic continuation.  Absolute
integrability of the three-variable carrier $3<x<t$, $u>0$ licenses the two
exchanges of integration in \eqref{eq:J-mellin-explicit}; compact and
large-$u$ majorants then prove analyticity of the filled expression.  Formula
\eqref{eq:psi-tail-continuation} makes the singularity source explicit: the
finite startup integral is entire, while the logarithmic derivative records
the nontrivial zeros of $\zeta$.

We now separate the two roles of Landau's argument.  First, positivity of
$\mu_b$ makes the real convergence set of \eqref{eq:landau-mgf} convex.
At an interior point $a$, the derivatives of $M_b$ are its nonnegative
moments
\[
  \int (\log x)^k e^{a\log x}\,d\mu_b(x).
\]
If an analytic continuation has a power-series radius reaching $a+d$, its
Taylor series bounds the sum of these moments at $d\ge0$; monotone
convergence then proves actual integrability at $a+d$.  Iterating this strict
crossing shows that every real $\sigma<b$ lies in the interior of the true
integrability set.  Consequently $M_b$ itself is analytic throughout the
half-plane $\Re s<b$ and agrees there with $H_b$ by the identity theorem.

Second, put $s_0=1-\rho_*$.  Since
$\Re s_0=1-\Re\rho_*<b$, the preceding conclusion makes $M_b$ analytic, and
therefore locally bounded, at $s_0$.  Approach that point along
\[
  s_\delta=1-\rho_*-\delta,\qquad \delta>0.
\]
Maximality of $\Re\rho_*$ on its horizontal line says that
$\zeta(\rho_*+\delta)\ne0$, so $H_b(s_\delta)$ is regular for every
$\delta>0$.  At the endpoint, however, $1-s_0=\rho_*$ and the logarithmic
derivative has the zero pole; the norm of $H_b(s_\delta)$ tends to infinity
as $\delta\downarrow0$.  Since $M_b(s_\delta)=H_b(s_\delta)$, analytic
boundedness and divergence contradict one another.  Thus the assumed
eventual positivity is impossible, proving \eqref{eq:J-omega}.
\end{proof}

The proof just given is the strict form of the oscillation argument used by
Nicolas and Robin.  Its quantifiers are important: the excursions occur
arbitrarily far out, rather than at one selected numerical frontier.
The positive-transform step is not imported as an unnamed principle.
Its reusable formal statement proves that if a nonnegative exponential
transform converges at every real exponent below a frontier and has an
analytic continuation across the frontier, then it actually converges at
some strictly larger exponent.  The proof expands the continuation into its
power series, identifies its coefficients with nonnegative moments, and
uses monotone convergence to recover exponential integrability.  This
generic theorem is the formal counterpart of
Lemma~\ref{lem:one-sided-mellin}.
The subsequent Nicolas modules supply \eqref{eq:J-mellin-explicit}, the
rightmost-zero ray, and the blow-up contradiction.

\begin{corollary}\label{cor:finite-nicolas-omega}
If $\RH$ is false, there exists $0<b<1/2$ such that
\begin{equation}\label{eq:logF-omega}
  \log F(x)=\Omega_-(x^{-b}).
\end{equation}
\end{corollary}

\begin{proof}
Use Lemma~\ref{lem:nicolas-comparison} and
$x^{-1}=o(x^{-b})$, which holds because $b<1$.
\end{proof}

\section{Least common multiples and the converse}\label{sec:lcm}

Let
\[
  L_P=\operatorname{lcm}(1,2,\dots,P).
\]
The classical identity $\log L_P=\psi(P)$ connects this finite integer with
the analytic frontier.  Define the logarithmic height loss
\begin{equation}\label{eq:height-loss}
  D(P)=\log\log\psi(P)-\log\log\vartheta(P).
\end{equation}
The saturated Euler product differs from the actual abundancy of $L_P$ by
the nonnegative prime-power reserve
\begin{equation}\label{eq:tower-reserve}
  T(P)=\sum_{p\le P}
   -\log\!\left(1-p^{-a_p-1}\right),
  \qquad
  a_p=\max\{a:p^a\le P\}.
\end{equation}

\begin{lemma}[Exact LCM identity]\label{lem:lcm-identity}
For all sufficiently large $P$,
\begin{equation}\label{eq:lcm-identity}
  \M(L_P)=-\log F(P)-D(P)-T(P).
\end{equation}
\end{lemma}

\begin{proof}
The finite Euler product gives
\[
  \sum_{p\le P}-\log(1-p^{-1})
   =-\log \Pprod(P),
\]
where $\Pprod(P)$ denotes the product in \eqref{eq:nicolas-function}.  The
prime-power factorization of $L_P$ gives
\[
  -\log \Pprod(P)=\log\A(L_P)+T(P).
\]
Now expand $\log F(P)$ and use $\log L_P=\psi(P)$.  Rearrangement is exactly
\eqref{eq:lcm-identity}.
\end{proof}

\begin{lemma}[The transfer losses]\label{lem:transfer-loss}
For every $b<1/2$,
\begin{equation}\label{eq:loss-little-o}
  D(P)+T(P)=o(P^{-b}).
\end{equation}
\end{lemma}

\begin{proof}
The elementary bound
\[
  0\le\psi(P)-\vartheta(P)
  \le2\sqrt P\log P
\]
and a linear lower bound for $\vartheta(P)$ give
\[
  0\le D(P)\ll \frac{\log P}{\sqrt P}.
\]
Splitting the reserve at $\sqrt P$ and summing the geometric tails gives
$T(P)\ll P^{-1/2}$.  Since
$P^{-1/2}\log P=o(P^{-b})$ whenever $b<1/2$, the claim follows.
\end{proof}

\begin{theorem}[The converse implication]\label{thm:converse}
If Robin's inequality holds for every $n>5040$, then $\RH$ holds.
\end{theorem}

\begin{proof}
Suppose $\RH$ is false.  Choose $b$ as in
Corollary~\ref{cor:finite-nicolas-omega}.  Negative excursions of
$\log F(P)$ give positive excursions of $-\log F(P)$ of order $P^{-b}$.
By Lemma~\ref{lem:transfer-loss}, subtracting $D(P)+T(P)$ preserves such
excursions.  Lemma~\ref{lem:lcm-identity} therefore gives arbitrarily large
$P$ with $\M(L_P)>0$.  Since $L_P\ge P$, these least common multiples
eventually exceed $5040$, and $\M(L_P)>0$ is a literal failure of Robin's
inequality.  This contradicts the hypothesis.
\end{proof}

\section{Assembly of the classical equivalences}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The implication $\RH\Rightarrow$\eqref{eq:robin} is
Theorem~\ref{thm:rh-forward}.  The reverse implication is
Theorem~\ref{thm:converse}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ca-main}]
If $\RH$ holds, Theorem~\ref{thm:main} gives Robin's inequality for every
integer above $5040$, hence in particular for every colossally abundant one.
Conversely, assume it for every colossally abundant integer above $5040$.
The finite startup theorem and Proposition~\ref{prop:ca-reduction} extend it
to every integer above $5040$.  Theorem~\ref{thm:main} then gives $\RH$.
\end{proof}

\section{Lagarias's elementary criterion}\label{sec:lagarias}

The proof of Theorem~\ref{thm:lagarias} uses the classical Robin
implication above the cutoff and the same oscillation in the converse.  For the forward implication, Lagarias's Lemma~3.1 gives,
for $n\ge3$,
\begin{equation}\label{eq:lagarias-lower}
  e^{\euler}n\log\log n\le e^{H_n}\log H_n.
\end{equation}
Indeed $\euler+\log n\le H_n$, exponentiation gives
$e^{\euler}n\le e^{H_n}$, and
$\log n\le H_n$ gives $\log\log n\le\log H_n$; all factors have the
required signs.  Under $\RH$, Theorem~\ref{thm:main} and
\eqref{eq:lagarias-lower} prove \eqref{eq:lagarias} for $n>5040$.
The case $n=1$ is equality.  The interval $2\le n\le5040$ is split into
46 consecutive blocks.  Each block records an exact upper bound for
$\sig(n)$ throughout the block and rational lower bounds for $H_n$,
$e^{H_n}$, and $\log H_n$.  The reusable block soundness theorem converts
those checks into \eqref{eq:lagarias}; all arithmetic checks use
\path{decide +kernel}, not \path{native_decide}.

For the converse, a relaxed form of Lagarias's Lemma~3.2 suffices:
for $n\ge20$,
\begin{equation}\label{eq:lagarias-upper}
 H_n+e^{H_n}\log H_n
 \le e^{\euler}n\log\log n+\frac{24n}{\log n}.
\end{equation}
The published lemma has the sharper constant $7$; no sharp constant is
needed here.  Apply \eqref{eq:lagarias-upper} to
$L_P=\mathop{\rm lcm}(1,\ldots,P)$.  If \eqref{eq:lagarias} holds, the
positive logarithmic Robin margin at $L_P$ is at most
$24/\log L_P$.  The elementary Chebyshev lower bound
$\log L_P\gg P$ makes this $O(P^{-1})$.  The already formalized
Nicolas--Landau argument under $\neg\RH$ supplies positive margin excursions
of order $P^{-b}$ for some $0<b<1/2$, while $P^{-1}=o(P^{-b})$.
The two estimates contradict one another for arbitrarily large $P$.

The corresponding Lean declarations are
\path{robinBound_le_exp_harmonic_mul_log_harmonic},
\path{lagarias_upper_bound},
\path{lagarias_finite_two_to_5040}, and
\path{riemannHypothesis_iff_lagariasElementaryCriterion} in namespace
\path{Robin1984}. They are in \codedir{Robin1984/Lagarias}.
The forward argument combines the harmonic estimate with the bounded
verification. The converse calls the LCM oscillation theorem directly.

\section{Degree-one primes and a nonabelian example}

Write \(a_K(p)\) for the number of prime ideals of \(K\) above a
rational prime \(p\) with residue degree one. Put
\[
 \Theta_K^{(1)}(x)=\sum_{\substack{p\le x\\p\ \mathrm{prime}}}
     a_K(p)\log p\,(1-p/x).
\]
\begin{proposition}\label{prop:degree-one-primes}
For a fixed number field \(K\), the corrected ideal Robin criterion
\eqref{eq:ideal-robin} is equivalent to the existence of a constant
\(C_K\) such that
\[
 \Theta_K^{(1)}(x)\ \geq\ x/2-C_K\sqrt{x}
\]
for all sufficiently large \(x\). Consequently Dedekind ERH is
equivalent to this lower bound in every number field.
\end{proposition}

\begin{proof}
Write \(d=[K:\mathbb Q]\), and let \(f_{\mathfrak p}\) and
\(e_{\mathfrak p}\) be the residue degree and ramification index
of \(\mathfrak p\) over \(p\). At any given power \(p^k\) the
coefficient of the prime-ideal sum for \(Z=\zeta_K\) is
\[
 \log p\sum_{\substack{\mathfrak p\mid p\\ f_{\mathfrak p}\mid k}}
       f_{\mathfrak p} \ \leq\ d\log p
\]
by \(\sum_{\mathfrak p\mid p}e_{\mathfrak p}f_{\mathfrak p}=d\).
The coefficient at \(k=1\) is \(a_K(p)\log p\).
Take an absolute Chebyshev constant \(C_\vartheta\) such that
\(\sum_{p\le y,\;p\ \mathrm{prime}}\log p\le C_\vartheta y\) for
\(y\ge2\). The total contribution \(\mathcal P_{\ge2,K}(x)\) of \(k\ge2\) in the
triangular sum satisfies, for \(x\ge2\),
\[
 0\leq \mathcal P_{\ge2,K}(x)
 \leq d C_\vartheta\sum_{k=2}^{\lfloor\log_2 x\rfloor} x^{1/k}
 \leq d C_\vartheta\left(1+\frac{6}{e\log 2}\right)\sqrt{x}.
\]
For the last inequality the terms with \(k\ge3\) are bounded by
\((\log_2 x)x^{1/3}\), and \(u e^{-u/6}\le6/e\) for \(u\ge0\).
Since \(R_{\zeta_K}(x)=x/2-\Theta_K^{(1)}(x)-\mathcal P_{\ge2,K}(x)\), the two
one-sided bounds are equivalent after a change in their constants.
The specialization of Theorem~\ref{thm:grand-triangular} and
Theorem~\ref{thm:ideal-robin} complete the proof.
\end{proof}

It is enough to verify the degree-one criterion in finite Galois
extensions \(L/\mathbb Q\). For the normal closure \(L\) of any
\(K\), the Aramata--Brauer theorem makes \(\zeta_L/\zeta_K\)
entire, so every open-strip zero of \(\zeta_K\) is a zero of
\(\zeta_L\)~\cite{GunHazraSahuArtin}. For a Galois \(L/\mathbb Q\)
an unramified prime has degree-one factors precisely when it
splits completely, in which case it has \([L:\mathbb Q]\) such
factors. The finitely many ramified primes contribute \(O_L(1)\).
Consequently Dedekind ERH is also equivalent to
\[
 \sum_{\substack{p\le x\\p\ \mathrm{prime\ splitting\ completely\ in}\ L}}
       \log p\,(1-p/x)
 \ \geq\ \frac{x}{2[L:\mathbb Q]}-C_L\sqrt{x}
\]
eventually for every finite Galois \(L/\mathbb Q\), with a constant
and a threshold depending on \(L\).

For \(K=\mathbb Q(\sqrt[3]{2})\), the Dedekind--Kummer theorem
identifies \(a_K(p)\) for \(p\nmid 6\) with the number of roots of
\(T^3-2\) in \(\mathbb F_p\)~\cite[Theorem~2.1]{SutherlandArithmeticEquivalence}.
The cubic map on \(\mathbb F_p^\times\) is bijective for
\(p\equiv2\bmod 3\). For \(p\equiv1\bmod 3\), the root count is
three if \(2^{(p-1)/3}\equiv1\bmod p\), and zero otherwise.
Under rational RH,
\(\Theta_{\mathbb Q}^{(1)}(x)=x/2+O(\sqrt{x})\) by the
two-sided estimate from \eqref{eq:grand-zeros-inversion} and the
same bound for \(E_{\mathbb Q}\).
The finitely many excluded primes contribute \(O(1)\).
Thus RH for this cubic field is equivalent, given rational RH,
to the bound
\[
 \sum_{\substack{p\le x,\ p\ \mathrm{prime}\\ p\equiv1\bmod 3}}
  \left(3\mathbf 1_{\{2^{(p-1)/3}\equiv1\bmod p\}}-1\right)
  \log p\,(1-p/x) \ \geq\ -C\sqrt{x}
\]
with some \(C\) for all sufficiently large \(x\). This gives
an explicit nonabelian prime-splitting sum on which to test an
extension of the Dirichlet method.

For a paired factor \(Z=L(s,\pi)L(s,\widetilde\pi)\), there is a
related exact comparison of nonnegative sums. Let
\(I_\pi(x)=\{(\mathfrak p,j):\mathfrak p\text{ unramified for }\pi,\,
j\ge1,\ q^j\le x\}\), where \(q=N\mathfrak p\), and put
\(a_{\mathfrak p,j}=\sum_k\alpha_{\mathfrak p,k}^j\).
The identity
\[
 2\Re a_{\mathfrak p,j}
  = |1+a_{\mathfrak p,j}|^2-|a_{\mathfrak p,j}|^2-1
\]
gives the equivalent bound
\begin{equation}\label{eq:grand-rankin-comparison}
 \sum_{I_\pi(x)} |1+a_{\mathfrak p,j}|^2
                \log q\,(1-q^j/x)
 \ \geq\
 \sum_{I_\pi(x)} (|a_{\mathfrak p,j}|^2+1)
                \log q\,(1-q^j/x)-C_\pi\sqrt{x}.
\end{equation}
Indeed, choose \(\theta_n<\eta<1/2\) with \(\theta_n\) from
\cite[(2.2)]{ThornerZhaoRankinSelberg}. Each omitted finite prime
contributes at most \(2n(\log q)x^\eta/(1-q^{-\eta})\) in
absolute value, by a geometric sum over its powers. The
omitted contribution is therefore \(O_\pi(\sqrt{x})\).
The two squares in \eqref{eq:grand-rankin-comparison}
are the unramified self Rankin--Selberg power sums for
\(1\boxplus\pi\) and \(\pi\). The estimate concerns their difference
after including the trivial factor. Positivity of the individual
sums alone gives no bound of this size.

If a paired standard factor has \(|\alpha_{\mathfrak p,k}|\le1\)
at all finite places, its coefficients satisfy
\(|b_{\mathfrak p,j}|\le2n\log N\mathfrak p\).
The same calculation then bounds the absolute contribution of
the terms of rational norm \(p^k\), \(k\ge2\), by
\(2nd C_\vartheta(1+6/(e\log 2))\sqrt{x}\).
For that factor the degree-one prime terms also suffice.
The general triangular criterion retains all prime powers and
does not require these bounds on the local parameters.

In either setting one can first seek a lower bound with error
\(C_\varepsilon x^{1/2+\varepsilon}\) for every \(\varepsilon>0\),
holding eventually with the constant and threshold allowed to
depend on the fixed field or factor. Lemma~\ref{lem:one-sided-mellin}
applied with \(\alpha=1/2+\varepsilon\) excludes any pole to the
right of that line. Taking all \(\varepsilon>0\) gives the
square-root criterion by the already proved reverse implication.

\section{Checked specializations and the Hecke construction}
\label{app:hecke-formalization}

Degree one includes unitary Hecke $L$-functions. For the trivial
Hecke character of a field $K$, Lean verifies that the triangular
bound is equivalent to Dedekind RH and to the corrected ideal
criterion for that field. Both proofs are in
\path{Robin1984/GRH/DedekindTriangular.lean}.
For a unitary Hecke character $\chi$, Lean constructs its local
parameters $\alpha_\chi(\mathfrak p)$ from the finite ideles, with
$\alpha_\chi(\mathfrak p)=0$ at ramified primes. It proves the Euler
product on $\Re s>1$ and the paired coefficient
$b_{\mathfrak p,j}=2\Re(\alpha_\chi(\mathfrak p)^j)\log N\mathfrak p$
for every $j\ge1$ in \path{Robin1984/GRH/HeckeEulerProduct.lean}.
The same file evaluates the finite local Tate integrals on $\Re s>0$,
using multiplicative Haar measure normalized by the unit subgroup.
For each $t\in\mathbb R$ the unitary idelic norm character
$\chi_t=|\cdot|^{it}$ gives $L(s,\chi_t)=\zeta_K(s+it)$ on $\Re s>1$.
Lean constructs its shifted continuation and proves that its critical-line
property is equivalent to both the corrected ideal Robin criterion and the
triangular prime-power bound for $K$.
The local exponents give the conductor ideal in
\path{Robin1984/GRH/HeckeConductor.lean}. The real and complex
shifts and their radial Gaussian Mellin evaluations on $\Re s>0$
are verified in \path{Robin1984/GRH/HeckeArchimedean.lean}.
The resulting Hecke triangular criterion uses those local data.

The prescribed-order criterion uses the growth of each individual
completed function.
The Euler product and archimedean factors bound it in the right
half-plane. The completed functional equation transfers the dual
bound to the left, and the Tate integral bounds the middle strip.
These estimates give order at most one for each pole-free completion.
After removing the conductor and Gamma factors, the logarithmic
derivative has coefficients
\(\alpha_\chi(\mathfrak p)^j\log N\mathfrak p\).
Thus the Gaussian inequality measures the orders of the individual
Hecke function. The norm characters use the Dedekind signal,
with the order at ordinate \(u\) transported to \(u-t\) for
\(\chi_t\). The combined Lean results are in
\path{Robin1984/GRH/HeckeStandardRankOne.lean}.

\paragraph{The adelic Poisson formula for a finite coset.}
Lean verifies that the diagonal is discrete and that
$\mathbb A_K/K$ is compact. It constructs the continuous additive
character $\psi$ that is trivial on the diagonal and proves that the
finite character annihilator for $d\widehat{\mathcal O}_K$ is the
trace-dual ideal $(d)^\vee$. With mass one on
$\widehat{\mathcal O}_K$, the finite additive Haar measure satisfies
$N((d))\mu_f(d\widehat{\mathcal O}_K)=1$.

For every $a\in\mathbb A_{K,f}$, $0\ne d\in\mathcal O_K$, and Schwartz
function $f$ on the weighted Minkowski space,
\path{Robin1984/GRH/HeckeAdelePoisson.lean} proves
\[
  \sum_{\substack{x\in K\\ x_f\in a+d\widehat{\mathcal O}_K}} f(e_K(x))
  =
  \frac{1}{N((d))\sqrt{|D_K|}}
  \sum_{\xi\in(d)^\vee} \psi_f(-a\xi)\widehat f(c_K(e_K(\xi))).
\]
Here $x_f$ is the finite component of the principal adele, $e_K$ weights
the complex coordinates by $\sqrt{2}$, and $c_K$ conjugates those coordinates.

The finite Tate test $T_\chi$ is the product of the integral-coordinate
indicators at unramified places and the inverse local character on the unit
group at ramified places, extended by zero there off the units.
For every $b\in\mathbb A_{K,f}^{\times}$, clearing a principal denominator
reduces $z\mapsto T_\chi(zb)$ to a function supported on
$\widehat{\mathcal O}_K$ and constant modulo a nonzero principal ideal.
Pulling the finite residue-class expansion back through the rescaling
gives a finite sum of principal coset indicators.
For every such $b$ and every archimedean Schwartz function $f$,
\path{Robin1984/GRH/HeckeFiniteTateTest.lean} proves
\[
  \sum_{x\in K} f(e_K(x))T_\chi(x_f b)
  = \frac{1}{\sqrt{|D_K|}}\sum_{\xi\in K}
    \widehat f(c_K(e_K(\xi)))
    \int_{\mathbb A_{K,f}} T_\chi(zb)\psi_f(-\xi_f z)\,d\mu_f(z).
\]
\path{Robin1984/GRH/HeckeFiniteHaarDilation.lean} identifies the
additive Haar modulus of a finite idele with its finite idelic norm.
\path{Robin1984/GRH/HeckeAdelicFourier.lean} applies the resulting
change of variables together with the archimedean Fourier scaling
to prove the Poisson formula with both idele components dilated.

For the multiplicative quotient,
\path{Robin1984/GRH/HeckeFiniteIdealClass.lean} proves the
surjective finite-idele map onto nonzero fractional ideals and
identifies its compact kernel as the integral finite units.
Using Dirichlet's unit theorem and the finiteness of the ideal
class group, \path{Robin1984/GRH/HeckeIdeleClassCompactness.lean}
constructs a compact set of norm-one ideles meeting every
norm-one idele class. It also proves that the principal
subgroup is closed and discrete. On those compact representatives,
\path{Robin1984/GRH/HeckeTateThetaDecay.lean} proves an absolute
theta-sum estimate by clearing one common finite denominator and
then summing the archimedean Schwartz bound over a lattice.
\path{Robin1984/GRH/HeckeTateDualSupport.lean} verifies compact support
and boundedness for the finite Fourier dual.
\path{Robin1984/GRH/HeckeTateThetaQuotient.lean} descends the sum with
its zero term removed to the norm-one class quotient. It proves
uniform exponential decay in the logarithmic norm parameter for
the original and dual tests. These are the large-norm estimates
used in Tate's Mellin argument~\cite{Tate1967}.
\path{Robin1984/GRH/HeckeTateMellin.lean} proves joint continuity on
the norm-one class quotient and absolute Mellin integrability at
every real exponent for both tests. A unitary Hecke character
descends to this quotient. Its integral against invariant measure
vanishes if the restriction is nontrivial. The module also proves
that the character-weighted positive tail defines an entire function
of the Mellin parameter. The module
\path{HeckeTateQuotientIntegration.lean} proves the product formula
for the full quotient measure using a Borel fundamental domain.
The module \path{HeckeTateZetaUnfolding.lean} identifies the
principal-idele orbit sum with the actual theta series and unfolds
the weighted zeta integral. For the canonical polynomial Gaussian and
finite Tate test, \path{HeckeTateAdelicEuler.lean} proves its equality
on \(\Re s>1\) with the Gamma factors times the Hecke Euler product.
The quotient Poisson identity in \path{HeckeTateClassPoisson.lean}
keeps the two terms at zero. Averaging against a character nontrivial
on norm-one idele classes makes both terms vanish.

\paragraph{The conductor in the functional equation.}
Write \(Q_\chi=|D_K|N\mathfrak f_\chi\). Choose finite ideles \(d,c\)
representing the different and conductor ideals and put \(b=dc\).
\path{HeckeTateFiniteFourier.lean} proves
\[
   T_\chi^{\mathrm D}(y)
      =T_\chi^{\mathrm D}(b^{-1})T_{\chi^{-1}}(by),
   \qquad |b|_f=Q_\chi^{-1},
\]
where \(T_\chi^{\mathrm D}\) is the finite Fourier test with the
discriminant normalization and trace sign of the Poisson formula.
To prove the first identity, trace duality identifies the annihilator
of the integral adeles with the inverse different. Translation by
the conductor forces \(by\) to be integral on the support of the
transform. At every ramified place, covariance under local units
forces \(by\) to be a unit. On that support one can match the
ramified coordinates by an integral finite idele, and covariance
determines the transform from its value at \(b^{-1}\).
\path{HeckeTateInfiniteFourier.lean} computes the archimedean
Fourier test as \(P_\chi f_{\chi^{-1}}\), where
\[
  P_\chi=(-i)^{\sum_{v\ \mathrm{real}}\epsilon_v
                       +\sum_{v\ \mathrm{complex}}|m_v|}
\]
for the real parities \(\epsilon_v\) and complex angular weights \(m_v\).

Let \(a(t)\) be the positive archimedean section of norm \(e^t\)
with finite component one, and let \(G_\chi(t)\) be the canonical
theta sum averaged against \(\chi\) on the norm-one class group.
With \(\beta=\log|b|_f=-\log Q_\chi\), the idele \(a(-\beta)b\)
has norm one. Haar invariance under multiplication by its class \(w\)
gives the shifted identity
\[
  G_\chi(t)=k_\chi e^{-t}G_{\chi^{-1}}(\beta-t),\qquad
  k_\chi=P_\chi T_\chi^{\mathrm D}(b^{-1})\chi^{-1}(w^{-1}).
\]
The finite translation changes the logarithmic norm by \(\beta\).
The factor \(\chi^{-1}(w^{-1})\) comes from translating the
character in the averaging integral.

\paragraph{The completed family.}
Write \(\chi(a(t))=e^{i\tau_\chi t}\) with \(\tau_\chi\in\mathbb R\).
The entire completion is
\[
  \Lambda_\chi(s)=e^{-s\beta/2}
      \int_{\mathbb R}e^{st}\chi(a(t))G_\chi(t)\,dt .
\]
Fubini's theorem and reflection express the full integral as
two positive Mellin tails at \(s+i\tau_\chi\) and
\(1-s-i\tau_\chi\). The absolute moments for all real exponents
justify both tails and their derivatives. On \(\Re s>1\), the
unfolded Euler integral identifies \(\Lambda_\chi\) with
\(Q_\chi^{s/2}\) times the Gamma factors and \(L(s,\chi)\).
Changing variables \(u=\beta-t\) in the full integral gives
\[
  \Lambda_\chi(s)=\omega_\chi\Lambda_{\chi^{-1}}(1-s),\qquad
  \omega_\chi=k_\chi\exp(-\beta/2+i\tau_\chi\beta).
\]
The canonical tests and norm-section character for \(\chi^{-1}\)
are the complex conjugates of those for \(\chi\). Consequently,
\(\Lambda_{\chi^{-1}}(\bar s)=\overline{\Lambda_\chi(s)}\).
Applying the reflected conjugate identity twice gives
\(\Lambda_\chi(s)=|\omega_\chi|^2\Lambda_\chi(s)\).
The completed Euler product is nonzero for \(\Re s>1\), so
\(|\omega_\chi|=1\).

On \(-2\le\Re s\le3\) the moments at exponent \(3\) bound both
tails, and the conductor exponential is bounded by
\(\exp(3|\beta|/2)\). The paired product has order at most one by
the Euler and Gamma bounds and the completed functional equation.
The paired triangular criterion therefore applies without an
additional analytic premise for these characters. If the restriction
to norm-one classes is trivial, the character is determined by
its values on \(a(t)\) and is a norm twist. The pole-cleared
completion is then the translated Dedekind completion, for which
the Dedekind triangular criterion applies. The full degree-one
result is in \path{HeckeTateFunctionalEquation.lean}.

A weighted all-ideal bound can also be obtained when the
logarithmic Euler coefficients are nonnegative. For unitary Hecke
characters other than pure norm twists, the coefficients of
$\zeta_K(s)^2L(s,\chi)L(s,\bar\chi)$ divided by $\log N\mathfrak p$
are $2+2\Re(\alpha_\chi(\mathfrak p)^j)\ge0$ for every $j\ge1$.
Subtracting a price $1/(x\log x)$ for each unit of weighted log norm
then cancels the Mertens boundary term exactly. The details of the
weighted comparison are recorded in \path{docs/GRH.md}.

\section{Exact rational coefficient audit}\label{app:coefficients}

This appendix collects the arithmetic intentionally omitted from the main
narrative of Proposition~\ref{prop:coefficient-gap}.  First, the formal bound
for the zero constant uses
\[
 \euler<H_{256}-\log256,\qquad
 H_{256}\le\frac{15311}{2500},\qquad
 \log2\ge\frac{69314}{100000},\qquad
 \log(4\pi)\ge\frac{253}{100}.
\]
Consequently
\[
 c_0<
 \frac{15311}{2500}-8\frac{69314}{100000}
 +2-\frac{253}{100}
 =\frac{154}{3125}<\frac1{20}.
\]
This is the rational proof behind the decimal orientation
$c_0=0.0461914179\ldots$.

For the error bound, put $q=(\log h)^{-1}$.  The
$h^{-1/6}$ estimate in \eqref{eq:error-rational-data} turns
$2H^{-1/6}$ into at most $(87/25)q$.  Combining this with the favorable
term $-2q$ and applying the remaining bounds gives
\begin{align*}
 \frac{\E(h)}{S(h)}
 &\le
 2+\frac{37}{25}\frac5{56}
 +8\left(\frac5{56}\right)^2\\
 &\quad+\frac1{20}
   \left(1+\frac5{56}+4\left(\frac5{56}\right)^2\right)
 +\frac{46}{25}\frac1{272}\\
 &=\frac{3010451}{1332800}
 =\frac{113}{50}-\frac{1677}{1332800}
 <\frac{113}{50}.
\end{align*}

For the complete prime cost, Abel summation over the prime-square block
$\sqrt{2H}<p\le h/2$ gives the following normalized lower expression:
\begin{align*}
 &2\sqrt2\frac{\log h}{\log h+\log2}
    \left(1-\frac1{\log h+\log2}\right)\\
 &\quad-\frac94\,2^{1/4}h^{-1/4}
    \frac{\log h}{\log h+\log2}
 -\log(2\pi)h^{-1/2}
    \frac{\log h}{\log h+\log2}\\
 &\quad-4H^{-1/2}\frac{\log h}{\log h-\log2}\\
 &\quad-2\sqrt2\,c_0H^{-1}\frac{\log h}{\log h-\log2}
    \left(2+\frac1{\log h-\log2}
      +\frac4{3(\log h-\log2)^2}\right).
\end{align*}
The last line is the far-end RH term retained through the cancellation.
The rational bounds used for $h\ge74500$ are
\begin{align}\label{eq:cost-rational-data}
 \sqrt2&\ge\frac{7071}{5000}, & 2^{1/4}&\le\frac{119}{100},\notag\\
 \frac{\log h}{\log h+\log2}&\ge\frac{16}{17}, &
 \frac1{\log h+\log2}&\le\frac{17}{202},\notag\\
 h^{-1/4}\frac{\log h}{\log h+\log2}&\le\frac{573}{10000}, &
 h^{-1/2}\frac{\log h}{\log h+\log2}&\le\frac7{2000},\notag\\
 h^{-1/2}\frac{\log h}{\log h-\log2}&\le\frac{197}{50000}, &
 \frac{\log h}{\log h-\log2}&\le\frac{107}{100}.
\end{align}
The normalized far-end term is at most $1/10000$, so the final exact
substitution is
\begin{align*}
 &2\frac{7071}{5000}\frac{16}{17}
    \left(1-\frac{17}{202}\right)
 -\frac94\frac{119}{100}\frac{573}{10000}
 -\frac{46}{25}\frac7{2000}\\
 &\hspace{2em}-4\frac{197}{50000}-\frac1{10000}\\
 &\qquad=
 \frac{15537277889}{6868000000}
 =\frac{113}{50}+\frac{15597889}{6868000000}
 >\frac{113}{50}.
\end{align*}

\section{A finite certificate in full}\label{app:certificate}

The first of the 36 accepted rows stores the following exact record:
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
field & stored rational value \\
\midrule
$[L,U]$ & $[336/25,\ 22117363/1000000]$ \\
$\lambda$ & $9771914406623/500000000000000$ \\
layer cutoffs & $[17,5,3,2,2]$ \\
gain upper bound & $5141587823941/1000000000000$ \\
height data $(e,m)$ & $(28,\ 11486475/8388608)$ \\
lower bounds for $\log L,\log U$
  & $1299117667/500000000,\ 619272591/200000000$ \\
\bottomrule
\end{tabular}
\end{center}

The essential checked interface, with one proof body elided, is
\begin{verbatim}
theorem RobinFiniteRowChecks.sound {r : RobinFiniteRow}
    (h : RobinFiniteRowChecks r) {n : Nat} (hn : 5040 < n)
    (hLo : (r.lo : Real) <= Real.log (n : Real))
    (hHi : Real.log (n : Real) <= (r.hi : Real)) :
    Robin1984.Core.NativeRobinInequality n := by ...

theorem robinFiniteRow00_checks :
    RobinFiniteRowChecks robinFiniteRow00 := by
  decide +kernel
\end{verbatim}
Let $g=5141587823941/10^{12}$ be the stored gain bound and
$k(q)=\lfloor\log_2q\rfloor$.  In terms of the functions in
\eqref{eq:log-series}, the scaled upper checker is
\[
 U^{\rm sc}_{20}(q)=
 k(q)\frac{693147180559945310}{10^{18}}
 +U_{20}\!\left(\frac{q}{2^{k(q)}}\right),
\]
and the lower checker uses
$693147180559945309/10^{18}$ and $L_{20}$.  With the stored
$\lambda$, exponent $e=28$, and mantissa $m=11486475/8388608$, the
objective supplied to both endpoints is
\[
 B_0=U^{\rm sc}_{20}(g)
 -\lambda\left(
 28\frac{693147180559945309}{10^{18}}+L_{20}(m)\right).
\]
The kernel decision verifies the integer product inequalities
$A\le gB$ and $2^{28}m\le Q$, every adjacent layer-sign comparison, and
\[
 B_0<
 \frac{57721}{100000}+L^{\rm sc}_{20}(\ell_L)-\lambda L,
 \qquad
 B_0<
 \frac{57721}{100000}+L^{\rm sc}_{20}(\ell_U)-\lambda U.
\]
The general logarithm and Euler-constant theorems then convert these
rational facts into the real endpoint inequalities used by
Lemma~\ref{lem:row-sound}.  The record and its kernel proof are
\codelink{Robin1984/Finite/Certificates/Row00.lean}{Row00}; the reusable
soundness theorem is
\codelink{Robin1984/Finite/FiniteRowCertificate.lean}{FiniteRowCertificate}.

\section{Complete finite-cover inventory}\label{app:cover-inventory}

Table~\ref{tab:row-inventory} lists every accepted row.  The columns $L,U$
and $\lambda$ are the exact stored rationals.  The entry $c_1/d$ gives the
first-layer cutoff and the number of stored layers; ''blocks'' is the number
of separately checked first-layer prime-product blocks, with zero denoting the
direct monolithic calculation used by Row~00.  The final column is the elapsed
module time reported by the clean
\runlink{33661242178}{CI build of commit \texttt{4d0b59e}}.  These are
observed elaboration and kernel-checking times on that runner, not discovery
times or hardware-independent complexity bounds.

\begingroup
\footnotesize
\setlength{\tabcolsep}{1.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}rccc rrr@{}}
\caption{The complete 36-row certificate cover.}\label{tab:row-inventory}\\
\toprule
row & $L$ & $U$ & $\lambda$ & $c_1/d$ & blocks & seconds \\
\midrule
\endfirsthead
\toprule
row & $L$ & $U$ & $\lambda$ & $c_1/d$ & blocks & seconds \\
\midrule
\endhead
00 & $\tfrac{336}{25}$ & $\tfrac{22117363}{1000000}$ & $\tfrac{9771914406623}{500000000000000}$ & 17/5 & 0 & 2.3 \\
01 & $\tfrac{22117363}{1000000}$ & $\tfrac{35788699}{1000000}$ & $\tfrac{2565510579241}{250000000000000}$ & 28/6 & 2 & 2.3 \\
02 & $\tfrac{35788699}{1000000}$ & $\tfrac{29149999}{500000}$ & $\tfrac{5519615043151}{1000000000000000}$ & 46/7 & 3 & 2.4 \\
03 & $\tfrac{29149999}{500000}$ & $\tfrac{47544747}{500000}$ & $\tfrac{3004424868557}{1000000000000000}$ & 76/7 & 4 & 2.4 \\
04 & $\tfrac{47544747}{500000}$ & $\tfrac{146801491}{1000000}$ & $\tfrac{1724212981141}{1000000000000000}$ & 120/8 & 5 & 2.5 \\
05 & $\tfrac{146801491}{1000000}$ & $\tfrac{111686563}{500000}$ & $\tfrac{8278925801}{8000000000000}$ & 184/9 & 6 & 2.5 \\
06 & $\tfrac{111686563}{500000}$ & $\tfrac{163594351}{500000}$ & $\tfrac{80829194299}{125000000000000}$ & 274/10 & 7 & 2.6 \\
07 & $\tfrac{163594351}{500000}$ & $\tfrac{464815043}{1000000}$ & $\tfrac{422180858753}{1000000000000000}$ & 395/10 & 8 & 2.6 \\
08 & $\tfrac{464815043}{1000000}$ & $\tfrac{130165559}{200000}$ & $\tfrac{70868018799}{250000000000000}$ & 557/11 & 9 & 2.7 \\
09 & $\tfrac{130165559}{200000}$ & $\tfrac{893036263}{1000000}$ & $\tfrac{38967393937}{200000000000000}$ & 771/11 & 10 & 2.7 \\
10 & $\tfrac{893036263}{1000000}$ & $\tfrac{240770673}{200000}$ & $\tfrac{137136588803}{1000000000000000}$ & 1048/12 & 12 & 2.8 \\
11 & $\tfrac{240770673}{200000}$ & $\tfrac{63176719}{40000}$ & $\tfrac{99275427189}{1000000000000000}$ & 1391/12 & 13 & 2.8 \\
12 & $\tfrac{63176719}{40000}$ & $\tfrac{2035337871}{1000000}$ & $\tfrac{73775311097}{1000000000000000}$ & 1806/13 & 14 & 2.9 \\
13 & $\tfrac{2035337871}{1000000}$ & $\tfrac{518900301}{200000}$ & $\tfrac{11152011487}{200000000000000}$ & 2314/13 & 16 & 2.9 \\
14 & $\tfrac{518900301}{200000}$ & $\tfrac{815385537}{250000}$ & $\tfrac{42786768497}{1000000000000000}$ & 2927/14 & 17 & 3.1 \\
15 & $\tfrac{815385537}{250000}$ & $\tfrac{406392661}{100000}$ & $\tfrac{6654185407}{200000000000000}$ & 3662/14 & 19 & 3.1 \\
16 & $\tfrac{406392661}{100000}$ & $\tfrac{1248690297}{250000}$ & $\tfrac{2622639723}{100000000000000}$ & 4528/14 & 21 & 3.1 \\
17 & $\tfrac{1248690297}{250000}$ & $\tfrac{3045165617}{500000}$ & $\tfrac{20930175389}{1000000000000000}$ & 5542/15 & 23 & 3.3 \\
18 & $\tfrac{3045165617}{500000}$ & $\tfrac{458996953}{62500}$ & $\tfrac{16893531041}{1000000000000000}$ & 6716/15 & 25 & 3.4 \\
19 & $\tfrac{458996953}{62500}$ & $\tfrac{4387795691}{500000}$ & $\tfrac{13794103247}{1000000000000000}$ & 8059/15 & 27 & 3.5 \\
20 & $\tfrac{4387795691}{500000}$ & $\tfrac{10433152137}{1000000}$ & $\tfrac{11354367573}{1000000000000000}$ & 9603/15 & 30 & 3.6 \\
21 & $\tfrac{10433152137}{1000000}$ & $\tfrac{12279993269}{1000000}$ & $\tfrac{2357543377}{250000000000000}$ & 11356/16 & 33 & 3.8 \\
22 & $\tfrac{12279993269}{1000000}$ & $\tfrac{179906601}{12500}$ & $\tfrac{1973616211}{250000000000000}$ & 13335/16 & 36 & 4.0 \\
23 & $\tfrac{179906601}{12500}$ & $\tfrac{16784073643}{1000000}$ & $\tfrac{6644793849}{1000000000000000}$ & 15587/16 & 39 & 4.3 \\
24 & $\tfrac{16784073643}{1000000}$ & $\tfrac{9718846411}{500000}$ & $\tfrac{1126354703}{200000000000000}$ & 18110/16 & 42 & 4.6 \\
25 & $\tfrac{9718846411}{500000}$ & $\tfrac{22433188173}{1000000}$ & $\tfrac{1200244709}{250000000000000}$ & 20934/17 & 46 & 4.9 \\
26 & $\tfrac{22433188173}{1000000}$ & $\tfrac{1287242339}{50000}$ & $\tfrac{2057220229}{500000000000000}$ & 24088/17 & 50 & 5.4 \\
27 & $\tfrac{1287242339}{50000}$ & $\tfrac{7349340853}{250000}$ & $\tfrac{3547339421}{1000000000000000}$ & 27570/17 & 54 & 5.8 \\
28 & $\tfrac{7349340853}{250000}$ & $\tfrac{1338267981}{40000}$ & $\tfrac{3072760897}{1000000000000000}$ & 31426/17 & 59 & 6.4 \\
29 & $\tfrac{1338267981}{40000}$ & $\tfrac{9481137173}{250000}$ & $\tfrac{2672852847}{1000000000000000}$ & 35690/18 & 64 & 7.1 \\
30 & $\tfrac{9481137173}{250000}$ & $\tfrac{1070418171}{25000}$ & $\tfrac{2335546837}{1000000000000000}$ & 40370/18 & 70 & 8.2 \\
31 & $\tfrac{1070418171}{25000}$ & $\tfrac{48110318623}{1000000}$ & $\tfrac{2050940953}{1000000000000000}$ & 45463/18 & 76 & 9.6 \\
32 & $\tfrac{48110318623}{1000000}$ & $\tfrac{10789326747}{200000}$ & $\tfrac{1807809003}{1000000000000000}$ & 51028/18 & 82 & 10 \\
33 & $\tfrac{10789326747}{200000}$ & $\tfrac{30165067587}{500000}$ & $\tfrac{1597827091}{1000000000000000}$ & 57137/18 & 89 & 12 \\
34 & $\tfrac{30165067587}{500000}$ & $\tfrac{33566442549}{500000}$ & $\tfrac{1418388113}{1000000000000000}$ & 63731/18 & 97 & 15 \\
35 & $\tfrac{33566442549}{500000}$ & $\tfrac{37283397387}{500000}$ & $\tfrac{157973183}{125000000000000}$ & 70849/19 & 105 & 19 \\
\bottomrule
\end{longtable}
\endgroup

The endpoint list satisfies $U_i=L_{i+1}$ for every adjacent pair.  Two
declarations in the linked
\codelink{Robin1984/Finite/Certificates/AllRows.lean}{AllRows module}
complete the aggregate check:
\begin{itemize}[leftmargin=1.5em,itemsep=.15em]
  \item \path{robinFiniteRows_cover} checks the gap-free equalities and outer
    endpoints by kernel reduction;
  \item \path{robinFiniteRows_checks} dispatches every row to its separately
    checked predicate.
\end{itemize}
The exact remaining cutoffs, gain bound, height mantissa and exponent, and
endpoint logarithm bounds are stored in the linked
\dirlink{Robin1984/Finite/Certificates}{certificate directory}.

\par\bigskip
\begin{center}
\scshape Acknowledgements and attribution
\end{center}
\smallskip

The classical divisor-sum criterion and its reduction to colossally abundant integers are due to Guy Robin.  The oscillation input and
finite product $F$ are due to Jean-Louis Nicolas, and the positivity
principle used in that argument is due to Edmund Landau.  The colossally
abundant framework is due to Leonidas Alaoglu and Paul Erd\H{o}s.  Explicit
prime-function estimates used in the reconstruction are credited to J.
Barkley Rosser, Lowell Schoenfeld, and N. Costa Pereira, including Pereira's
corrigendum.  Credits for the Lean dependencies are recorded in the repository metadata.

\end{document}